\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=.98]{XCharter}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{array}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{25A1}{\raisebox{-.08em}{\ensuremath{\square}}\hskip.06em plus .05em\relax}\DeclareUnicodeCharacter{25CB}{\raisebox{-.02em}{\ensuremath{\bigcirc}}}
\DeclareUnicodeCharacter{2070}{\textsuperscript{0}}\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}\DeclareUnicodeCharacter{2075}{\textsuperscript{5}}\DeclareUnicodeCharacter{2076}{\textsuperscript{6}}\DeclareUnicodeCharacter{2078}{\textsuperscript{8}}\DeclareUnicodeCharacter{2080}{\textsubscript{0}}
\DeclareUnicodeCharacter{2153}{\ensuremath{\tfrac13}}\DeclareUnicodeCharacter{2159}{\ensuremath{\tfrac16}}\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage{tikz}
\usepackage{glyphsource}
\GlyphSourceBegin{TC}{0}{AXCEQO+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<057B> <3000>
<0582> <3007>
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0D32> <374E>
<0E92> <3898>
<171C> <4093>
<2527> <4E00>
<2528> <4E01>
<252A> <4E02>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2540> <4E11>
<2545> <4E14>
<254A> <4E16>
<254D> <4E19>
<2557> <4E21>
<255B> <4E24>
<255D> <4E26>
<2562> <4E2A>
<2565> <4E2D>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<2593> <4E4F>
<259D> <4E56>
<259E> <4E57>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25D0> <4E7E>
<25D7> <4E82>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260B> <4EA4>
<260F> <4EA6>
<2619> <4EAC>
<2633> <4EBA>
<263A> <4EC1>
<2647> <4ECA>
<2648> <4ECB>
<264C> <4ECD>
<2657> <4ED6>
<2661> <4EDD>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<2681> <4EF2>
<268D> <4EFB>
<26DB> <4F36>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FC> <4F4E>
<26FD> <4F4F>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2771> <4F9D>
<278B> <4FAF>
<2797> <4FB7>
<27A5> <4FBF>
<27AE> <4FC2>
<27CD> <4FD7>
<27DF> <4FE1>
<27F4> <4FF1>
<2809> <4FFE>
<281A> <5009>
<281E> <500B>
<2822> <500D>
<282A> <5012>
<2839> <5019>
<283A> <501A>
<2843> <501F>
<2849> <5023>
<2857> <502A>
<2859> <502B>
<285D> <502D>
<2874> <503C>
<2886> <5047>
<28DD> <5076>
<2902> <508D>
endbfchar
100 beginbfchar
<290C> <5091>
<291D> <5099>
<2951> <50B3>
<296F> <50C2>
<2974> <50C5>
<29D0> <50F5>
<29D7> <50F9>
<29E2> <5100>
<29EB> <5104>
<2A04> <5112>
<2A58> <5140>
<2A5A> <5141>
<2A5D> <5143>
<2A5E> <5144>
<2A62> <5146>
<2A65> <5148>
<2A66> <5149>
<2A73> <5152>
<2A76> <5154>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB3> <5178>
<2AB5> <5179>
<2AB9> <517C>
<2AC5> <5185>
<2ACE> <518D>
<2ADE> <5197>
<2AFA> <51AA>
<2AFC> <51AC>
<2B04> <51B2>
<2B0A> <51B5>
<2B24> <51C6>
<2B36> <51CF>
<2B43> <51D6>
<2B56> <51E1>
<2B58> <51E2>
<2B78> <51FA>
<2B7D> <51FD>
<2B8D> <5206>
<2B8F> <5207>
<2B90> <5208>
<2BA2> <5217>
<2BAA> <521D>
<2BB4> <5224>
<2BB5> <5225>
<2BBC> <5229>
<2BBE> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BD6> <523B>
<2BE6> <5247>
<2BEE> <524D>
<2BFC> <5256>
<2C29> <5270>
<2C35> <5275>
<2C4F> <5284>
<2C57> <5289>
<2C7C> <529F>
<2C7D> <52A0>
<2CC8> <52D5>
<2CCF> <52D9>
<2CD2> <52DB>
<2CD8> <52DE>
<2D07> <52FA>
<2D0C> <52FE>
<2D0F> <5300>
<2D32> <5316>
<2D34> <5317>
<2D4C> <5323>
<2D78> <5339>
<2D8C> <5340>
<2D8D> <5341>
<2D8F> <5343>
<2D91> <5345>
<2D93> <5347>
<2D96> <534A>
<2DA4> <5354>
<2DA7> <5357>
<2DBA> <5366>
<2DC7> <536F>
<2DCE> <5373>
<2DD0> <5374>
<2E02> <5398>
<2E04> <539A>
<2E0C> <539F>
<2E3D> <53BB>
<2E4A> <53C3>
<2E4E> <53C5>
<2E52> <53C8>
<2E56> <53CB>
<2E58> <53CD>
<2E62> <53D4>
<2E64> <53D6>
<2E7A> <53E3>
endbfchar
100 beginbfchar
<2E7B> <53E4>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E95> <53F8>
<2EA3> <5404>
<2EA7> <5408>
<2EA8> <5409>
<2EAB> <540C>
<2EAC> <540D>
<2EAE> <540E>
<2EB0> <5410>
<2EB1> <5411>
<2EBF> <541B>
<2ED0> <5426>
<2EDC> <542B>
<2EFA> <543E>
<2F03> <5442>
<2F39> <5468>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2F95> <54A8>
<2FC1> <54C9>
<2FDE> <54E1>
<3029> <5510>
<3080> <5546>
<308C> <554F>
<309E> <555A>
<30D9> <5584>
<30E1> <5589>
<3105> <559C>
<3129> <55AE>
<31CC> <5609>
<31E7> <5617>
<3221> <563F>
<3271> <5668>
<333E> <56D9>
<3342> <56DB>
<334A> <56E0>
<3373> <56FA>
<3390> <570B>
<3396> <570D>
<339E> <5712>
<339F> <5713>
<33A3> <5716>
<33AC> <571C>
<33B2> <571F>
<33BC> <5728>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<340E> <5764>
<343D> <5782>
<3447> <578B>
<3450> <5793>
<345E> <579C>
<3491> <57C3>
<34BB> <57DF>
<34FD> <5805>
<34FF> <5806>
<3544> <582F>
<3587> <5858>
<35A5> <586B>
<35B5> <5875>
<35FD> <589E>
<362E> <58BB>
<3637> <58C1>
<367C> <58E4>
<3686> <58EB>
<3688> <58EC>
<36AE> <5909>
<36CF> <5916>
<36D3> <591A>
<36D5> <591B>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F5> <5931>
<3712> <5947>
<3723> <5951>
<374B> <5965>
<374E> <5967>
<3754> <596A>
<378D> <5982>
<37C4> <5999>
<37EA> <59A8>
<3818> <59BB>
<3841> <59CB>
<3850> <59D1>
<387D> <59E4>
<3947> <5A36>
<3BEC> <5B50>
<3BF0> <5B54>
<3BF5> <5B57>
<3BF7> <5B58>
endbfchar
100 beginbfchar
<3BFF> <5B5F>
<3C05> <5B63>
<3C14> <5B6B>
<3C1E> <5B70>
<3C2B> <5B78>
<3C4B> <5B87>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
<3C56> <5B8C>
<3C5C> <5B8F>
<3C6D> <5B97>
<3C6F> <5B98>
<3C71> <5B99>
<3C73> <5B9A>
<3C77> <5B9C>
<3C80> <5BA2>
<3C97> <5BAE>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC5> <5BC4>
<3CC7> <5BC5>
<3CC9> <5BC6>
<3CE4> <5BD4>
<3CFD> <5BDF>
<3D03> <5BE1>
<3D0E> <5BE6>
<3D17> <5BE9>
<3D1B> <5BEB>
<3D35> <5BF6>
<3D37> <5BF8>
<3D48> <5C04>
<3D4F> <5C07>
<3D55> <5C0A>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3D6B> <5C19>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DA5> <5C3A>
<3DAA> <5C3E>
<3DAC> <5C40>
<3DB5> <5C45>
<3DBE> <5C4B>
<3DEA> <5C64>
<3DFB> <5C6C>
<3E04> <5C71>
<3E90> <5CB3>
<3E9D> <5CB8>
<3F18> <5CF6>
<3F38> <5D07>
<3F53> <5D14>
<410D> <5DDD>
<410F> <5DDE>
<411B> <5DE5>
<411C> <5DE6>
<411E> <5DE7>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<4142> <5E02>
<4143> <5E03>
<4168> <5E1D>
<4190> <5E36>
<4193> <5E38>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41FE> <5E7C>
<4200> <5E7D>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<4234> <5E9A>
<4248> <5EA6>
<426B> <5EB7>
<426F> <5EB8>
<427A> <5EBE>
<428E> <5EC9>
<42A6> <5ED3>
<42CA> <5EE2>
<42CD> <5EE3>
<42DC> <5EEA>
<4306> <5EFE>
<4307> <5EFF>
<4324> <5F0F>
<432F> <5F15>
<4344> <5F1F>
<4353> <5F26>
<4373> <5F35>
<43C0> <5F5B>
<43CD> <5F62>
<43E7> <5F71>
<43F9> <5F7C>
<4402> <5F80>
endbfchar
50 beginbfchar
<4405> <5F83>
<4410> <5F8B>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
<442D> <5F9E>
<4433> <5FA1>
<443B> <5FA7>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<4458> <5FB5>
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<449D> <5FE0>
<44CC> <5FFD>
<44F8> <601D>
<4509> <6027>
<4543> <6050>
<4578> <606F>
<4579> <6070>
<459F> <6089>
<4607> <60C5>
<4633> <60DF>
<4671> <6108>
<4680> <610F>
<4694> <611A>
<46F7> <614E>
<471A> <6163>
<4746> <6176>
<47E4> <61C9>
<4860> <620A>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<488E> <622A>
<48A2> <6236>
<F236> <504F>
<F243> <5168>
<F246> <5177>
<F263> <5305>
<F273> <53CA>
<F283> <5553>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3000}{057B}{1000}\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{3007}{0582}{1000}\GC{300A}{0585}{1000}%
\GC{300B}{0586}{1000}\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{374E}{0D32}{1000}\GC{3898}{0E92}{1000}%
\GC{4093}{171C}{1000}\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E02}{252A}{1000}\GC{4E03}{252C}{1000}%
\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E11}{2540}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}\GC{4E19}{254D}{1000}\GC{4E21}{2557}{1000}%
\GC{4E24}{255B}{1000}\GC{4E26}{255D}{1000}\GC{4E2A}{2562}{1000}\GC{4E2D}{2565}{1000}\GC{4E3B}{2578}{1000}%
\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E4B}{258E}{1000}\GC{4E4E}{2591}{1000}\GC{4E4F}{2593}{1000}%
\GC{4E56}{259D}{1000}\GC{4E57}{259E}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A9}{1000}%
\GC{4E7E}{25D0}{1000}\GC{4E82}{25D7}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}%
\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4E95}{25F1}{1000}\GC{4EA4}{260B}{1000}%
\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2647}{1000}%
\GC{4ECB}{2648}{1000}\GC{4ECD}{264C}{1000}\GC{4ED6}{2657}{1000}\GC{4EDD}{2661}{1000}\GC{4EE3}{2668}{1000}%
\GC{4EE4}{266B}{1000}\GC{4EE5}{266C}{1000}\GC{4EF2}{2681}{1000}\GC{4EFB}{268D}{1000}\GC{4F36}{26DB}{1000}%
\GC{4F38}{26DD}{1000}\GC{4F3C}{26E2}{1000}\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F4E}{26FC}{1000}%
\GC{4F4F}{26FD}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}\GC{4F75}{2731}{1000}%
\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}%
\GC{4FB7}{2797}{1000}\GC{4FBF}{27A5}{1000}\GC{4FC2}{27AE}{1000}\GC{4FD7}{27CD}{1000}\GC{4FE1}{27DF}{1000}%
\GC{4FF1}{27F4}{1000}\GC{4FFE}{2809}{1000}\GC{5009}{281A}{1000}\GC{500B}{281E}{1000}\GC{500D}{2822}{1000}%
\GC{5012}{282A}{1000}\GC{5019}{2839}{1000}\GC{501A}{283A}{1000}\GC{501F}{2843}{1000}\GC{5023}{2849}{1000}%
\GC{502A}{2857}{1000}\GC{502B}{2859}{1000}\GC{502D}{285D}{1000}\GC{503C}{2874}{1000}\GC{5047}{2886}{1000}%
\GC{504F}{F236}{1000}\GC{5076}{28DD}{1000}\GC{508D}{2902}{1000}\GC{5091}{290C}{1000}\GC{5099}{291D}{1000}%
\GC{50B3}{2951}{1000}\GC{50C2}{296F}{1000}\GC{50C5}{2974}{1000}\GC{50F5}{29D0}{1000}\GC{50F9}{29D7}{1000}%
\GC{5100}{29E2}{1000}\GC{5104}{29EB}{1000}\GC{5112}{2A04}{1000}\GC{5140}{2A58}{1000}\GC{5141}{2A5A}{1000}%
\GC{5143}{2A5D}{1000}\GC{5144}{2A5E}{1000}\GC{5146}{2A62}{1000}\GC{5148}{2A65}{1000}\GC{5149}{2A66}{1000}%
\GC{5152}{2A73}{1000}\GC{5154}{2A76}{1000}\GC{5165}{2A92}{1000}\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}%
\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}%
\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{5178}{2AB3}{1000}\GC{5179}{2AB5}{1000}\GC{517C}{2AB9}{1000}%
\GC{5185}{2AC5}{1000}\GC{518D}{2ACE}{1000}\GC{5197}{2ADE}{1000}\GC{51AA}{2AFA}{1000}\GC{51AC}{2AFC}{1000}%
\GC{51B2}{2B04}{1000}\GC{51B5}{2B0A}{1000}\GC{51C6}{2B24}{1000}\GC{51CF}{2B36}{1000}\GC{51D6}{2B43}{1000}%
\GC{51E1}{2B56}{1000}\GC{51E2}{2B58}{1000}\GC{51FA}{2B78}{1000}\GC{51FD}{2B7D}{1000}\GC{5206}{2B8D}{1000}%
\GC{5207}{2B8F}{1000}\GC{5208}{2B90}{1000}\GC{5217}{2BA2}{1000}\GC{521D}{2BAA}{1000}\GC{5224}{2BB4}{1000}%
\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{522B}{2BBE}{1000}\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}%
\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}\GC{524D}{2BEE}{1000}\GC{5256}{2BFC}{1000}\GC{5270}{2C29}{1000}%
\GC{5275}{2C35}{1000}\GC{5284}{2C4F}{1000}\GC{5289}{2C57}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}%
\GC{52D5}{2CC8}{1000}\GC{52D9}{2CCF}{1000}\GC{52DB}{2CD2}{1000}\GC{52DE}{2CD8}{1000}\GC{52FA}{2D07}{1000}%
\GC{52FE}{2D0C}{1000}\GC{5300}{2D0F}{1000}\GC{5305}{F263}{1000}\GC{5316}{2D32}{1000}\GC{5317}{2D34}{1000}%
\GC{5323}{2D4C}{1000}\GC{5339}{2D78}{1000}\GC{5340}{2D8C}{1000}\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}%
\GC{5345}{2D91}{1000}\GC{5347}{2D93}{1000}\GC{534A}{2D96}{1000}\GC{5354}{2DA4}{1000}\GC{5357}{2DA7}{1000}%
\GC{5366}{2DBA}{1000}\GC{536F}{2DC7}{1000}\GC{5373}{2DCE}{1000}\GC{5374}{2DD0}{1000}\GC{5398}{2E02}{1000}%
\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}\GC{53BB}{2E3D}{1000}\GC{53C3}{2E4A}{1000}\GC{53C5}{2E4E}{1000}%
\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CB}{2E56}{1000}\GC{53CD}{2E58}{1000}\GC{53D4}{2E62}{1000}%
\GC{53D6}{2E64}{1000}\GC{53E3}{2E7A}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53E6}{2E7D}{1000}%
\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}\GC{53F3}{2E8E}{1000}\GC{53F8}{2E95}{1000}%
\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{5409}{2EA8}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}%
\GC{540E}{2EAE}{1000}\GC{5410}{2EB0}{1000}\GC{5411}{2EB1}{1000}\GC{541B}{2EBF}{1000}\GC{5426}{2ED0}{1000}%
\GC{542B}{2EDC}{1000}\GC{543E}{2EFA}{1000}\GC{5442}{2F03}{1000}\GC{5468}{2F39}{1000}\GC{547C}{2F56}{1000}%
\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54A8}{2F95}{1000}\GC{54C9}{2FC1}{1000}\GC{54E1}{2FDE}{1000}%
\GC{5510}{3029}{1000}\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}\GC{5553}{F283}{1000}\GC{555A}{309E}{1000}%
\GC{5584}{30D9}{1000}\GC{5589}{30E1}{1000}\GC{559C}{3105}{1000}\GC{55AE}{3129}{1000}\GC{5609}{31CC}{1000}%
\GC{5617}{31E7}{1000}\GC{563F}{3221}{1000}\GC{5668}{3271}{1000}\GC{56D9}{333E}{1000}\GC{56DB}{3342}{1000}%
\GC{56E0}{334A}{1000}\GC{56FA}{3373}{1000}\GC{570B}{3390}{1000}\GC{570D}{3396}{1000}\GC{5712}{339E}{1000}%
\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{571C}{33AC}{1000}\GC{571F}{33B2}{1000}\GC{5728}{33BC}{1000}%
\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{5764}{340E}{1000}\GC{5782}{343D}{1000}%
\GC{578B}{3447}{1000}\GC{5793}{3450}{1000}\GC{579C}{345E}{1000}\GC{57C3}{3491}{1000}\GC{57DF}{34BB}{1000}%
\GC{5805}{34FD}{1000}\GC{5806}{34FF}{1000}\GC{582F}{3544}{1000}\GC{5858}{3587}{1000}\GC{586B}{35A5}{1000}%
\GC{5875}{35B5}{1000}\GC{589E}{35FD}{1000}\GC{58BB}{362E}{1000}\GC{58C1}{3637}{1000}\GC{58E4}{367C}{1000}%
\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{5909}{36AE}{1000}\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}%
\GC{591B}{36D5}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}%
\GC{5931}{36F5}{1000}\GC{5947}{3712}{1000}\GC{5951}{3723}{1000}\GC{5965}{374B}{1000}\GC{5967}{374E}{1000}%
\GC{596A}{3754}{1000}\GC{5982}{378D}{1000}\GC{5999}{37C4}{1000}\GC{59A8}{37EA}{1000}\GC{59BB}{3818}{1000}%
\GC{59CB}{3841}{1000}\GC{59D1}{3850}{1000}\GC{59E4}{387D}{1000}\GC{5A36}{3947}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B54}{3BF0}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}\GC{5B5F}{3BFF}{1000}\GC{5B63}{3C05}{1000}%
\GC{5B6B}{3C14}{1000}\GC{5B70}{3C1E}{1000}\GC{5B78}{3C2B}{1000}\GC{5B87}{3C4B}{1000}\GC{5B88}{3C4D}{1000}%
\GC{5B89}{3C50}{1000}\GC{5B8B}{3C54}{1000}\GC{5B8C}{3C56}{1000}\GC{5B8F}{3C5C}{1000}\GC{5B97}{3C6D}{1000}%
\GC{5B98}{3C6F}{1000}\GC{5B99}{3C71}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9C}{3C77}{1000}\GC{5BA2}{3C80}{1000}%
\GC{5BAE}{3C97}{1000}\GC{5BB6}{3CAB}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BC5}{3CC7}{1000}%
\GC{5BC6}{3CC9}{1000}\GC{5BD4}{3CE4}{1000}\GC{5BDF}{3CFD}{1000}\GC{5BE1}{3D03}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5BE9}{3D17}{1000}\GC{5BEB}{3D1B}{1000}\GC{5BF6}{3D35}{1000}\GC{5BF8}{3D37}{1000}\GC{5C04}{3D48}{1000}%
\GC{5C07}{3D4F}{1000}\GC{5C0A}{3D55}{1000}\GC{5C0B}{3D57}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}%
\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}\GC{5C19}{3D6B}{1000}\GC{5C1A}{3D6C}{1000}\GC{5C24}{3D7D}{1000}%
\GC{5C31}{3D94}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C40}{3DAC}{1000}\GC{5C45}{3DB5}{1000}%
\GC{5C4B}{3DBE}{1000}\GC{5C64}{3DEA}{1000}\GC{5C6C}{3DFB}{1000}\GC{5C71}{3E04}{1000}\GC{5CB3}{3E90}{1000}%
\GC{5CB8}{3E9D}{1000}\GC{5CF6}{3F18}{1000}\GC{5D07}{3F38}{1000}\GC{5D14}{3F53}{1000}\GC{5DDD}{410D}{1000}%
\GC{5DDE}{410F}{1000}\GC{5DE5}{411B}{1000}\GC{5DE6}{411C}{1000}\GC{5DE7}{411E}{1000}\GC{5DEE}{4127}{1000}%
\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5E02}{4142}{1000}\GC{5E03}{4143}{1000}\GC{5E1D}{4168}{1000}%
\GC{5E36}{4190}{1000}\GC{5E38}{4193}{1000}\GC{5E72}{41ED}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}%
\GC{5E76}{41F3}{1000}\GC{5E7C}{41FE}{1000}\GC{5E7D}{4200}{1000}\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}%
\GC{5E95}{422B}{1000}\GC{5E9A}{4234}{1000}\GC{5EA6}{4248}{1000}\GC{5EB7}{426B}{1000}\GC{5EB8}{426F}{1000}%
\GC{5EBE}{427A}{1000}\GC{5EC9}{428E}{1000}\GC{5ED3}{42A6}{1000}\GC{5EE2}{42CA}{1000}\GC{5EE3}{42CD}{1000}%
\GC{5EEA}{42DC}{1000}\GC{5EFE}{4306}{1000}\GC{5EFF}{4307}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}%
\GC{5F1F}{4344}{1000}\GC{5F26}{4353}{1000}\GC{5F35}{4373}{1000}\GC{5F5B}{43C0}{1000}\GC{5F62}{43CD}{1000}%
\GC{5F71}{43E7}{1000}\GC{5F7C}{43F9}{1000}\GC{5F80}{4402}{1000}\GC{5F83}{4405}{1000}\GC{5F8B}{4410}{1000}%
\GC{5F8C}{4413}{1000}\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}\GC{5F92}{441B}{1000}\GC{5F97}{4422}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FA7}{443B}{1000}\GC{5FA9}{443E}{1000}\GC{5FAA}{4441}{1000}%
\GC{5FAE}{444D}{1000}\GC{5FB5}{4458}{1000}\GC{5FB7}{445B}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}%
\GC{5FC5}{4471}{1000}\GC{5FD7}{4489}{1000}\GC{5FE0}{449D}{1000}\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}%
\GC{6027}{4509}{1000}\GC{6050}{4543}{1000}\GC{606F}{4578}{1000}\GC{6070}{4579}{1000}\GC{6089}{459F}{1000}%
\GC{60C5}{4607}{1000}\GC{60DF}{4633}{1000}\GC{6108}{4671}{1000}\GC{610F}{4680}{1000}\GC{611A}{4694}{1000}%
\GC{614E}{46F7}{1000}\GC{6163}{471A}{1000}\GC{6176}{4746}{1000}\GC{61C9}{47E4}{1000}\GC{620A}{4860}{1000}%
\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}\GC{622A}{488E}{1000}\GC{6236}{48A2}{1000}%
\GlyphSourceBegin{TC}{1}{CEOYJI+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<48D6> <6250>
<491D> <627F>
<4924> <6284>
<492E> <628A>
<4942> <6298>
<4966> <62B5>
<496E> <62BD>
<4999> <62D8>
<499B> <62D9>
<49D7> <6307>
<49DA> <6308>
<49DD> <6309>
<4A09> <6328>
<4A16> <632F>
<4A27> <633A>
<4A81> <6377>
<4A9F> <6388>
<4AAE> <6392>
<4ABE> <639B>
<4AC7> <63A1>
<4ACA> <63A2>
<4AD6> <63A8>
<4B04> <63C6>
<4B13> <63D0>
<4B26> <63DA>
<4B29> <63DB>
<4B34> <63E1>
<4B49> <63ED>
<4B53> <63F2>
<4B7C> <640D>
<4BD7> <643A>
<4C06> <6458>
<4C29> <6469>
<4C2F> <646D>
<4C48> <647A>
<4C6F> <6493>
<4C75> <6497>
<4CA1> <64AE>
<4CC0> <64BF>
<4CF7> <64DA>
<4DB1> <652F>
<4DBD> <6537>
<4DC0> <6539>
<4DC8> <653E>
<4DD0> <6545>
<4DEC> <6559>
<4DFA> <6563>
<4E07> <656C>
<4E11> <6574>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E56> <659B>
<4E58> <659C>
<4E65> <65A4>
<4E72> <65AF>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4EAB> <65CB>
<4EDD> <65E2>
<4EE3> <65E5>
<4EEB> <65EC>
<4F0B> <6602>
<4F18> <6609>
<4F1D> <660C>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F3A> <661F>
<4F46> <6625>
<4F48> <6627>
<4F52> <662F>
<4F6C> <6642>
<4F78> <664B>
<4F7E> <664F>
<4FAD> <666F>
<4FB8> <6677>
<4FE8> <6697>
<503A> <66C6>
<5040> <66C9>
<5085> <66F0>
<5089> <66F4>
<5091> <66F8>
<5092> <66F9>
<509A> <66FE>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50B5> <670B>
<50BF> <6712>
<50D3> <671B>
<50D7> <671D>
<50D9> <671E>
endbfchar
100 beginbfchar
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
<50FE> <6734>
<5121> <674E>
<5123> <6750>
<5135> <675F>
<513D> <6765>
<514C> <6771>
<517F> <6790>
<518B> <6797>
<518F> <679A>
<5191> <679C>
<51DC> <67D0>
<51FC> <67E5>
<520D> <67F0>
<527B> <6839>
<527E> <683C>
<5289> <6842>
<528A> <6843>
<5317> <689D>
<5320> <68A1>
<532E> <68A8>
<533A> <68AF>
<535B> <68C4>
<5366> <68CB>
<53AE> <68F1>
<53EF> <690E>
<53F4> <6912>
<544E> <694A>
<5465> <695A>
<548E> <696E>
<549E> <6975>
<550F> <69B4>
<5573> <69E9>
<55A3> <6A02>
<55C1> <6A13>
<55CC> <6A19>
<55D8> <6A1E>
<55E0> <6A23>
<55ED> <6A2A>
<561C> <6A48>
<564B> <6A5F>
<5663> <6A6B>
<5784> <6B0A>
<57AE> <6B20>
<57B1> <6B21>
<57CB> <6B32>
<5825> <6B5F>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5832> <6B66>
<5847> <6B72>
<584A> <6B74>
<584F> <6B77>
<5850> <6B78>
<58AB> <6BB5>
<58AF> <6BB7>
<58BA> <6BBC>
<58DA> <6BCB>
<58E0> <6BCD>
<58E2> <6BCE>
<58E4> <6BCF>
<58F1> <6BD4>
<5900> <6BDB>
<5916> <6BEB>
<593F> <6C04>
<5954> <6C0F>
<5959> <6C11>
<5976> <6C23>
<598F> <6C34>
<5992> <6C37>
<599E> <6C42>
<59E3> <6C72>
<5A1E> <6C96>
<5A24> <6C99>
<5A47> <6CB3>
<5A53> <6CBB>
<5A55> <6CBD>
<5A77> <6CD5>
<5AC6> <6D0B>
<5AD9> <6D1B>
<5AED> <6D2A>
<5B12> <6D41>
<5B2C> <6D59>
<5B4D> <6D6E>
<5B5A> <6D77>
<5B6F> <6D88>
<5B71> <6D89>
<5BB3> <6DB5>
<5BCF> <6DC6>
<5C1B> <6DEE>
<5C24> <6DF1>
<5C29> <6DF3>
<5C2C> <6DF5>
<5C31> <6DF7>
endbfchar
100 beginbfchar
<5C35> <6DFA>
<5C61> <6E1B>
<5C6B> <6E20>
<5C80> <6E2C>
<5C97> <6E38>
<5C9B> <6E3A>
<5CF5> <6E6F>
<5D22> <6E90>
<5D2B> <6E96>
<5D38> <6E9D>
<5D8A> <6EC9>
<5D8E> <6ECB>
<5DD1> <6EEF>
<5DEF> <6EFF>
<5E17> <6F14>
<5E2E> <6F20>
<5E31> <6F22>
<5E57> <6F38>
<5E99> <6F5C>
<5EF9> <6F97>
<5F76> <6FDF>
<5F8F> <6FEC>
<5FA2> <6FF6>
<6089> <706B>
<6125> <70BA>
<61B3> <7109>
<61E5> <7121>
<620F> <7136>
<6231> <7149>
<6276> <7167>
<627B> <7169>
<62EB> <719F>
<6367> <71D5>
<6432> <7236>
<643B> <723B>
<643E> <723E>
<6453> <7248>
<6471> <7256>
<647D> <7259>
<6482> <725B>
<6493> <7267>
<6496> <7269>
<64AC> <7279>
<6568> <72F9>
<65CD> <7336>
<6638> <7372>
<665E> <7384>
<6665> <7387>
<666A> <738B>
<66D7> <73E0>
<66E3> <73E5>
<6712> <7406>
<679A> <7457>
<67C0> <746A>
<681C> <749E>
<6890> <74DC>
<68ED> <7501>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6975> <754C>
<697E> <7552>
<6987> <7559>
<698E> <755D>
<699D> <7565>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69CD> <7586>
<69CE> <7587>
<69D2> <758A>
<69D3> <758B>
<69DC> <7591>
<6A37> <75C5>
<6BAE> <7678>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BBC> <7684>
<6BC0> <7686>
<6BFE> <76AE>
<6C1A> <76C2>
<6C23> <76C8>
<6C27> <76CA>
<6C38> <76D6>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C83> <7701>
<6C91> <770B>
<6CAB> <771F>
<6CD5> <773C>
<6CDC> <7740>
<6DEE> <77E3>
<6DF1> <77E5>
<6DFC> <77EC>
endbfchar
100 beginbfchar
<6DFD> <77ED>
<6E0B> <77F3>
<6E1E> <7802>
<6E6A> <7834>
<6E7D> <7843>
<6EB3> <786F>
<6EE1> <788C>
<6FEA> <7926>
<700F> <793A>
<7044> <7956>
<7047> <7957>
<7052> <795D>
<7054> <795E>
<70AF> <798E>
<70F2> <79AE>
<7107> <79B9>
<7124> <79C9>
<7127> <79CB>
<7160> <79ED>
<7171> <79FB>
<7182> <7A05>
<7191> <7A0D>
<71AB> <7A1C>
<71D3> <7A31>
<71EB> <7A3D>
<71F1> <7A40>
<7209> <7A4C>
<720A> <7A4D>
<7249> <7A70>
<7256> <7A76>
<7260> <7A7A>
<72DE> <7AAE>
<7300> <7ABA>
<731F> <7AC5>
<7325> <7AC7>
<7331> <7ACB>
<733E> <7AD2>
<7358> <7AE0>
<736E> <7AEA>
<737A> <7AEF>
<738B> <7AF9>
<7396> <7AFF>
<73E0> <7B26>
<741E> <7B46>
<7424> <7B49>
<7443> <7B56>
<746C> <7B6D>
<749F> <7B87>
<74C6> <7B97>
<74DD> <7BA1>
<74EE> <7BAD>
<7515> <7BC0>
<751B> <7BC4>
<7523> <7BC7>
<7527> <7BC9>
<75EC> <7C21>
<7648> <7C4C>
<764A> <7C4D>
<76A5> <7C73>
<76E6> <7C92>
<76FB> <7C9F>
<7717> <7CAE>
<773E> <7CBE>
<774A> <7CC5>
<77B9> <7CF4>
<77CC> <7CFB>
<77D3> <7D00>
<77DB> <7D04>
<77DD> <7D05>
<77E9> <7D0A>
<77F6> <7D10>
<77FE> <7D14>
<780A> <7D19>
<781F> <7D22>
<7835> <7D2F>
<7837> <7D30>
<7854> <7D40>
<7859> <7D42>
<7875> <7D50>
<78A1> <7D66>
<78AA> <7D6B>
<78B5> <7D71>
<78B7> <7D72>
<78C0> <7D76>
<78C6> <7D79>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<793C> <7DB1>
<795B> <7DBF>
<7973> <7DCA>
<797F> <7DCF>
<7986> <7DD2>
<7995> <7DDA>
<79A8> <7DE3>
<79B3> <7DE8>
<79B9> <7DEB>
<79C3> <7DEF>
<79E7> <7E01>
<7A48> <7E2E>
endbfchar
50 beginbfchar
<7A4D> <7E31>
<7A6A> <7E3D>
<7A72> <7E41>
<7A7D> <7E46>
<7A9A> <7E54>
<7AA7> <7E58>
<7ACA> <7E69>
<7B15> <7E8C>
<7B2E> <7E96>
<7BDC> <7F36>
<7C1C> <7F52>
<7C43> <7F6B>
<7C47> <7F6E>
<7C6E> <7F83>
<7C71> <7F85>
<7C7A> <7F8A>
<7CAF> <7FA9>
<7CC2> <7FB2>
<7D0B> <7FD2>
<7D6C> <7FFB>
<7D70> <7FFC>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DBE> <8026>
<7DDC> <8033>
<7DE2> <8036>
<7E20> <8056>
<7E29> <805A>
<7E5D> <8072>
<7E87> <8086>
<7EBB> <80A1>
<7F3F> <80E1>
<7F7B> <80FD>
<7F96> <810A>
<7FB4> <811A>
<7FD9> <812B>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<819E> <81FA>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<F325> <6368>
<F3A9> <6DFB>
<F402> <77E9>
<F414> <7A0B>
<F47B> <8087>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{6240}{48B4}{1000}\GC{624B}{48D0}{1000}\GC{624D}{48D3}{1000}\GC{6250}{48D6}{1000}\GC{627F}{491D}{1000}%
\GC{6284}{4924}{1000}\GC{628A}{492E}{1000}\GC{6298}{4942}{1000}\GC{62B5}{4966}{1000}\GC{62BD}{496E}{1000}%
\GC{62D8}{4999}{1000}\GC{62D9}{499B}{1000}\GC{6307}{49D7}{1000}\GC{6308}{49DA}{1000}\GC{6309}{49DD}{1000}%
\GC{6328}{4A09}{1000}\GC{632F}{4A16}{1000}\GC{633A}{4A27}{1000}\GC{6368}{F325}{1000}\GC{6377}{4A81}{1000}%
\GC{6388}{4A9F}{1000}\GC{6392}{4AAE}{1000}\GC{639B}{4ABE}{1000}\GC{63A1}{4AC7}{1000}\GC{63A2}{4ACA}{1000}%
\GC{63A8}{4AD6}{1000}\GC{63C6}{4B04}{1000}\GC{63D0}{4B13}{1000}\GC{63DA}{4B26}{1000}\GC{63DB}{4B29}{1000}%
\GC{63E1}{4B34}{1000}\GC{63ED}{4B49}{1000}\GC{63F2}{4B53}{1000}\GC{640D}{4B7C}{1000}\GC{643A}{4BD7}{1000}%
\GC{6458}{4C06}{1000}\GC{6469}{4C29}{1000}\GC{646D}{4C2F}{1000}\GC{647A}{4C48}{1000}\GC{6493}{4C6F}{1000}%
\GC{6497}{4C75}{1000}\GC{64AE}{4CA1}{1000}\GC{64BF}{4CC0}{1000}\GC{64DA}{4CF7}{1000}\GC{652F}{4DB1}{1000}%
\GC{6537}{4DBD}{1000}\GC{6539}{4DC0}{1000}\GC{653E}{4DC8}{1000}\GC{6545}{4DD0}{1000}\GC{6559}{4DEC}{1000}%
\GC{6563}{4DFA}{1000}\GC{656C}{4E07}{1000}\GC{6574}{4E11}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}%
\GC{6597}{4E51}{1000}\GC{659B}{4E56}{1000}\GC{659C}{4E58}{1000}\GC{65A4}{4E65}{1000}\GC{65AF}{4E72}{1000}%
\GC{65B0}{4E75}{1000}\GC{65B7}{4E84}{1000}\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}%
\GC{65CB}{4EAB}{1000}\GC{65E2}{4EDD}{1000}\GC{65E5}{4EE3}{1000}\GC{65EC}{4EEB}{1000}\GC{6602}{4F0B}{1000}%
\GC{6609}{4F18}{1000}\GC{660C}{4F1D}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}\GC{6614}{4F2B}{1000}%
\GC{661F}{4F3A}{1000}\GC{6625}{4F46}{1000}\GC{6627}{4F48}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}%
\GC{664B}{4F78}{1000}\GC{664F}{4F7E}{1000}\GC{666F}{4FAD}{1000}\GC{6677}{4FB8}{1000}\GC{6697}{4FE8}{1000}%
\GC{66C6}{503A}{1000}\GC{66C9}{5040}{1000}\GC{66F0}{5085}{1000}\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}%
\GC{66F9}{5092}{1000}\GC{66FE}{509A}{1000}\GC{6700}{50A1}{1000}\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}%
\GC{6709}{50B3}{1000}\GC{670B}{50B5}{1000}\GC{6712}{50BF}{1000}\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}%
\GC{671E}{50D9}{1000}\GC{6728}{50EE}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}%
\GC{6731}{50F9}{1000}\GC{6734}{50FE}{1000}\GC{674E}{5121}{1000}\GC{6750}{5123}{1000}\GC{675F}{5135}{1000}%
\GC{6765}{513D}{1000}\GC{6771}{514C}{1000}\GC{6790}{517F}{1000}\GC{6797}{518B}{1000}\GC{679A}{518F}{1000}%
\GC{679C}{5191}{1000}\GC{67D0}{51DC}{1000}\GC{67E5}{51FC}{1000}\GC{67F0}{520D}{1000}\GC{6839}{527B}{1000}%
\GC{683C}{527E}{1000}\GC{6842}{5289}{1000}\GC{6843}{528A}{1000}\GC{689D}{5317}{1000}\GC{68A1}{5320}{1000}%
\GC{68A8}{532E}{1000}\GC{68AF}{533A}{1000}\GC{68C4}{535B}{1000}\GC{68CB}{5366}{1000}\GC{68F1}{53AE}{1000}%
\GC{690E}{53EF}{1000}\GC{6912}{53F4}{1000}\GC{694A}{544E}{1000}\GC{695A}{5465}{1000}\GC{696E}{548E}{1000}%
\GC{6975}{549E}{1000}\GC{69B4}{550F}{1000}\GC{69E9}{5573}{1000}\GC{6A02}{55A3}{1000}\GC{6A13}{55C1}{1000}%
\GC{6A19}{55CC}{1000}\GC{6A1E}{55D8}{1000}\GC{6A23}{55E0}{1000}\GC{6A2A}{55ED}{1000}\GC{6A48}{561C}{1000}%
\GC{6A5F}{564B}{1000}\GC{6A6B}{5663}{1000}\GC{6B0A}{5784}{1000}\GC{6B20}{57AE}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B32}{57CB}{1000}\GC{6B5F}{5825}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}\GC{6B64}{582F}{1000}%
\GC{6B65}{5831}{1000}\GC{6B66}{5832}{1000}\GC{6B72}{5847}{1000}\GC{6B74}{584A}{1000}\GC{6B77}{584F}{1000}%
\GC{6B78}{5850}{1000}\GC{6BB5}{58AB}{1000}\GC{6BB7}{58AF}{1000}\GC{6BBC}{58BA}{1000}\GC{6BCB}{58DA}{1000}%
\GC{6BCD}{58E0}{1000}\GC{6BCE}{58E2}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BDB}{5900}{1000}%
\GC{6BEB}{5916}{1000}\GC{6C04}{593F}{1000}\GC{6C0F}{5954}{1000}\GC{6C11}{5959}{1000}\GC{6C23}{5976}{1000}%
\GC{6C34}{598F}{1000}\GC{6C37}{5992}{1000}\GC{6C42}{599E}{1000}\GC{6C72}{59E3}{1000}\GC{6C96}{5A1E}{1000}%
\GC{6C99}{5A24}{1000}\GC{6CB3}{5A47}{1000}\GC{6CBB}{5A53}{1000}\GC{6CBD}{5A55}{1000}\GC{6CD5}{5A77}{1000}%
\GC{6D0B}{5AC6}{1000}\GC{6D1B}{5AD9}{1000}\GC{6D2A}{5AED}{1000}\GC{6D41}{5B12}{1000}\GC{6D59}{5B2C}{1000}%
\GC{6D6E}{5B4D}{1000}\GC{6D77}{5B5A}{1000}\GC{6D88}{5B6F}{1000}\GC{6D89}{5B71}{1000}\GC{6DB5}{5BB3}{1000}%
\GC{6DC6}{5BCF}{1000}\GC{6DEE}{5C1B}{1000}\GC{6DF1}{5C24}{1000}\GC{6DF3}{5C29}{1000}\GC{6DF5}{5C2C}{1000}%
\GC{6DF7}{5C31}{1000}\GC{6DFA}{5C35}{1000}\GC{6DFB}{F3A9}{1000}\GC{6E1B}{5C61}{1000}\GC{6E20}{5C6B}{1000}%
\GC{6E2C}{5C80}{1000}\GC{6E38}{5C97}{1000}\GC{6E3A}{5C9B}{1000}\GC{6E6F}{5CF5}{1000}\GC{6E90}{5D22}{1000}%
\GC{6E96}{5D2B}{1000}\GC{6E9D}{5D38}{1000}\GC{6EC9}{5D8A}{1000}\GC{6ECB}{5D8E}{1000}\GC{6EEF}{5DD1}{1000}%
\GC{6EFF}{5DEF}{1000}\GC{6F14}{5E17}{1000}\GC{6F20}{5E2E}{1000}\GC{6F22}{5E31}{1000}\GC{6F38}{5E57}{1000}%
\GC{6F5C}{5E99}{1000}\GC{6F97}{5EF9}{1000}\GC{6FDF}{5F76}{1000}\GC{6FEC}{5F8F}{1000}\GC{6FF6}{5FA2}{1000}%
\GC{706B}{6089}{1000}\GC{70BA}{6125}{1000}\GC{7109}{61B3}{1000}\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}%
\GC{7149}{6231}{1000}\GC{7167}{6276}{1000}\GC{7169}{627B}{1000}\GC{719F}{62EB}{1000}\GC{71D5}{6367}{1000}%
\GC{7236}{6432}{1000}\GC{723B}{643B}{1000}\GC{723E}{643E}{1000}\GC{7248}{6453}{1000}\GC{7256}{6471}{1000}%
\GC{7259}{647D}{1000}\GC{725B}{6482}{1000}\GC{7267}{6493}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}%
\GC{72F9}{6568}{1000}\GC{7336}{65CD}{1000}\GC{7372}{6638}{1000}\GC{7384}{665E}{1000}\GC{7387}{6665}{1000}%
\GC{738B}{666A}{1000}\GC{73E0}{66D7}{1000}\GC{73E5}{66E3}{1000}\GC{7406}{6712}{1000}\GC{7457}{679A}{1000}%
\GC{746A}{67C0}{1000}\GC{749E}{681C}{1000}\GC{74DC}{6890}{1000}\GC{7501}{68ED}{1000}\GC{751A}{692C}{1000}%
\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}\GC{7532}{694F}{1000}%
\GC{754C}{6975}{1000}\GC{7552}{697E}{1000}\GC{7559}{6987}{1000}\GC{755D}{698E}{1000}\GC{7565}{699D}{1000}%
\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}\GC{7586}{69CD}{1000}\GC{7587}{69CE}{1000}%
\GC{758A}{69D2}{1000}\GC{758B}{69D3}{1000}\GC{7591}{69DC}{1000}\GC{75C5}{6A37}{1000}\GC{7678}{6BAE}{1000}%
\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{7684}{6BBC}{1000}\GC{7686}{6BC0}{1000}%
\GC{76AE}{6BFE}{1000}\GC{76C2}{6C1A}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76D6}{6C38}{1000}%
\GC{76E1}{6C4A}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{7701}{6C83}{1000}%
\GC{770B}{6C91}{1000}\GC{771F}{6CAB}{1000}\GC{773C}{6CD5}{1000}\GC{7740}{6CDC}{1000}\GC{77E3}{6DEE}{1000}%
\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}\GC{77EC}{6DFC}{1000}\GC{77ED}{6DFD}{1000}\GC{77F3}{6E0B}{1000}%
\GC{7802}{6E1E}{1000}\GC{7834}{6E6A}{1000}\GC{7843}{6E7D}{1000}\GC{786F}{6EB3}{1000}\GC{788C}{6EE1}{1000}%
\GC{7926}{6FEA}{1000}\GC{793A}{700F}{1000}\GC{7956}{7044}{1000}\GC{7957}{7047}{1000}\GC{795D}{7052}{1000}%
\GC{795E}{7054}{1000}\GC{798E}{70AF}{1000}\GC{79AE}{70F2}{1000}\GC{79B9}{7107}{1000}\GC{79C9}{7124}{1000}%
\GC{79CB}{7127}{1000}\GC{79ED}{7160}{1000}\GC{79FB}{7171}{1000}\GC{7A05}{7182}{1000}\GC{7A0B}{F414}{1000}%
\GC{7A0D}{7191}{1000}\GC{7A1C}{71AB}{1000}\GC{7A31}{71D3}{1000}\GC{7A3D}{71EB}{1000}\GC{7A40}{71F1}{1000}%
\GC{7A4C}{7209}{1000}\GC{7A4D}{720A}{1000}\GC{7A70}{7249}{1000}\GC{7A76}{7256}{1000}\GC{7A7A}{7260}{1000}%
\GC{7AAE}{72DE}{1000}\GC{7ABA}{7300}{1000}\GC{7AC5}{731F}{1000}\GC{7AC7}{7325}{1000}\GC{7ACB}{7331}{1000}%
\GC{7AD2}{733E}{1000}\GC{7AE0}{7358}{1000}\GC{7AEA}{736E}{1000}\GC{7AEF}{737A}{1000}\GC{7AF9}{738B}{1000}%
\GC{7AFF}{7396}{1000}\GC{7B26}{73E0}{1000}\GC{7B46}{741E}{1000}\GC{7B49}{7424}{1000}\GC{7B56}{7443}{1000}%
\GC{7B6D}{746C}{1000}\GC{7B87}{749F}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}\GC{7BAD}{74EE}{1000}%
\GC{7BC0}{7515}{1000}\GC{7BC4}{751B}{1000}\GC{7BC7}{7523}{1000}\GC{7BC9}{7527}{1000}\GC{7C21}{75EC}{1000}%
\GC{7C4C}{7648}{1000}\GC{7C4D}{764A}{1000}\GC{7C73}{76A5}{1000}\GC{7C92}{76E6}{1000}\GC{7C9F}{76FB}{1000}%
\GC{7CAE}{7717}{1000}\GC{7CBE}{773E}{1000}\GC{7CC5}{774A}{1000}\GC{7CF4}{77B9}{1000}\GC{7CFB}{77CC}{1000}%
\GC{7D00}{77D3}{1000}\GC{7D04}{77DB}{1000}\GC{7D05}{77DD}{1000}\GC{7D0A}{77E9}{1000}\GC{7D10}{77F6}{1000}%
\GC{7D14}{77FE}{1000}\GC{7D19}{780A}{1000}\GC{7D22}{781F}{1000}\GC{7D2F}{7835}{1000}\GC{7D30}{7837}{1000}%
\GC{7D40}{7854}{1000}\GC{7D42}{7859}{1000}\GC{7D50}{7875}{1000}\GC{7D66}{78A1}{1000}\GC{7D6B}{78AA}{1000}%
\GC{7D71}{78B5}{1000}\GC{7D72}{78B7}{1000}\GC{7D76}{78C0}{1000}\GC{7D79}{78C6}{1000}\GC{7D93}{78F9}{1000}%
\GC{7D9C}{790D}{1000}\GC{7DAD}{7933}{1000}\GC{7DB1}{793C}{1000}\GC{7DBF}{795B}{1000}\GC{7DCA}{7973}{1000}%
\GC{7DCF}{797F}{1000}\GC{7DD2}{7986}{1000}\GC{7DDA}{7995}{1000}\GC{7DE3}{79A8}{1000}\GC{7DE8}{79B3}{1000}%
\GC{7DEB}{79B9}{1000}\GC{7DEF}{79C3}{1000}\GC{7E01}{79E7}{1000}\GC{7E2E}{7A48}{1000}\GC{7E31}{7A4D}{1000}%
\GC{7E3D}{7A6A}{1000}\GC{7E41}{7A72}{1000}\GC{7E46}{7A7D}{1000}\GC{7E54}{7A9A}{1000}\GC{7E58}{7AA7}{1000}%
\GC{7E69}{7ACA}{1000}\GC{7E8C}{7B15}{1000}\GC{7E96}{7B2E}{1000}\GC{7F36}{7BDC}{1000}\GC{7F52}{7C1C}{1000}%
\GC{7F6B}{7C43}{1000}\GC{7F6E}{7C47}{1000}\GC{7F83}{7C6E}{1000}\GC{7F85}{7C71}{1000}\GC{7F8A}{7C7A}{1000}%
\GC{7FA9}{7CAF}{1000}\GC{7FB2}{7CC2}{1000}\GC{7FD2}{7D0B}{1000}\GC{7FFB}{7D6C}{1000}\GC{7FFC}{7D70}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8026}{7DBE}{1000}\GC{8033}{7DDC}{1000}%
\GC{8036}{7DE2}{1000}\GC{8056}{7E20}{1000}\GC{805A}{7E29}{1000}\GC{8072}{7E5D}{1000}\GC{8086}{7E87}{1000}%
\GC{8087}{F47B}{1000}\GC{80A1}{7EBB}{1000}\GC{80E1}{7F3F}{1000}\GC{80FD}{7F7B}{1000}\GC{810A}{7F96}{1000}%
\GC{811A}{7FB4}{1000}\GC{812B}{7FD9}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}%
\GC{81FA}{819E}{1000}\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}%
\GlyphSourceBegin{TC}{2}{JMNPAM+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<81C0> <820D>
<8206> <822C>
<82AD> <826E>
<82B3> <8272>
<8371> <82D0>
<8390> <82DF>
<83A1> <82E5>
<8469> <8340>
<8476> <8345>
<84BF> <8373>
<84F0> <838A>
<8542> <83AB>
<864E> <842C>
<867B> <843D>
<86B5> <8457>
<8750> <8499>
<87D1> <84CB>
<87D6> <84CD>
<88A4> <8521>
<8993> <8584>
<8A74> <85DD>
<8AC3> <85FB>
<8B9C> <8655>
<8BA5> <865B>
<8BA7> <865C>
<8BB0> <865F>
<8BC4> <8667>
<8E48> <87EC>
<8EB1> <8822>
<8EDD> <8836>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F23> <8861>
<8F27> <8863>
<8F2E> <8868>
<8F40> <8870>
<8FDC> <88C1>
<9000> <88D2>
<905B> <88F9>
<9065> <88FD>
<9076> <8907>
<914C> <895F>
<917A> <8972>
<919B> <897F>
<919F> <8981>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<922F> <89DA>
<9242> <89E3>
<924A> <89E7>
<9280> <8A00>
<928F> <8A08>
<92AC> <8A16>
<92B1> <8A18>
<92CA> <8A23>
<92DE> <8A2D>
<92E5> <8A31>
<92FA> <8A3B>
<9346> <8A5E>
<9356> <8A66>
<935D> <8A69>
<9365> <8A6D>
<9370> <8A72>
<9372> <8A73>
<93CA> <8A9E>
<93CE> <8AA0>
<93DD> <8AA6>
<93E6> <8AAA>
<93F7> <8AB2>
<9448> <8AD6>
<9496> <8AF8>
<94B1> <8B02>
<94EE> <8B19>
<9585> <8B58>
<958D> <8B5C>
<95B3> <8B6C>
<95FA> <8B8A>
<96C3> <8C37>
<96E4> <8C46>
<96E7> <8C48>
<96F4> <8C50>
<96FC> <8C55>
<9713> <8C61>
<9777> <8C9E>
<977A> <8CA0>
<977C> <8CA2>
<9787> <8CA8>
<9788> <8CA9>
<978D> <8CAB>
<9798> <8CB4>
<979C> <8CB7>
<979D> <8CB8>
<97A1> <8CBB>
<97A2> <8CBC>
<97A8> <8CBF>
endbfchar
100 beginbfchar
<97B6> <8CC7>
<97C8> <8CD3>
<97D4> <8CDB>
<97E1> <8CE3>
<97E2> <8CE4>
<97EC> <8CEA>
<980B> <8CFE>
<9816> <8D05>
<988B> <8D64>
<98C3> <8D85>
<98CA> <8D8A>
<991D> <8DB3>
<9972> <8DEF>
<9A05> <8E4A>
<9AC3> <8EAB>
<9B04> <8ECA>
<9B07> <8ECD>
<9B4F> <8F03>
<9B51> <8F05>
<9B57> <8F09>
<9B65> <8F12>
<9B68> <8F15>
<9B74> <8F19>
<9B7A> <8F1D>
<9B94> <8F2A>
<9BB0> <8F38>
<9BBA> <8F3F>
<9BD1> <8F49>
<9C40> <8F9B>
<9C5B> <8FA8>
<9C68> <8FB0>
<9C97> <8FC2>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9D09> <8FF0>
<9D37> <9000>
<9D5E> <900F>
<9D61> <9010>
<9D68> <9013>
<9D7D> <901A>
<9D90> <9020>
<9D99> <9022>
<9D9C> <9023>
<9DC0> <9032>
<9DD4> <9039>
<9DEA> <9042>
<9DF7> <9047>
<9DFE> <904A>
<9E01> <904B>
<9E07> <904D>
<9E0B> <904E>
<9E1B> <9053>
<9E1E> <9054>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9E80> <9077>
<9E83> <9078>
<9EA6> <9083>
<9EA9> <9084>
<9EB6> <9089>
<9EF0> <90AA>
<9EFE> <90B5>
<9F3F> <90E1>
<9F44> <90E4>
<9F49> <90E8>
<9F53> <90ED>
<9F6B> <90FD>
<9F80> <9109>
<9FC4> <912D>
<9FCC> <9130>
<A00C> <914D>
<A016> <9152>
<A0FA> <91B5>
<A12E> <91CB>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A140> <91DC>
<A186> <920E>
<A192> <9214>
<A1A5> <921E>
<A207> <9264>
<A22E> <9280>
<A236> <9285>
<A250> <9296>
<A2DB> <92EA>
<A307> <9304>
<A32B> <9319>
<A33A> <9320>
<A33C> <9322>
<A342> <9326>
<A34A> <932B>
<A350> <932F>
<A353> <9332>
<A3D8> <937E>
<A405> <9396>
<A437> <93AE>
endbfchar
95 beginbfchar
<A498> <93E1>
<A6BC> <9577>
<A6C8> <9580>
<A6D2> <9589>
<A6D4> <958B>
<A6DA> <958E>
<A6DB> <958F>
<A6E1> <9593>
<A767> <95E1>
<A7D4> <963F>
<A7DB> <9644>
<A7E7> <964D>
<A801> <965E>
<A808> <9663>
<A809> <9664>
<A81D> <9670>
<A823> <9673>
<A836> <967D>
<A845> <9685>
<A84F> <968A>
<A85A> <968F>
<A85B> <9690>
<A860> <9694>
<A86D> <969B>
<A874> <96A0>
<A884> <96A8>
<A897> <96B1>
<A8A4> <96B7>
<A8AD> <96BB>
<A8BD> <96C4>
<A8C0> <96C5>
<A8C3> <96C6>
<A8E3> <96D6>
<A8EB> <96D9>
<A8F3> <96DC>
<A8F8> <96DE>
<A901> <96E2>
<A903> <96E3>
<A929> <96F6>
<AA0D> <9752>
<AA1A> <9759>
<AA26> <975E>
<AA33> <9762>
<AA3C> <9769>
<AA91> <97A0>
<AB33> <97F3>
<AB51> <9802>
<AB57> <9806>
<AB59> <9808>
<AB65> <9811>
<AB93> <982D>
<AB9E> <9834>
<ABC5> <984C>
<ABD2> <9854>
<ABDB> <985B>
<ABE2> <985E>
<AC01> <986F>
<AC44> <98A8>
<ACE1> <98F2>
<AD3F> <9918>
<ADE1> <9952>
<AE42> <9996>
<AE46> <9999>
<AE74> <99AC>
<AE7E> <99B3>
<AF63> <9A40>
<AF70> <9A45>
<B07C> <9AD4>
<B089> <9AD8>
<B08B> <9AD9>
<B194> <9B4F>
<B477> <9D3B>
<B4AF> <9D5D>
<B565> <9DC4>
<B6EE> <9EA5>
<B741> <9EC3>
<B742> <9EC4>
<B758> <9ECD>
<B760> <9ED1>
<B761> <9ED2>
<B766> <9ED4>
<B76E> <9ED8>
<B77A> <9EDE>
<B7E5> <9F0E>
<B868> <9F4A>
<B92A> <9F9C>
<B931> <9FA0>
<E65F> <FF01>
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<F4D0> <8846>
<F512> <8D77>
<F515> <8DDD>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{820D}{81C0}{1000}\GC{822C}{8206}{1000}\GC{826E}{82AD}{1000}\GC{8272}{82B3}{1000}\GC{82D0}{8371}{1000}%
\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}\GC{8340}{8469}{1000}\GC{8345}{8476}{1000}\GC{8373}{84BF}{1000}%
\GC{838A}{84F0}{1000}\GC{83AB}{8542}{1000}\GC{842C}{864E}{1000}\GC{843D}{867B}{1000}\GC{8457}{86B5}{1000}%
\GC{8499}{8750}{1000}\GC{84CB}{87D1}{1000}\GC{84CD}{87D6}{1000}\GC{8521}{88A4}{1000}\GC{8584}{8993}{1000}%
\GC{85DD}{8A74}{1000}\GC{85FB}{8AC3}{1000}\GC{8655}{8B9C}{1000}\GC{865B}{8BA5}{1000}\GC{865C}{8BA7}{1000}%
\GC{865F}{8BB0}{1000}\GC{8667}{8BC4}{1000}\GC{87EC}{8E48}{1000}\GC{8822}{8EB1}{1000}\GC{8836}{8EDD}{1000}%
\GC{8846}{F4D0}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}\GC{8861}{8F23}{1000}%
\GC{8863}{8F27}{1000}\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}\GC{88C1}{8FDC}{1000}\GC{88D2}{9000}{1000}%
\GC{88F9}{905B}{1000}\GC{88FD}{9065}{1000}\GC{8907}{9076}{1000}\GC{895F}{914C}{1000}\GC{8972}{917A}{1000}%
\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}\GC{8996}{91C2}{1000}%
\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89DA}{922F}{1000}\GC{89E3}{9242}{1000}%
\GC{89E7}{924A}{1000}\GC{8A00}{9280}{1000}\GC{8A08}{928F}{1000}\GC{8A16}{92AC}{1000}\GC{8A18}{92B1}{1000}%
\GC{8A23}{92CA}{1000}\GC{8A2D}{92DE}{1000}\GC{8A31}{92E5}{1000}\GC{8A3B}{92FA}{1000}\GC{8A5E}{9346}{1000}%
\GC{8A66}{9356}{1000}\GC{8A69}{935D}{1000}\GC{8A6D}{9365}{1000}\GC{8A72}{9370}{1000}\GC{8A73}{9372}{1000}%
\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}\GC{8AA6}{93DD}{1000}\GC{8AAA}{93E6}{1000}\GC{8AB2}{93F7}{1000}%
\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8B02}{94B1}{1000}\GC{8B19}{94EE}{1000}\GC{8B58}{9585}{1000}%
\GC{8B5C}{958D}{1000}\GC{8B6C}{95B3}{1000}\GC{8B8A}{95FA}{1000}\GC{8C37}{96C3}{1000}\GC{8C46}{96E4}{1000}%
\GC{8C48}{96E7}{1000}\GC{8C50}{96F4}{1000}\GC{8C55}{96FC}{1000}\GC{8C61}{9713}{1000}\GC{8C9E}{9777}{1000}%
\GC{8CA0}{977A}{1000}\GC{8CA2}{977C}{1000}\GC{8CA8}{9787}{1000}\GC{8CA9}{9788}{1000}\GC{8CAB}{978D}{1000}%
\GC{8CB4}{9798}{1000}\GC{8CB7}{979C}{1000}\GC{8CB8}{979D}{1000}\GC{8CBB}{97A1}{1000}\GC{8CBC}{97A2}{1000}%
\GC{8CBF}{97A8}{1000}\GC{8CC7}{97B6}{1000}\GC{8CD3}{97C8}{1000}\GC{8CDB}{97D4}{1000}\GC{8CE3}{97E1}{1000}%
\GC{8CE4}{97E2}{1000}\GC{8CEA}{97EC}{1000}\GC{8CFE}{980B}{1000}\GC{8D05}{9816}{1000}\GC{8D64}{988B}{1000}%
\GC{8D77}{F512}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}\GC{8DB3}{991D}{1000}\GC{8DDD}{F515}{1000}%
\GC{8DEF}{9972}{1000}\GC{8E4A}{9A05}{1000}\GC{8EAB}{9AC3}{1000}\GC{8ECA}{9B04}{1000}\GC{8ECD}{9B07}{1000}%
\GC{8F03}{9B4F}{1000}\GC{8F05}{9B51}{1000}\GC{8F09}{9B57}{1000}\GC{8F12}{9B65}{1000}\GC{8F15}{9B68}{1000}%
\GC{8F19}{9B74}{1000}\GC{8F1D}{9B7A}{1000}\GC{8F2A}{9B94}{1000}\GC{8F38}{9BB0}{1000}\GC{8F3F}{9BBA}{1000}%
\GC{8F49}{9BD1}{1000}\GC{8F9B}{9C40}{1000}\GC{8FA8}{9C5B}{1000}\GC{8FB0}{9C68}{1000}\GC{8FC2}{9C97}{1000}%
\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}\GC{8FF0}{9D09}{1000}\GC{9000}{9D37}{1000}\GC{900F}{9D5E}{1000}%
\GC{9010}{9D61}{1000}\GC{9013}{9D68}{1000}\GC{901A}{9D7D}{1000}\GC{9020}{9D90}{1000}\GC{9022}{9D99}{1000}%
\GC{9023}{9D9C}{1000}\GC{9032}{9DC0}{1000}\GC{9039}{9DD4}{1000}\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}%
\GC{904A}{9DFE}{1000}\GC{904B}{9E01}{1000}\GC{904D}{9E07}{1000}\GC{904E}{9E0B}{1000}\GC{9053}{9E1B}{1000}%
\GC{9054}{9E1E}{1000}\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}\GC{9069}{9E59}{1000}\GC{9077}{9E80}{1000}%
\GC{9078}{9E83}{1000}\GC{9083}{9EA6}{1000}\GC{9084}{9EA9}{1000}\GC{9089}{9EB6}{1000}\GC{90AA}{9EF0}{1000}%
\GC{90B5}{9EFE}{1000}\GC{90E1}{9F3F}{1000}\GC{90E4}{9F44}{1000}\GC{90E8}{9F49}{1000}\GC{90ED}{9F53}{1000}%
\GC{90FD}{9F6B}{1000}\GC{9109}{9F80}{1000}\GC{912D}{9FC4}{1000}\GC{9130}{9FCC}{1000}\GC{914D}{A00C}{1000}%
\GC{9152}{A016}{1000}\GC{91B5}{A0FA}{1000}\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}%
\GC{91CF}{A132}{1000}\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}\GC{91DC}{A140}{1000}\GC{920E}{A186}{1000}%
\GC{9214}{A192}{1000}\GC{921E}{A1A5}{1000}\GC{9264}{A207}{1000}\GC{9280}{A22E}{1000}\GC{9285}{A236}{1000}%
\GC{9296}{A250}{1000}\GC{92EA}{A2DB}{1000}\GC{9304}{A307}{1000}\GC{9319}{A32B}{1000}\GC{9320}{A33A}{1000}%
\GC{9322}{A33C}{1000}\GC{9326}{A342}{1000}\GC{932B}{A34A}{1000}\GC{932F}{A350}{1000}\GC{9332}{A353}{1000}%
\GC{937E}{A3D8}{1000}\GC{9396}{A405}{1000}\GC{93AE}{A437}{1000}\GC{93E1}{A498}{1000}\GC{9577}{A6BC}{1000}%
\GC{9580}{A6C8}{1000}\GC{9589}{A6D2}{1000}\GC{958B}{A6D4}{1000}\GC{958E}{A6DA}{1000}\GC{958F}{A6DB}{1000}%
\GC{9593}{A6E1}{1000}\GC{95E1}{A767}{1000}\GC{963F}{A7D4}{1000}\GC{9644}{A7DB}{1000}\GC{964D}{A7E7}{1000}%
\GC{965E}{A801}{1000}\GC{9663}{A808}{1000}\GC{9664}{A809}{1000}\GC{9670}{A81D}{1000}\GC{9673}{A823}{1000}%
\GC{967D}{A836}{1000}\GC{9685}{A845}{1000}\GC{968A}{A84F}{1000}\GC{968F}{A85A}{1000}\GC{9690}{A85B}{1000}%
\GC{9694}{A860}{1000}\GC{969B}{A86D}{1000}\GC{96A0}{A874}{1000}\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}%
\GC{96B7}{A8A4}{1000}\GC{96BB}{A8AD}{1000}\GC{96C4}{A8BD}{1000}\GC{96C5}{A8C0}{1000}\GC{96C6}{A8C3}{1000}%
\GC{96D6}{A8E3}{1000}\GC{96D9}{A8EB}{1000}\GC{96DC}{A8F3}{1000}\GC{96DE}{A8F8}{1000}\GC{96E2}{A901}{1000}%
\GC{96E3}{A903}{1000}\GC{96F6}{A929}{1000}\GC{9752}{AA0D}{1000}\GC{9759}{AA1A}{1000}\GC{975E}{AA26}{1000}%
\GC{9762}{AA33}{1000}\GC{9769}{AA3C}{1000}\GC{97A0}{AA91}{1000}\GC{97F3}{AB33}{1000}\GC{9802}{AB51}{1000}%
\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}\GC{9811}{AB65}{1000}\GC{982D}{AB93}{1000}\GC{9834}{AB9E}{1000}%
\GC{984C}{ABC5}{1000}\GC{9854}{ABD2}{1000}\GC{985B}{ABDB}{1000}\GC{985E}{ABE2}{1000}\GC{986F}{AC01}{1000}%
\GC{98A8}{AC44}{1000}\GC{98F2}{ACE1}{1000}\GC{9918}{AD3F}{1000}\GC{9952}{ADE1}{1000}\GC{9996}{AE42}{1000}%
\GC{9999}{AE46}{1000}\GC{99AC}{AE74}{1000}\GC{99B3}{AE7E}{1000}\GC{9A40}{AF63}{1000}\GC{9A45}{AF70}{1000}%
\GC{9AD4}{B07C}{1000}\GC{9AD8}{B089}{1000}\GC{9AD9}{B08B}{1000}\GC{9B4F}{B194}{1000}\GC{9D3B}{B477}{1000}%
\GC{9D5D}{B4AF}{1000}\GC{9DC4}{B565}{1000}\GC{9EA5}{B6EE}{1000}\GC{9EC3}{B741}{1000}\GC{9EC4}{B742}{1000}%
\GC{9ECD}{B758}{1000}\GC{9ED1}{B760}{1000}\GC{9ED2}{B761}{1000}\GC{9ED4}{B766}{1000}\GC{9ED8}{B76E}{1000}%
\GC{9EDE}{B77A}{1000}\GC{9F0E}{B7E5}{1000}\GC{9F4A}{B868}{1000}\GC{9F9C}{B92A}{1000}\GC{9FA0}{B931}{1000}%
\GC{FF01}{E65F}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}%

\GlyphSourceBegin{TCB}{0}{WZZGZB+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0582> <3007>
<0E92> <3898>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<254D> <4E19>
<255B> <4E24>
<2565> <4E2D>
<258E> <4E4B>
<259E> <4E57>
<25A1> <4E59>
<25A6> <4E5D>
<25D0> <4E7E>
<25E5> <4E8C>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<260B> <4EA4>
<2619> <4EAC>
<2633> <4EBA>
<2647> <4ECA>
<266C> <4EE5>
<2681> <4EF2>
<26F9> <4F4D>
<2771> <4F9D>
<278B> <4FAF>
<2822> <500D>
<282A> <5012>
<2839> <5019>
<2843> <501F>
<29D7> <50F9>
<29E2> <5100>
<29EB> <5104>
<2A58> <5140>
<2A5D> <5143>
<2A62> <5146>
<2A66> <5149>
<2A99> <5169>
<2AA0> <516B>
<2AA5> <516D>
<2AAB> <5171>
<2AB9> <517C>
<2B36> <51CF>
<2B8D> <5206>
<2BAA> <521D>
<2BB5> <5225>
<2BEE> <524D>
<2C7C> <529F>
<2C7D> <52A0>
<2D07> <52FA>
<2D0C> <52FE>
<2D32> <5316>
<2D4C> <5323>
<2D78> <5339>
<2D93> <5347>
<2DBA> <5366>
<2DD0> <5374>
<2E0C> <539F>
<2E3D> <53BB>
<2E4A> <53C3>
<2E52> <53C8>
<2E58> <53CD>
<2E62> <53D4>
<2E7A> <53E3>
<2E7B> <53E4>
<2E7C> <53E5>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<3080> <5546>
<308C> <554F>
<309E> <555A>
<3271> <5668>
<333E> <56D9>
<3342> <56DB>
<334A> <56E0>
<339F> <5713>
<33A3> <5716>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<340E> <5764>
<345E> <579C>
<34FF> <5806>
<36CF> <5916>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<378D> <5982>
endbfchar
100 beginbfchar
<3818> <59BB>
<3BEC> <5B50>
<3BFF> <5B5F>
<3C05> <5B63>
<3C2B> <5B78>
<3C73> <5B9A>
<3C97> <5BAE>
<3D0E> <5BE6>
<3D1B> <5BEB>
<3D37> <5BF8>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3DA5> <5C3A>
<3DAA> <5C3E>
<411C> <5DE6>
<4143> <5E03>
<4190> <5E36>
<4193> <5E38>
<41EE> <5E73>
<422B> <5E95>
<4248> <5EA6>
<428E> <5EC9>
<42CD> <5EE3>
<4324> <5F0F>
<432F> <5F15>
<43E7> <5F71>
<442D> <5F9E>
<443B> <5FA7>
<4441> <5FAA>
<44CC> <5FFD>
<4578> <606F>
<4860> <620A>
<4869> <6210>
<4924> <6284>
<492E> <628A>
<49DD> <6309>
<4A09> <6328>
<4B7C> <640D>
<4CA1> <64AE>
<4DC0> <6539>
<4E11> <6574>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E56> <659B>
<4E65> <65A4>
<4E75> <65B0>
<4E88> <65B9>
<4EE3> <65E5>
<4F2A> <6613>
<4F3A> <661F>
<4FAD> <666F>
<5085> <66F0>
<5091> <66F8>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50BF> <6712>
<50F1> <672B>
<50F3> <672C>
<5135> <675F>
<517F> <6790>
<527E> <683C>
<533A> <68AF>
<549E> <6975>
<55CC> <6A19>
<5663> <6A6B>
<5784> <6B0A>
<57B1> <6B21>
<582D> <6B63>
<5831> <6B65>
<5832> <6B66>
<5850> <6B78>
<58BA> <6BBC>
<58E0> <6BCD>
<5916> <6BEB>
<5976> <6C23>
<599E> <6C42>
<5A47> <6CB3>
<5A77> <6CD5>
<5AD9> <6D1B>
<5B12> <6D41>
<5B6F> <6D88>
<5C24> <6DF1>
<5C61> <6E1B>
<5C80> <6E2C>
<5D22> <6E90>
<5D2B> <6E96>
<5E17> <6F14>
<61E5> <7121>
<6496> <7269>
<6665> <7387>
<66D7> <73E0>
<6712> <7406>
<6933> <751F>
<693F> <7528>
<694D> <7530>
endbfchar
100 beginbfchar
<694F> <7532>
<697E> <7552>
<6987> <7559>
<699D> <7565>
<69AE> <7570>
<6BB5> <767E>
<6C23> <76C8>
<6C27> <76CA>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6CD5> <773C>
<6E0B> <77F3>
<71AB> <7A1C>
<720A> <7A4D>
<731F> <7AC5>
<7331> <7ACB>
<7358> <7AE0>
<737A> <7AEF>
<7443> <7B56>
<746C> <7B6D>
<74C6> <7B97>
<74EE> <7BAD>
<751B> <7BC4>
<7648> <7C4C>
<764A> <7C4D>
<76A5> <7C73>
<76FB> <7C9F>
<77DB> <7D04>
<77F6> <7D10>
<77FE> <7D14>
<7835> <7D2F>
<7875> <7D50>
<78AA> <7D6B>
<78B5> <7D71>
<78B7> <7D72>
<790D> <7D9C>
<793C> <7DB1>
<797F> <7DCF>
<7995> <7DDA>
<79B9> <7DEB>
<7A4D> <7E31>
<7A6A> <7E3D>
<7B15> <7E8C>
<7C43> <7F6B>
<7C6E> <7F83>
<7CAF> <7FA9>
<7D6C> <7FFB>
<7D81> <8005>
<7D8C> <800C>
<7DDC> <8033>
<7EBB> <80A1>
<7F96> <810A>
<7FB4> <811A>
<7FD9> <812B>
<8371> <82D0>
<8476> <8345>
<8BA5> <865B>
<8E48> <87EC>
<8F05> <884D>
<8F0F> <8853>
<8F23> <8861>
<8F2E> <8868>
<8F40> <8870>
<8FDC> <88C1>
<921B> <89D2>
<92CA> <8A23>
<93E6> <8AAA>
<93F7> <8AB2>
<9448> <8AD6>
<9496> <8AF8>
<95FA> <8B8A>
<9713> <8C61>
<977A> <8CA0>
<978D> <8CAB>
<98C3> <8D85>
<991D> <8DB3>
<9AC3> <8EAB>
<9B4F> <8F03>
<9BB0> <8F38>
<9C68> <8FB0>
<9D37> <9000>
<9D68> <9013>
<9D7D> <901A>
<9DC0> <9032>
<9E07> <904D>
<9E1B> <9053>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9EA9> <9084>
<A00C> <914D>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A1A5> <921E>
<A250> <9296>
<A2DB> <92EA>
endbfchar
31 beginbfchar
<A307> <9304>
<A32B> <9319>
<A33A> <9320>
<A33C> <9322>
<A342> <9326>
<A350> <932F>
<A498> <93E1>
<A6BC> <9577>
<A6D4> <958B>
<A808> <9663>
<A809> <9664>
<A81D> <9670>
<A836> <967D>
<A845> <9685>
<A84F> <968A>
<A860> <9694>
<A897> <96B1>
<A8EB> <96D9>
<A929> <96F6>
<AA33> <9762>
<AB93> <982D>
<ABC5> <984C>
<AC01> <986F>
<AE42> <9996>
<B07C> <9AD4>
<B089> <9AD8>
<B758> <9ECD>
<B931> <9FA0>
<F402> <77E9>
<F414> <7A0B>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3002}{F64D}{1000}\GC{3007}{0582}{1000}\GC{3898}{0E92}{1000}\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}%
\GC{4E03}{252C}{1000}\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}%
\GC{4E0D}{2536}{1000}\GC{4E19}{254D}{1000}\GC{4E24}{255B}{1000}\GC{4E2D}{2565}{1000}\GC{4E4B}{258E}{1000}%
\GC{4E57}{259E}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E7E}{25D0}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EA4}{260B}{1000}\GC{4EAC}{2619}{1000}%
\GC{4EBA}{2633}{1000}\GC{4ECA}{2647}{1000}\GC{4EE5}{266C}{1000}\GC{4EF2}{2681}{1000}\GC{4F4D}{26F9}{1000}%
\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}\GC{5019}{2839}{1000}%
\GC{501F}{2843}{1000}\GC{50F9}{29D7}{1000}\GC{5100}{29E2}{1000}\GC{5104}{29EB}{1000}\GC{5140}{2A58}{1000}%
\GC{5143}{2A5D}{1000}\GC{5146}{2A62}{1000}\GC{5149}{2A66}{1000}\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{517C}{2AB9}{1000}\GC{51CF}{2B36}{1000}\GC{5206}{2B8D}{1000}%
\GC{521D}{2BAA}{1000}\GC{5225}{2BB5}{1000}\GC{524D}{2BEE}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}%
\GC{52FA}{2D07}{1000}\GC{52FE}{2D0C}{1000}\GC{5316}{2D32}{1000}\GC{5323}{2D4C}{1000}\GC{5339}{2D78}{1000}%
\GC{5347}{2D93}{1000}\GC{5366}{2DBA}{1000}\GC{5374}{2DD0}{1000}\GC{539F}{2E0C}{1000}\GC{53BB}{2E3D}{1000}%
\GC{53C3}{2E4A}{1000}\GC{53C8}{2E52}{1000}\GC{53CD}{2E58}{1000}\GC{53D4}{2E62}{1000}\GC{53E3}{2E7A}{1000}%
\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53F3}{2E8E}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}%
\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}%
\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}\GC{555A}{309E}{1000}\GC{5668}{3271}{1000}\GC{56D9}{333E}{1000}%
\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{572D}{33C2}{1000}%
\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{5764}{340E}{1000}\GC{579C}{345E}{1000}\GC{5806}{34FF}{1000}%
\GC{5916}{36CF}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}%
\GC{5982}{378D}{1000}\GC{59BB}{3818}{1000}\GC{5B50}{3BEC}{1000}\GC{5B5F}{3BFF}{1000}\GC{5B63}{3C05}{1000}%
\GC{5B78}{3C2B}{1000}\GC{5B9A}{3C73}{1000}\GC{5BAE}{3C97}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BEB}{3D1B}{1000}%
\GC{5BF8}{3D37}{1000}\GC{5C0B}{3D57}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}%
\GC{5C16}{3D68}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3E}{3DAA}{1000}\GC{5DE6}{411C}{1000}\GC{5E03}{4143}{1000}%
\GC{5E36}{4190}{1000}\GC{5E38}{4193}{1000}\GC{5E73}{41EE}{1000}\GC{5E95}{422B}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EC9}{428E}{1000}\GC{5EE3}{42CD}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F71}{43E7}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA7}{443B}{1000}\GC{5FAA}{4441}{1000}\GC{5FFD}{44CC}{1000}\GC{606F}{4578}{1000}%
\GC{620A}{4860}{1000}\GC{6210}{4869}{1000}\GC{6284}{4924}{1000}\GC{628A}{492E}{1000}\GC{6309}{49DD}{1000}%
\GC{6328}{4A09}{1000}\GC{640D}{4B7C}{1000}\GC{64AE}{4CA1}{1000}\GC{6539}{4DC0}{1000}\GC{6574}{4E11}{1000}%
\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}\GC{659B}{4E56}{1000}\GC{65A4}{4E65}{1000}%
\GC{65B0}{4E75}{1000}\GC{65B9}{4E88}{1000}\GC{65E5}{4EE3}{1000}\GC{6613}{4F2A}{1000}\GC{661F}{4F3A}{1000}%
\GC{666F}{4FAD}{1000}\GC{66F0}{5085}{1000}\GC{66F8}{5091}{1000}\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}%
\GC{6709}{50B3}{1000}\GC{6712}{50BF}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{675F}{5135}{1000}%
\GC{6790}{517F}{1000}\GC{683C}{527E}{1000}\GC{68AF}{533A}{1000}\GC{6975}{549E}{1000}\GC{6A19}{55CC}{1000}%
\GC{6A6B}{5663}{1000}\GC{6B0A}{5784}{1000}\GC{6B21}{57B1}{1000}\GC{6B63}{582D}{1000}\GC{6B65}{5831}{1000}%
\GC{6B66}{5832}{1000}\GC{6B78}{5850}{1000}\GC{6BBC}{58BA}{1000}\GC{6BCD}{58E0}{1000}\GC{6BEB}{5916}{1000}%
\GC{6C23}{5976}{1000}\GC{6C42}{599E}{1000}\GC{6CB3}{5A47}{1000}\GC{6CD5}{5A77}{1000}\GC{6D1B}{5AD9}{1000}%
\GC{6D41}{5B12}{1000}\GC{6D88}{5B6F}{1000}\GC{6DF1}{5C24}{1000}\GC{6E1B}{5C61}{1000}\GC{6E2C}{5C80}{1000}%
\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}\GC{6F14}{5E17}{1000}\GC{7121}{61E5}{1000}\GC{7269}{6496}{1000}%
\GC{7387}{6665}{1000}\GC{73E0}{66D7}{1000}\GC{7406}{6712}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}%
\GC{7530}{694D}{1000}\GC{7532}{694F}{1000}\GC{7552}{697E}{1000}\GC{7559}{6987}{1000}\GC{7565}{699D}{1000}%
\GC{7570}{69AE}{1000}\GC{767E}{6BB5}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76EE}{6C62}{1000}%
\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{773C}{6CD5}{1000}\GC{77E9}{F402}{1000}\GC{77F3}{6E0B}{1000}%
\GC{7A0B}{F414}{1000}\GC{7A1C}{71AB}{1000}\GC{7A4D}{720A}{1000}\GC{7AC5}{731F}{1000}\GC{7ACB}{7331}{1000}%
\GC{7AE0}{7358}{1000}\GC{7AEF}{737A}{1000}\GC{7B56}{7443}{1000}\GC{7B6D}{746C}{1000}\GC{7B97}{74C6}{1000}%
\GC{7BAD}{74EE}{1000}\GC{7BC4}{751B}{1000}\GC{7C4C}{7648}{1000}\GC{7C4D}{764A}{1000}\GC{7C73}{76A5}{1000}%
\GC{7C9F}{76FB}{1000}\GC{7D04}{77DB}{1000}\GC{7D10}{77F6}{1000}\GC{7D14}{77FE}{1000}\GC{7D2F}{7835}{1000}%
\GC{7D50}{7875}{1000}\GC{7D6B}{78AA}{1000}\GC{7D71}{78B5}{1000}\GC{7D72}{78B7}{1000}\GC{7D9C}{790D}{1000}%
\GC{7DB1}{793C}{1000}\GC{7DCF}{797F}{1000}\GC{7DDA}{7995}{1000}\GC{7DEB}{79B9}{1000}\GC{7E31}{7A4D}{1000}%
\GC{7E3D}{7A6A}{1000}\GC{7E8C}{7B15}{1000}\GC{7F6B}{7C43}{1000}\GC{7F83}{7C6E}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8033}{7DDC}{1000}\GC{80A1}{7EBB}{1000}%
\GC{810A}{7F96}{1000}\GC{811A}{7FB4}{1000}\GC{812B}{7FD9}{1000}\GC{82D0}{8371}{1000}\GC{8345}{8476}{1000}%
\GC{865B}{8BA5}{1000}\GC{87EC}{8E48}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}\GC{8861}{8F23}{1000}%
\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}\GC{88C1}{8FDC}{1000}\GC{89D2}{921B}{1000}\GC{8A23}{92CA}{1000}%
\GC{8AAA}{93E6}{1000}\GC{8AB2}{93F7}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8B8A}{95FA}{1000}%
\GC{8C61}{9713}{1000}\GC{8CA0}{977A}{1000}\GC{8CAB}{978D}{1000}\GC{8D85}{98C3}{1000}\GC{8DB3}{991D}{1000}%
\GC{8EAB}{9AC3}{1000}\GC{8F03}{9B4F}{1000}\GC{8F38}{9BB0}{1000}\GC{8FB0}{9C68}{1000}\GC{9000}{9D37}{1000}%
\GC{9013}{9D68}{1000}\GC{901A}{9D7D}{1000}\GC{9032}{9DC0}{1000}\GC{904D}{9E07}{1000}\GC{9053}{9E1B}{1000}%
\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}\GC{9069}{9E59}{1000}\GC{9084}{9EA9}{1000}\GC{914D}{A00C}{1000}%
\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}\GC{91CF}{A132}{1000}\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}%
\GC{921E}{A1A5}{1000}\GC{9296}{A250}{1000}\GC{92EA}{A2DB}{1000}\GC{9304}{A307}{1000}\GC{9319}{A32B}{1000}%
\GC{9320}{A33A}{1000}\GC{9322}{A33C}{1000}\GC{9326}{A342}{1000}\GC{932F}{A350}{1000}\GC{93E1}{A498}{1000}%
\GC{9577}{A6BC}{1000}\GC{958B}{A6D4}{1000}\GC{9663}{A808}{1000}\GC{9664}{A809}{1000}\GC{9670}{A81D}{1000}%
\GC{967D}{A836}{1000}\GC{9685}{A845}{1000}\GC{968A}{A84F}{1000}\GC{9694}{A860}{1000}\GC{96B1}{A897}{1000}%
\GC{96D9}{A8EB}{1000}\GC{96F6}{A929}{1000}\GC{9762}{AA33}{1000}\GC{982D}{AB93}{1000}\GC{984C}{ABC5}{1000}%
\GC{986F}{AC01}{1000}\GC{9996}{AE42}{1000}\GC{9AD4}{B07C}{1000}\GC{9AD8}{B089}{1000}\GC{9ECD}{B758}{1000}%
\GC{9FA0}{B931}{1000}%

\usepackage{bookmark}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Outline of the Nine Numbers (Gusuryak). Chinese text and English AI translation},pdfsubject={九數略. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Choi Seok-jeong (1646–1715)},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\BookName}{gusuryak-zh-en-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}PART\hfill PAGE}\par\vskip 6pt\Rule}
\newcommand{\TFill}{\vfil}
\newcommand{\TRow}[3]{\par\TFill\noindent\hbox to\linewidth{\parbox[t]{.3\linewidth}{\raggedright\Go{ch-#1}{\strut #2}}\parbox[t]{.6\linewidth}{\raggedright\Go{ch-#1}{\strut #3\strut}}\hfill{\sffamily\bfseries\Go{ch-#1}{\PageFor{ch-#1}}}}\par\TFill\Rule}
\newcommand{\ARow}[2]{\par\TFill\noindent\hbox to\linewidth{\hskip .3\linewidth\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\TFill\Rule}
\newcommand{\PRow}[3]{\par\vskip 2.2pt\noindent\hbox to\linewidth{\hskip.2\linewidth\parbox[t]{.17\linewidth}{\raggedright\Go{pr-#1}{\strut#2}}\parbox[t]{.55\linewidth}{\raggedright\Go{pr-#1}{\strut#3\strut}}\hfill{\sffamily\small\Go{pr-#1}{\PageFor{pr-#1}}}}\par}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\thepage}\par}
\newmarks\PlaceMarks \newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Gusuryak}\quad\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Gusuryak}\quad\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\ZhSize}{\fontsize{12}{19.5}\selectfont\lineskiplimit=1pt \lineskip=4pt\relax}
\newcommand{\zhsmall}{\fontsize{10.3}{19.5}\selectfont\color{black!75}\NoteGroup}
\newcommand{\EnSize}{\fontsize{10.7}{15.4}\selectfont}
\newcommand{\UnitNo}[2]{\leavevmode\AtKey{u-#1}\llap{\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 8pt}}
\newcommand{\Chapter}[5]{\par\addvspace{34pt plus 6pt}\Needspace{16\baselineskip}\marks\ChapterMarks{\unexpanded{#5}}{\noindent\VolumeMark\gdef\VolumeMark{}\Drop{ch-#1}{\ChLevel}{#4}{\fontsize{21}{27}\selectfont\color{Ink}\textbf{#2}\par}\nobreak\vskip 3pt\noindent{\LARGE\color{Ink}\raggedright #3\par}}\nobreak\vskip 7pt\Rule\nobreak\vskip 9pt\relax}
\newcommand{\ChLevel}{1}\newcommand{\VolumeMark}{}\newcommand{\VolBy}{\normalsize}\newcommand{\Gap}{\hskip 1em plus .5em minus .2em\relax}
\newcommand{\Volume}[4]{\gdef\VolumeMark{\noindent\Drop{vol-#1}{1}{#4}{\fontsize{15}{21}\selectfont\color{Ink}#2\par}\nobreak\vskip 2pt\noindent{\large\color{Ink}\raggedright #3\par}\nobreak\vskip 20pt\gdef\ChLevel{2}\noindent}}

\newcommand{\EqLine}[5]{\par\vskip1.4pt\noindent\hbox to\linewidth{\parbox[t]{.08\linewidth}{\raggedright\strut #1}\parbox[t]{.29\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.41\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.07\linewidth}{\raggedright\strut #4}\parbox[t]{.13\linewidth}{\raggedright\strut #5\strut}}}
\DeclareUnicodeCharacter{25B3}{\ensuremath{\scriptstyle\triangle}}\newcommand{\Stacked}[2]{\leavevmode\lower.12em\vbox{\offinterlineskip\hbox{\scalebox{1}[.5]{#1}}\hbox{\scalebox{1}[.5]{#2}}}}
\newcommand{\VRow}[3]{\par\TFill\vskip 6pt\noindent\hbox to\linewidth{\parbox[t]{.3\linewidth}{\raggedright\Go{ch-#1}{\strut #2}}\parbox[t]{.6\linewidth}{\raggedright\Go{ch-#1}{\strut\bfseries #3\strut}}\hfill}\par\TFill\Rule}
\newcommand{\UnitMark}[2]{}
\newcommand{\Unit}[4]{\par\addvspace{15pt plus 4pt minus 2pt}\Needspace{5\baselineskip}\noindent\UnitNo{#1}{#2}{\ZhSize\ignorespaces #3\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #4\par}}
\newcommand{\UnitHead}[4]{\par\addvspace{20pt plus 4pt minus 2pt}\Needspace{8\baselineskip}\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}

\newcommand{\UnitCont}[2]{\par\addvspace{9pt plus 3pt}\Needspace{4\baselineskip}\noindent{\ZhSize\ignorespaces #1\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #2\par}}
\newcommand{\UnitTag}[2]{\par\addvspace{13pt plus 4pt minus 2pt}\Needspace{4\baselineskip}\gdef\BoardTag{\UnitNo{#1}{#2}}}
\newcommand{\BoardTag}{}
\newcommand{\ProblemMark}{}
\newcommand{\Diagram}[2]{\par\nobreak\vskip 9pt plus 2pt\noindent\hbox to\linewidth{\hfil #1\hfil}\par\nobreak\vskip 5pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#2\par}\vskip 4pt plus 2pt}

\newcommand{\GlossHead}[1]{\par\addvspace{15pt}\Needspace{8\baselineskip}\noindent{\large\color{Ink}#1}\par\nobreak\vskip 5pt\Rule\nobreak\vskip 5pt}
\newcommand{\GlossSep}{\hskip .5em plus .1em}
\newcommand{\TermRow}[7]{\par\Needspace{3\baselineskip}\noindent\hbox to\linewidth{%
 \parbox[t]{.27\linewidth}{\raggedright\strut{\fontsize{12.6}{17.5}\selectfont\color{Ink}\textbf{#2}}\par\vskip 1pt{\small\itshape #3}\strut}\hfil
 \parbox[t]{.42\linewidth}{\raggedright\strut #4\ifx\relax#5\relax\else\par\vskip 1pt{\small\color{black!75}#5}\fi\strut}\hfil
 \parbox[t]{.27\linewidth}{\raggedright\strut{\small #6}\par\vskip 1pt{\footnotesize\color{black!75}#7}\strut}}\par\nobreak\vskip 3pt\Rule\vskip 4pt}
\newcommand{\SlipLine}[4]{\par\vskip1.2pt\noindent\hbox to\linewidth{\parbox[t]{.075\linewidth}{\raggedright\strut #1}\hfil\parbox[t]{.255\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.235\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.405\linewidth}{\raggedright\strut #4\strut}}}

\newcount\RodPlace \newdimen\RodU \RodU=.21em
\newcommand{\RodStroke}[4]{\hbox to 0pt{\kern#1\vrule width #3 height\dimexpr#2+#4\relax depth-#2\hss}}
\newcommand{\RodUp}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodA1\or\RodA2\or\RodA3\or\RodA4\or\RodA5\or\RodB1\or\RodB2\or\RodB3\or\RodB4\fi\hss}}
\newcommand{\RodA}[1]{\hbox to\dimexpr#1\RodU-.6\RodU\relax{\RodLoop{#1}{0}{0pt}{5.4\RodU}}}
\newcommand{\RodB}[1]{\hbox to 3.6\RodU{\RodStroke{0pt}{4.95\RodU}{3.6\RodU}{.45\RodU}\kern\dimexpr1.8\RodU-.5\dimexpr#1\RodU-.6\RodU\relax\relax\RodLoop{#1}{0}{0pt}{4.95\RodU}}}
\newcommand{\RodLoop}[4]{\ifnum#2<#1\relax\RodStroke{\dimexpr#2\RodU\relax}{#3}{.42\RodU}{#4}\expandafter\RodLoop\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}{#3}{#4}\fi}
\newcommand{\RodFlat}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodC1\or\RodC2\or\RodC3\or\RodC4\or\RodC5\or\RodD1\or\RodD2\or\RodD3\or\RodD4\fi\hss}}
\newcommand{\RodC}[1]{\hbox to 5\RodU{\RodPile{#1}{0}}}
\newcommand{\RodD}[1]{\hbox to 5\RodU{\RodStroke{2.29\RodU}{\dimexpr#1\RodU-.58\RodU\relax}{.42\RodU}{\dimexpr5.98\RodU-#1\RodU\relax}\RodPile{#1}{0}}}
\newcommand{\RodPile}[2]{\ifnum#2<#1\relax\RodStroke{0pt}{\dimexpr#2\RodU\relax}{5\RodU}{.42\RodU}\expandafter\RodPile\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}\fi}
\makeatletter
\newcommand{\Rods}[1]{\mbox{\RodPlace=0\relax\@tfor\Rod@d:=#1\do{\advance\RodPlace1\relax}\@tfor\Rod@d:=#1\do{\advance\RodPlace-1\relax\ifodd\RodPlace\RodFlat{\Rod@d}\else\RodUp{\Rod@d}\fi}}}
\makeatother
\newdimen\TU \TU=1.4pt
\makeatletter
\newcommand{\RodBar}[4]{\rlap{\kern#1\TU\raise#2\TU\hbox{\vrule\@width#3\TU\@height#4\TU}}}
\newcommand{\RodForm}[3]{\setbox0\hbox to#2\TU{\vrule\@width\z@\@height5.4\TU\relax#3\hss}\immediate\pdfxform0 \expandafter\xdef\csname rod@#1\endcsname{\noexpand\pdfrefxform\the\pdflastxform\space}\expandafter\gdef\csname rodw@#1\endcsname{#2}}
\newcommand{\RodDigit}[3]{\RodForm{#1}{#2}{#3}}
\edef\RodScale{\strip@pt\dimexpr.99626\TU\relax}
\RodForm{0}{3.4}{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .42 w 3.19 2.7 m 3.19 3.523 2.523 4.19 1.7 4.19 c .877 4.19 .21 3.523 .21 2.7 c .21 1.877 .877 1.21 1.7 1.21 c 2.523 1.21 3.19 1.877 3.19 2.7 c S Q}}
\RodDigit{u1}{0.44}{\RodBar{0}{0}{0.44}{5.4}}
\RodDigit{f1}{4.3}{\RodBar{0}{2.48}{4.3}{0.44}}
\RodDigit{u2}{1.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}}
\RodDigit{f2}{4.3}{\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}}
\RodDigit{u3}{2.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}}
\RodDigit{f3}{4.3}{\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}}
\RodDigit{u4}{3.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}}
\RodDigit{f4}{4.3}{\RodBar{0}{0.98}{4.3}{0.44}\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}\RodBar{0}{3.98}{4.3}{0.44}}
\RodDigit{u5}{4.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}\RodBar{4}{0}{0.44}{5.4}}
\RodDigit{f5}{4.3}{\RodBar{0}{0.48}{4.3}{0.44}\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}\RodBar{0}{4.48}{4.3}{0.44}}
\RodDigit{u6}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{1.48}{0}{0.44}{4.96}}
\RodDigit{f6}{4.3}{\RodBar{1.93}{0.44}{0.44}{4.96}\RodBar{0}{0}{4.3}{0.44}}
\RodDigit{u7}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{0.98}{0}{0.44}{4.96}\RodBar{1.98}{0}{0.44}{4.96}}
\RodDigit{f7}{4.3}{\RodBar{1.93}{1.44}{0.44}{3.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}}
\RodDigit{u8}{3.64}{\RodBar{0}{4.96}{3.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}}
\RodDigit{f8}{4.3}{\RodBar{1.93}{2.44}{0.44}{2.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}}
\RodDigit{u9}{4.64}{\RodBar{0}{4.96}{4.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}\RodBar{3.6}{0}{0.44}{4.96}}
\RodDigit{f9}{4.3}{\RodBar{1.93}{3.44}{0.44}{1.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}\RodBar{0}{3}{4.3}{0.44}}
\newif\ifTianNeg \newcount\TianN \newcount\TianI \newcount\TianL \newdimen\TianA \newdimen\TianB
\def\TianCutY#1元#2\TianStop{\def\TianNum{#1}\let\TianSide\@empty\ifx\TianStop#2\TianStop\TianCutT#1太\TianStop\else\def\TianSide{元}\def\TianHex{5143}\fi}
\def\TianCutT#1太#2\TianStop{\ifx\TianStop#2\TianStop\else\def\TianNum{#1}\def\TianSide{太}\def\TianHex{592A}\fi}
\def\TianPoint#1.#2.#3\TianStop{\def\TianWhole{#1}\def\TianPart{#2}}
\newcommand{\TianEach}[2]{\expandafter\@tfor\expandafter\TianD\expandafter:\expandafter=#1\do{#2}}
\newcommand{\TianStroke}[1]{\rlap{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .5 w 1 J \strip@pt\dimexpr#1pt*5/12-1.2pt\relax\space 4.4 m \strip@pt\dimexpr#1pt+2.2pt\relax\space -.9 l S Q}}}
\newcommand{\TianPut}[1]{\advance\TianI1 \ifnum\TianD=0 \def\TianKey{0}\else\edef\TianKey{#1\TianD}\fi
 \ifTianNeg\ifnum\TianI=\TianL\TianStroke{\csname rodw@\TianKey\endcsname}\fi\fi\csname rod@\TianKey\endcsname\kern1.5\TU}
\def\TianRow#1{\TianNegfalse\@ifnextchar-{\TianNegtrue\TianRowB}{\TianRowB-}#1\TianStop}
\def\TianRowB-#1\TianStop{\TianCutY#1元\TianStop\expandafter\TianPoint\TianNum..\TianStop
 \TianN=0 \TianI=0 \TianL=0 \TianEach\TianWhole{\advance\TianN1 \advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}\TianEach\TianPart{\advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}%
 \setbox0\hbox{\TianI=0 \TianEach\TianWhole{\advance\TianN-1 \ifodd\TianN\TianPut f\else\TianPut u\fi}%
  \ifx\TianPart\@empty\else\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU \TianN=\ifnum\TianWhole=0 1 \else0 \fi\TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\fi\unkern}}
\def\TianRows#1;{\ifx;#1;\else\TianDo{#1}\expandafter\TianRows\fi}
\newcommand{\TianMarkBox}{\ifx\TianSide\@empty\else\kern1.2\TU\raise1.7\TU\hbox{\fontsize{6.4}{7}\selectfont\TianSide}\fi}
\newcommand{\TianMeasure}[1]{\TianRow{#1}\dimen0=.5\wd0 \ifdim\dimen0>\TianA\TianA=\dimen0 \fi\setbox2\hbox{\TianMarkBox}\advance\dimen0\wd2 \ifdim\dimen0>\TianB\TianB=\dimen0 \fi
 \ifx\TianCopy\@empty\else\edef\TianCopy{\TianCopy003B0020}\fi\ifTianNeg\edef\TianCopy{\TianCopy2212}\fi
 \TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\ifx\TianPart\@empty\else\edef\TianCopy{\TianCopy002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}\fi\ifx\TianSide\@empty\else\edef\TianCopy{\TianCopy\TianHex}\fi}
\newcommand{\TianSet}[1]{\TianRow{#1}\hbox to\dimexpr\TianA+\TianB\relax{\kern\dimexpr\TianA-.5\wd0\relax\box0 \TianMarkBox\hss}}
\newcommand{\Tian}[1]{\leavevmode\begingroup\TianA=\z@\TianB=\z@\let\TianCopy\@empty\let\TianDo\TianMeasure\TianRows#1;;%
 \setbox4\vbox{\baselineskip\z@skip\lineskiplimit\maxdimen\lineskip2.4\TU\let\TianDo\TianSet\TianRows#1;;}%
 \hskip.22em plus .08em\relax\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\raise1.6pt\hbox{\(\vcenter{\box4}\)}\pdfliteral direct{EMC}\endgroup\hskip.22em plus .08em\relax}
\makeatother
\newdimen\BoardLab \BoardLab=86pt \newcount\BoardNo
\makeatletter
\newcommand{\RodInt}[1]{\TianRow{#1}\ifx\TianPart\@empty\else\TianRow{\TianSign\TianWhole}\fi\edef\TianCopy{}\TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\RodSpan}
\newcommand{\RodSpan}{\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\box0 \pdfliteral direct{EMC}}
\newcommand{\RodFrac}[1]{\def\TianPart{#1}\TianNegfalse\TianI=0 \TianL=0 \edef\TianCopy{002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}%
 \setbox0\hbox{\kern1.1\TU\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU\TianN=0 \TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\unkern}\RodSpan}

\newcommand{\BoardEn}[1]{{\fontsize{8.2}{9.8}\selectfont\setbox0\hbox{#1}\ifdim\wd0>\BoardLab\parbox[t]{\BoardLab}{\raggedright\hangindent=6pt #1\strut}\else\box0\fi}}
\newcommand{\BoardStrut}{\vrule\@width\z@\@height9.2pt\@depth3.6pt\relax}
\newcommand{\Frame}[4]{
 \hbox{\setbox4\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}}}\BoardSidefalse
 \if\relax\detokenize{#4}\relax\box4 \else\ifdim\wd4>.44\linewidth\ifdim\wd4<.72\linewidth\BoardSidetrue\fi\fi
 \ifBoardSide\dimen8=\dimexpr\linewidth-\wd4-14pt\relax\box4\hskip14pt\vtop{\hrule\@height\z@\vskip3pt\hbox{\parbox[t]{\dimen8}{\BoardTextSize\strut #4\strut}}}%
 \else\vtop{\offinterlineskip\box4\vskip4pt\hbox{\parbox[t]{#3}{\BoardTextSize #4}}}\fi\fi}}
\newcommand{\FrameTwo}[6]{\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#3\cr#4}\vskip2pt{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}%
 \if\relax\detokenize{#6}\relax\else\vskip4pt\hbox{\parbox[t]{#5}{\BoardTextSize #6}}\fi}}}
\newif\ifBoardSide\newcommand{\BoardTextSize}{\BoardTextSkip\fontsize{8.6}{11.4}\selectfont\raggedright}
\newcommand{\BoardTextSkip}{\lineskip1pt\lineskiplimit\z@}
\newcommand{\Board}[3]{\par\nobreak\vskip7pt plus 2pt\begingroup\global\advance\BoardNo1 \small\raggedright\lineskip9pt\lineskiplimit9pt\baselineskip\z@skip\hyphenpenalty10000
 \if\relax\detokenize{#1}\relax\else\noindent\BoardTag\gdef\BoardTag{}{\color{Ink}\normalsize#1}\par\nobreak\fi\noindent\BoardTag\gdef\BoardTag{}#2\par\if\relax\detokenize{#3}\relax\else\nobreak\vskip4pt{\baselineskip11.4pt\lineskip1pt\noindent\fontsize{8.8}{11.4}\selectfont\color{black!75}#3\par}\fi\endgroup\vskip3pt plus 2pt}
\newcommand{\BoardFit}[1]{\setbox6\hbox{#1}\ifdim\wd6>\linewidth\typeout{BOARD \the\BoardNo\space wide \the\wd6\space of \the\linewidth}\resizebox{\linewidth}{!}{\box6}\else\box6 \fi\hskip18pt plus 4pt minus 4pt\relax}
\gdef\BoardAt#1#2#3{\expandafter\gdef\csname bp@#1\endcsname{\dimexpr#2sp\relax}\expandafter\gdef\csname bq@#1\endcsname{\dimexpr#3sp\relax}}
\newcommand{\BoardMark}[1]{\pdfsavepos\edef\BoardKey{\the\BoardNo-#1}\expandafter\BoardWrite\expandafter{\BoardKey}}
\newcommand{\BoardWrite}[1]{\write\@auxout{\string\BoardAt{#1}{\the\pdflastxpos}{\the\pdflastypos}}}
\newcommand{\BoardPt}[1]{\strip@pt\dimexpr.99626\dimexpr#1\relax\relax\space}
\newcommand{\BoardX}[1]{\csname bp@\the\BoardNo-#1\endcsname}\newcommand{\BoardY}[1]{\csname bq@\the\BoardNo-#1\endcsname}
\newcommand{\BoardKnown}[2]{\@ifundefined{bp@\the\BoardNo-#1}{\@gobble}{\@ifundefined{bp@\the\BoardNo-#2}{\@gobble}{\@firstofone}}}

\newcommand{\BoardBend}[3]{\BoardKnown{#1}{#2}{\dimen0=\dimexpr\BoardX{#1}-\BoardX{#3}\relax\dimen2=\dimexpr\BoardX{#2}-\BoardX{#3}\relax\ifdim\dimen0<\dimen2\dimen4=\dimen0\else\dimen4=\dimen2\fi\advance\dimen4-5pt
 \rlap{\pdfliteral{q .45 w .53 .28 .12 RG \BoardPt{\dimen0-1pt}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}m \BoardPt{\dimen4}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}l \BoardPt{\dimen4}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l \BoardPt{\dimen2-1pt}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l S Q}}}}
\def\TianRow#1{\TianNegfalse\let\TianSign\@empty\@ifnextchar-{\TianNegtrue\def\TianSign{-}\TianRowB}{\TianRowB-}#1\TianStop}
\makeatother
\makeatletter
\newcommand{\RodOne}[1]{\hbox{\RodText#1\relax\csname rod@#1\endcsname}}
\def\RodText#1#2\relax{\edef\RodDig{\ifx\relax#2\relax0\else#2\fi}\pdfliteral direct{/Span<</ActualText<FEFF003\RodDig>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\pdfliteral direct{EMC}}
\newcommand{\TwoSmall}[2]{\(\vcenter{\hbox{\fontsize{6.8}{7}\selectfont #1}\kern1pt\hbox{\fontsize{6.8}{7}\selectfont #2}}\)}
\makeatother
\newsavebox{\BdA}\newsavebox{\BdB}\newcommand{\BdCap}[1]{\nobreak\vskip 6pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#1\par}}
\newcommand{\Boards}[4]{\par\nobreak\vskip 10pt plus 2pt\sbox\BdA{#1}\sbox\BdB{#2}\ifdim\wd\BdA>\linewidth\sbox\BdA{\resizebox{\linewidth}{!}{\usebox\BdA}}\fi\ifdim\wd\BdB>\linewidth\sbox\BdB{\resizebox{\linewidth}{!}{\usebox\BdB}}\fi\Needspace{\dimexpr\ht\BdA+\dp\BdA+3\baselineskip\relax}%
 \ifdim\wd\BdB>0pt \ifdim\dimexpr\wd\BdA+\wd\BdB+14pt\relax<\linewidth \noindent\hbox to\linewidth{\hfil\usebox\BdA\hfil\hfil\usebox\BdB\hfil}%
  \else \noindent\hbox to\linewidth{\hfil\usebox\BdA\hfil}\par\nobreak\vskip 9pt\noindent\hbox to\linewidth{\hfil\usebox\BdB\hfil}\fi\else \noindent\hbox to\linewidth{\hfil\usebox\BdA\hfil}\fi\par
 \def\BdT{#3}\def\BdR{#4}\ifx\BdT\empty\ifx\BdR\empty\else\BdCap{\color{black!75}#4}\fi\else\ifx\BdR\empty\BdCap{#3}\else\BdCap{#3. \color{black!75}#4}\fi\fi\vskip 4pt plus 2pt}
\newcommand{\TabZh}{\fontsize{10.8}{16.4}\selectfont}\newcommand{\TabEn}{\fontsize{9.8}{12.6}\selectfont}\newcommand{\TabSm}{\leavevmode\fontsize{9.4}{14.6}\selectfont\color{black!75}}\newcommand{\TabSe}{\leavevmode\color{black!75}}
\newcommand{\UT}[2]{\(\vcenter{\offinterlineskip\halign{\hss##\hss\cr{\fontsize{8}{8.6}\selectfont#1}\cr\noalign{\kern1.2pt}{\fontsize{8}{8.6}\selectfont#2}\cr}}\)\hskip2.4pt plus .4pt\relax\allowbreak}
\GlyphFace{TC}
\begin{document}
\Drop{cover}{0}{Outline of the Nine Numbers}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}about 1700}\par
\vspace*{15mm}
\noindent{\Large\color{Ink}\raggedright Choi Seok-jeong (1646--1715)\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 Outline of the Nine Numbers\par}
\vskip 6mm
\noindent{\fontsize{27}{34}\selectfont\color{Ink}\textbf{九數略}\quad{\Large\itshape Gusuryak}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright A Korean book about the whole of mathematics, ordered by the four images of the \emph{Changes}: numbers, rods, and tables; sixteen methods from adding to equations; surveying; written reckoning, the abacus, and Napier's strips; and magic squares and circles, many of them the author's own.\par}
\vskip 14mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont Chinese text and English translation}\kern 5pt\hbox{\large\color{Ink}The whole work, passage by passage}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 14mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright\Go{list}{All parts of the work}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{Chinese--English Glossary}\par\smallskip
\Go{measures}{Measures and Numbers}\par\smallskip
\Go{voice}{How the English Was Made}\par\smallskip
\Go{edition}{Text, Sources, and Credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.93\linewidth}\raggedright\normalsize \textbf{Earlier translations.} The whole book has been put into Korean, by Jeong Hae-nam and Heo Min (2006). The opening paragraphs and remarks on three of the last squares are in English in a paper by Liu Guan-Ming and Ying Jia-Ming (2026), and some of the charts are explained in English and Korean in \emph{gusuryak-translation}, a project by gg582 on GitHub (2026). \Go{voice}{How the English Was Made} says how this edition relates to them.\par\end{minipage}\par\vskip 9pt
\noindent\begin{minipage}{.93\linewidth}\raggedright\small The Chinese is set in traditional characters with modern punctuation. What the old book has in small print is in smaller print here, in both languages. Most boards, tables, and charts stand twice, on the left as in the old book and on the right with the numerals of today; 32 drawings, among them the River Chart and the figures of surveying, stand once. The numbers in the margin are those of the edition's data files.\par\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list}{0}{Contents}
\Banner{CONTENTS}{Outline of the Nine Numbers}
\THead
\TRow{1}{九數略目錄}{Contents of the Print}
\TRow{2}{引用書籍}{Works Cited}
\VRow{3}{九數略 {\VolBy 甲}}{Outline of the Nine Numbers {\VolBy Part A}}
\TRow{3}{數原苐一}{1. The Source of Numbers}
\TRow{4}{數名苐二}{2. The Names of Numbers}
\TRow{5}{數位苐三}{3. The Places of Numbers}
\TRow{6}{數象苐四}{4. The Images of Numbers}
\TRow{7}{數器苐五}{5. Tools for Reckoning}
\TRow{8}{數法苐六}{6. Methods of Reckoning}
\TRow{9}{緫論四法}{Overview of the Four Methods}
\TRow{10}{総論八法}{Overview of the Eight Methods}
\TRow{11}{乗除源流}{Multiplication and Division: Sources and Streams}
\TRow{12}{之分約法}{Rules for Fractions in Brief}
\VRow{13}{九數略 {\VolBy 乙}}{Outline of the Nine Numbers {\VolBy Part B}}
\TRow{13}{統論四象}{Overview of the Four Images}
\TRow{14}{四象正數}{The Regular Methods of the Four Images: Sun, 1}
\TRow{15}{四象正數}{The Regular Methods of the Four Images: Moon, 2}
\TRow{16}{四象變數}{The Changed Methods of the Four Images: Stars, 3}
\VRow{17}{九數略 {\VolBy 丙}}{Outline of the Nine Numbers {\VolBy Part C}}
\TRow{17}{四象變數}{The Changed Methods of the Four Images: Starless Sky, 4}
\TRow{18}{九章名義}{What the Names of the Nine Chapters Mean}
\TRow{19}{九章分配四象}{The Nine Chapters Assigned to the Four Images}
\TRow{20}{四象諸法分配九章}{The Methods of the Four Images Assigned to the Nine Chapters}
\TRow{21}{古今算學}{Mathematics Past and Present}
\VRow{22}{九數略 {\VolBy 丁}}{Outline of the Nine Numbers {\VolBy Part D} }
\TRow{22}{文筭}{Written Reckoning}
\TRow{23}{珠筭}{Reckoning with Beads}
\TRow{24}{籌筭}{Reckoning with Strips}
\TRow{25}{河洛變數}{Changed Numbers of the River Chart and the Luo Writing}
\ARow{glossary}{Chinese--English Glossary}
\ARow{measures}{Measures and Numbers}
\ARow{voice}{How the English Was Made}
\ARow{edition}{Text, Sources, and Credits}
\ContentsFoot\clearpage

\pagestyle{reading}
\input{text}
\clearpage\pagestyle{guide}
\clearpage\Drop{glossary}{0}{Chinese--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Chinese--English Glossary}
\noindent The technical words of the text with the English used for them here. Under each word stands its Korean reading, as the author would have said it. The numbers on the right lead to passages where the word stands.\par
\GlossHead{The book}
\TermRow{1}{九數}{gusu}{the nine numbers}{The old name for mathematics with its nine branches, one of the six arts. Choi also thinks of the digits from 1 to 9.}{}{}
\TermRow{2}{略}{yak}{outline}{\mbox{九數略,} Gusuryak: Outline of the Nine Numbers.}{}{}
\TermRow{3}{九章}{gujang}{the nine chapters}{The nine branches and the old book named after them.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-002.1}{2.1}, \Go{u-gusuryak-006.2}{6.2}, \Go{u-gusuryak-012.1}{12.1} \dots}{}
\TermRow{4}{如云\GlossSep 今有\GlossSep 原有}{yeoun, geumyu, wonyu}{for example; suppose there is; suppose there was}{They open a problem.}{\Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.5}{10.5}, \Go{u-gusuryak-015.4}{15.4} \dots}{}
\TermRow{5}{問\GlossSep 荅曰\GlossSep 術曰}{mun, dabwal, surwal}{Question; Answer; Method}{}{\Go{u-gusuryak-002.1}{2.1}, \Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-017.110}{17.110} \dots}{}
\TermRow{6}{依圖布筭\GlossSep 布筭如式}{uidoposan, posanyeosik}{lay out the rods as in the diagram; lay out the rods like this}{圖 (also cut \mbox{啚)} is a counting board as well as a drawing or a chart.}{\Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.5}{10.5}, \Go{u-gusuryak-015.4}{15.4}, \Go{u-gusuryak-015.9}{15.9} \dots}{}
\TermRow{7}{合問}{hammun}{this agrees with the question}{}{\Go{u-gusuryak-010.16}{10.16}, \Go{u-gusuryak-010.18}{10.18}, \Go{u-gusuryak-011.1}{11.1}, \Go{u-gusuryak-011.4}{11.4} \dots}{}
\TermRow{8}{按}{an}{Note}{Opens a remark of his own.}{\Go{u-gusuryak-010.21}{10.21}, \Go{u-gusuryak-022.33}{22.33}}{}
\TermRow{9}{口訣}{gugyeol}{rhyme}{Lines to be learned by heart.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-006.2}{6.2}, \Go{u-gusuryak-009.16}{9.16}, \Go{u-gusuryak-010.11}{10.11} \dots}{}
\TermRow{10}{新定}{sinjeong}{newly made}{By Choi himself.}{\Go{u-gusuryak-025.17}{25.17}, \Go{u-gusuryak-025.20}{25.20}, \Go{u-gusuryak-025.59}{25.59}, \Go{u-gusuryak-025.65}{25.65}}{}
\GlossHead{Heaven, earth, and number}
\TermRow{11}{道\GlossSep 器}{do, gi}{the Way; tool}{In the Changes: what is above form and what has form. The rods, the compass, and the scales are \mbox{器.}}{\Go{u-gusuryak-007.3}{7.3}}{}
\TermRow{12}{天\GlossSep 地}{cheon, ji}{heaven; earth}{The pair of the Changes, which Choi counts with: heaven one, earth two. Heaven is no deity here: the Shuowen has 天，顛也，\mbox{至高無上,} the top, the highest, with nothing above it, and Zhu Xi on Analects 3.13 has \mbox{天即理也,} heaven is the pattern of things.}{\Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-010.3}{10.3}}{}
\TermRow{13}{太極\GlossSep 太一}{taegeuk, taeil}{the Great Ultimate; the Great One}{}{\Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-013.1}{13.1} \dots}{}
\TermRow{14}{兩儀}{yangui}{the two modes}{Yin and yang.}{\Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-014.17}{14.17}}{}
\TermRow{15}{四象}{sasang}{the four images}{What the two modes give when each is divided again. Choi orders all methods of reckoning by them.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-013.1}{13.1} \dots}{}
\TermRow{16}{太陽\GlossSep 太陰\GlossSep 少陽\GlossSep 少陰}{taeyang, taeeum, soyang, soeum}{greater yang; greater yin; lesser yang; lesser yin}{The four images. In this book adding, taking away, multiplying, and dividing, and so on through four rounds.}{\Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-017.1}{17.1}}{}
\TermRow{17}{日\GlossSep 月\GlossSep 星\GlossSep 辰}{il, wol, seong, jin}{sun; moon; stars; the starless sky}{The four bodies of heaven in Shao Yong. Choi names the four numbers of a proportion after them: 日一率 sun, the first rate, 月二率 moon, the second rate, 星三率 stars, the third rate, 辰四率 the starless sky, the fourth rate. Three are given, and the fourth is hidden, like the part of the sky where no star is seen.}{\Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-014.1}{14.1}}{}
\TermRow{18}{陰\GlossSep 陽}{eum, yang}{yin; yang}{}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-006.3}{6.3}, \Go{u-gusuryak-009.1}{9.1}}{}
\TermRow{19}{乾\GlossSep 坤\GlossSep 六子}{geon, gon, yukja}{Qian (heaven); Kun (earth); the six children}{The first two figures of the Changes and the six that come from them.}{\Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.11}{10.11}, \Go{u-gusuryak-025.9}{25.9} \dots}{}
\TermRow{20}{體\GlossSep 用}{che, yong}{body; use}{What a thing is, and what it does.}{\Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-015.5}{15.5}, \Go{u-gusuryak-015.13}{15.13}}{}
\TermRow{21}{理\GlossSep 象}{i, sang}{principle; image}{}{\Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-022.20}{22.20}}{}
\TermRow{22}{消\GlossSep 息}{so, sik}{wane; grow}{As the moon does. 减 is waning and 加 growing.}{\Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-010.11}{10.11}, \Go{u-gusuryak-014.17}{14.17}}{}
\TermRow{23}{損\GlossSep 益}{son, ik}{loss; gain}{Also the names of two neighboring figures of the Changes.}{\Go{u-gusuryak-011.5}{11.5}, \Go{u-gusuryak-011.7}{11.7}, \Go{u-gusuryak-011.12}{11.12}}{}
\TermRow{24}{正\GlossSep 變}{jeong, byeon}{regular; changed}{The regular methods and those that are made from them by a change. \mbox{正之正,} \mbox{正之變,} \mbox{變之正,} \mbox{變之變:} the regular of the regular, the changed of the regular, the regular of the changed, the changed of the changed.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.21}{10.21}}{}
\TermRow{25}{天數\GlossSep 地數}{cheonsu, jisu}{heaven’s numbers; earth’s numbers}{The odd and the even ones from 1 to 10.}{\Go{u-gusuryak-025.2}{25.2}, \Go{u-gusuryak-025.30}{25.30}, \Go{u-gusuryak-025.31}{25.31}, \Go{u-gusuryak-025.33}{25.33} \dots}{}
\TermRow{26}{生數\GlossSep 成數}{saengsu, seongsu}{generating numbers; completing numbers}{1 to 5 and 6 to 10. In the chapter on places: a number while it comes into being, and a number that is complete.}{\Go{u-gusuryak-003.1}{3.1}, \Go{u-gusuryak-004.6}{4.6}, \Go{u-gusuryak-005.3}{5.3}, \Go{u-gusuryak-008.1}{8.1} \dots}{}
\TermRow{27}{河圖\GlossSep 河啚\GlossSep 洛書}{hado, nakseo}{the River Chart; the Luo Writing}{Two old figures of dots, 1 to 10 and 1 to 9; the second is the magic square of three.}{\Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-022.26}{22.26}, \Go{u-gusuryak-025.5}{25.5} \dots}{}
\TermRow{28}{大衍之數}{daeyeonjisu}{the number of the great expansion}{50, the number of the yarrow stalks.}{\Go{u-gusuryak-003.2}{3.2}}{}
\TermRow{29}{兀會\GlossSep 元會}{wonhoe}{cycle and epoch}{In Shao Yong a cycle, \mbox{元,} has 129,600 years and twelve epochs, \mbox{會.}}{\Go{u-gusuryak-010.1}{10.1}}{}
\TermRow{30}{化裁}{hwajae}{shape by change}{A word of the Changes.}{\Go{u-gusuryak-025.4}{25.4}, \Go{u-gusuryak-025.29}{25.29}, \Go{u-gusuryak-025.64}{25.64}}{}
\GlossHead{Numbers and places}
\TermRow{31}{小數\GlossSep 正數\GlossSep 大數}{sosu, jeongsu, daesu}{small numbers; middle numbers; great numbers}{Parts of the unit; 1 to 10,000; 100,000,000 and above. Elsewhere 正數 is a regular method or a positive number.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-004.7}{4.7}, \Go{u-gusuryak-005.2}{5.2} \dots}{}
\TermRow{32}{億\GlossSep 兆\GlossSep 京}{eok, jo, gyeong}{eok; jo; gyeong}{In the middle count of this book \(10^{8}\), \(10^{16}\), \(10^{24}\). 垓 hae, 秭 ja, 穰 yang, 溝 gu, 澗 gan, 正 jeong, 載 jae go on in the same way.}{\Go{u-gusuryak-004.7}{4.7}, \Go{u-gusuryak-005.2}{5.2}, \Go{u-gusuryak-005.3}{5.3}}{}
\TermRow{33}{上數\GlossSep 中數\GlossSep 下數}{sangsu, jungsu, hasu}{the upper, the middle, the lower count}{Three ways to use the names from 億 on.}{\Go{u-gusuryak-005.2}{5.2}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-025.3}{25.3} \dots}{}
\TermRow{34}{位\GlossSep 首位\GlossSep 尾位\GlossSep 末位}{wi, suwi, miwi, marwi}{place; first place; last place}{In a row of numbers also: term.}{\Go{u-gusuryak-005.1}{5.1}, \Go{u-gusuryak-005.3}{5.3}}{}
\TermRow{35}{進\GlossSep 退}{jin, toe}{move up; move back}{By one place on the board.}{\Go{u-gusuryak-010.9}{10.9}, \Go{u-gusuryak-010.10}{10.10}, \Go{u-gusuryak-010.11}{10.11}}{}
\TermRow{36}{定位}{jeongwi}{fixing the places}{}{\Go{u-gusuryak-005.4}{5.4}, \Go{u-gusuryak-010.15}{10.15}, \Go{u-gusuryak-010.16}{10.16}, \Go{u-gusuryak-010.17}{10.17} \dots}{}
\TermRow{37}{〇\GlossSep 零}{yeong}{0, or the circle that divides two parts of the text; and}{In \mbox{三零二之一,} 3 \(\frac{1}{2}\), 零 joins the whole number to the fraction.}{\Go{u-gusuryak-012.11}{12.11}}{}
\TermRow{38}{元數\GlossSep 法數}{wonsu, beopsu}{original number; working number}{What is multiplied, and what it is multiplied or divided by. In a calculation also multiplier and divisor.}{\Go{u-gusuryak-009.11}{9.11}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.5}{10.5} \dots}{}
\TermRow{39}{實\GlossSep 實數\GlossSep 積數\GlossSep 商數}{sil, silsu, jeoksu, sangsu}{dividend; the number worked on; product; quotient}{}{\Go{u-gusuryak-004.1}{4.1}, \Go{u-gusuryak-009.11}{9.11}, \Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-014.9}{14.9} \dots}{}
\TermRow{40}{顯數\GlossSep 隱數}{hyeonsu, eunsu}{open number; hidden number}{The one that is given and the one that is asked for.}{\Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-015.16}{15.16}, \Go{u-gusuryak-016.32}{16.32}, \Go{u-gusuryak-016.37}{16.37}}{}
\TermRow{41}{夫\GlossSep 妻\GlossSep 母\GlossSep 子}{bu, cheo, mo, ja}{husband; wife; mother; child}{In a product the original number is the husband and the multiplier the wife; in a division the divisor is the mother and the dividend the child. In a fraction 母 is the denominator and 子 the numerator.}{\Go{u-gusuryak-009.11}{9.11}, \Go{u-gusuryak-009.17}{9.17}}{}
\TermRow{42}{綱數\GlossSep 目數}{gangsu, moksu}{heading number; item number}{The two factors in the table of nines.}{\Go{u-gusuryak-009.12}{9.12}, \Go{u-gusuryak-009.13}{9.13}}{}
\TermRow{43}{母數\GlossSep 子數}{mosu, jasu}{mother number; child number}{In the table of nines the two factors and their product; in the squares of 100 the tens and the units.}{\Go{u-gusuryak-009.12}{9.12}, \Go{u-gusuryak-009.13}{9.13}, \Go{u-gusuryak-009.14}{9.14}, \Go{u-gusuryak-009.15}{9.15} \dots}{}
\GlossHead{Reckoning with rods}
\TermRow{44}{筭}{san}{rod; reckoning, calculation}{}{\Go{u-gusuryak-007.2}{7.2}}{}
\TermRow{45}{布筭}{posan}{lay out the rods}{}{\Go{u-gusuryak-006.2}{6.2}, \Go{u-gusuryak-006.3}{6.3}, \Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.5}{10.5} \dots}{}
\TermRow{46}{從\GlossSep 衡\GlossSep 縱\GlossSep 橫}{jong, hyeong, hoeng}{upright; lying}{Units, hundreds, and ten thousands are laid with upright rods, tens and thousands with lying ones. In a square: down and across.}{\Go{u-gusuryak-006.3}{6.3}}{}
\TermRow{47}{格}{gyeok}{row; cell}{\mbox{一格筭,} \mbox{二格筭,} \mbox{三格筭,} \mbox{四格筭:} reckoning in one, two, three, four rows.}{\Go{u-gusuryak-010.3}{10.3}}{}
\TermRow{48}{呼\GlossSep 對呼}{ho, daeho}{call; call against each other}{Say the line of the multiplication table for two digits.}{\Go{u-gusuryak-010.4}{10.4}}{}
\TermRow{49}{九九}{gugu}{the table of nines}{Also nine times nine.}{\Go{u-gusuryak-009.12}{9.12}, \Go{u-gusuryak-009.17}{9.17}}{}
\TermRow{50}{因\GlossSep 囙}{in}{multiply by one digit}{}{\Go{u-gusuryak-010.16}{10.16}}{}
\TermRow{51}{加法}{gabeop}{adding}{Among the six changed methods: adding outside the body, for a multiplier that begins with 1.}{\Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-009.2}{9.2}, \Go{u-gusuryak-010.13}{10.13}, \Go{u-gusuryak-010.17}{10.17} \dots}{}
\TermRow{52}{乗\GlossSep 乗法}{seung, seungbeop}{multiply; multiplication}{Among the six changed methods: multiplying with the head held back.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-002.1}{2.1}, \Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-009.7}{9.7} \dots}{}
\TermRow{53}{歸\GlossSep 歸法\GlossSep 九歸}{gwi, gwibeop, gugwi}{return; the returning method; the nine returns}{Dividing by one digit with the division rhymes.}{\Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.8}{10.8}, \Go{u-gusuryak-010.13}{10.13} \dots}{}
\TermRow{54}{减\GlossSep 减法}{gam, gambeop}{take away; subtraction}{Among the six changed methods: taking away outside the body, for a divisor that begins with 1.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-009.2}{9.2}, \Go{u-gusuryak-010.14}{10.14} \dots}{}
\TermRow{55}{除\GlossSep 除法\GlossSep 歸除}{je, jebeop, gwije}{divide, take away; division; return and take away}{Among the six changed methods: dividing by several digits with the rhymes.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-010.10}{10.10} \dots}{}
\TermRow{56}{步乗\GlossSep 影筭}{boseung, yeongsan}{multiplying step by step; shadow reckoning}{The full multiplication with three rows: the working number walks along under the original number.}{\Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-010.11}{10.11}, \Go{u-gusuryak-010.21}{10.21} \dots}{}
\TermRow{57}{商除}{sangje}{division by trial}{Every digit of the quotient is estimated.}{\Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-010.11}{10.11} \dots}{}
\TermRow{58}{身\GlossSep 本身\GlossSep 身外\GlossSep 挨身\GlossSep 隔位}{sin, bonsin, sinoe, aesin, gyeogwi}{the body; itself; outside the body; right beside the body; a place farther on}{The number that is being multiplied or divided, as it stands on the board.}{\Go{u-gusuryak-006.2}{6.2}, \Go{u-gusuryak-010.5}{10.5}, \Go{u-gusuryak-010.16}{10.16}, \Go{u-gusuryak-010.18}{10.18}, \Go{u-gusuryak-010.21}{10.21} \dots}{}
\TermRow{59}{留頭}{yudu}{with the head held back}{The first digit of the multiplier comes last.}{\Go{u-gusuryak-010.6}{10.6}, \Go{u-gusuryak-010.13}{10.13}, \Go{u-gusuryak-010.14}{10.14}}{}
\TermRow{60}{成功者去}{seonggongjageo}{what has done its work goes}{A digit that has been used is taken off the board.}{\Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.6}{10.6}}{}
\TermRow{61}{還原}{hwanwon}{going back to the source}{Undoing a calculation by its reverse.}{\Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-010.11}{10.11} \dots}{}
\TermRow{62}{命之\GlossSep 命分}{myeongji, myeongbun}{name it; name the parts}{Give a remainder as a fraction.}{\Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-012.3}{12.3}, \Go{u-gusuryak-015.14}{15.14} \dots}{}
\TermRow{63}{而一}{iil}{one for each; divide by}{One for every time that the dividend holds the divisor; so the old books say divide.}{\Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-011.2}{11.2}, \Go{u-gusuryak-011.10}{11.10}, \Go{u-gusuryak-011.12}{11.12} \dots}{}
\TermRow{64}{損乗\GlossSep 益除}{sonseung, ikje}{multiplying by loss; dividing by gain}{Taking away what the multiplier lacks of 10, and adding what the divisor lacks of 10.}{\Go{u-gusuryak-011.3}{11.3}, \Go{u-gusuryak-011.4}{11.4}, \Go{u-gusuryak-011.5}{11.5}, \Go{u-gusuryak-011.6}{11.6} \dots}{}
\TermRow{65}{求一}{guil}{making it one}{Both numbers are doubled or halved until the working number begins with 1.}{\Go{u-gusuryak-011.8}{11.8}, \Go{u-gusuryak-011.9}{11.9}, \Go{u-gusuryak-016.31}{16.31}, \Go{u-gusuryak-016.36}{16.36}}{}
\TermRow{66}{雙一}{ssangil}{twos and ones}{Multiplying and dividing with doubles and singles only.}{\Go{u-gusuryak-011.10}{11.10}, \Go{u-gusuryak-011.11}{11.11}, \Go{u-gusuryak-011.12}{11.12}}{}
\TermRow{67}{金蟬脫殼}{geumseontalgak}{the golden cicada slips its shell}{Another name for it.}{\Go{u-gusuryak-011.10}{11.10}}{}
\GlossHead{The sixteen methods of the four images}
\TermRow{68}{絫加\GlossSep 絫减\GlossSep 累加\GlossSep 累減}{nuga, nugam}{adding over and over; taking away over and over}{}{\Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-011.1}{11.1}, \Go{u-gusuryak-014.1}{14.1}, \Go{u-gusuryak-020.1}{20.1} \dots}{}
\TermRow{69}{相乗\GlossSep 相除}{sangseung, sangje}{multiplying; dividing}{One number by one other.}{\Go{u-gusuryak-009.14}{9.14}, \Go{u-gusuryak-010.3}{10.3}, \Go{u-gusuryak-012.12}{12.12}, \Go{u-gusuryak-014.1}{14.1} \dots}{}
\TermRow{70}{緫乗\GlossSep 緫除\GlossSep 總乗\GlossSep 總除}{chongseung, chongje}{multiplying all together; dividing by all together}{}{\Go{u-gusuryak-014.17}{14.17}, \Go{u-gusuryak-015.1}{15.1} \dots}{}
\TermRow{71}{準乗\GlossSep 準除}{junseung, junje}{multiplying to a standard; dividing to a standard}{The rule of three, direct and inverse.}{\Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-014.17}{14.17}, \Go{u-gusuryak-015.1}{15.1}, \Go{u-gusuryak-015.27}{15.27} \dots}{}
\TermRow{72}{方乗\GlossSep 方除}{bangseung, bangje}{multiplying by the side; dividing by the side}{Squares and areas; roots.}{\Go{u-gusuryak-016.1}{16.1}, \Go{u-gusuryak-016.3}{16.3}, \Go{u-gusuryak-016.11}{16.11}, \Go{u-gusuryak-016.12}{16.12} \dots}{}
\TermRow{73}{子母準乗\GlossSep 勾股準除}{jamojunseung, gugojunje}{multiplying to a standard with mother and children; dividing to a standard with base and altitude}{Sharing in proportion; right triangles.}{\Go{u-gusuryak-016.22}{16.22}, \Go{u-gusuryak-016.23}{16.23}, \Go{u-gusuryak-016.39}{16.39}, \Go{u-gusuryak-016.40}{16.40}}{}
\TermRow{74}{逓乗\GlossSep 遞除\GlossSep 逓除}{cheseung, cheje}{multiplying by steps; dividing by steps}{Series and piles; their number of terms.}{\Go{u-gusuryak-017.1}{17.1}, \Go{u-gusuryak-017.57}{17.57} \dots}{}
\TermRow{75}{盈虛較乗\GlossSep 正負較除\GlossSep 較乗\GlossSep 較除}{yeongheogyoseung, jeongbugyoje, gyoseung, gyoje}{multiplying with a difference, by excess and shortfall; dividing with a difference, by positive and negative}{The rule of false position; linear equations.}{\Go{u-gusuryak-017.1}{17.1}, \Go{u-gusuryak-017.74}{17.74}, \Go{u-gusuryak-017.100}{17.100}, \Go{u-gusuryak-017.101}{17.101} \dots}{}
\GlossHead{Proportion}
\TermRow{76}{率}{yul}{rate}{}{\Go{u-gusuryak-015.5}{15.5}}{}
\TermRow{77}{孟率\GlossSep 仲率\GlossSep 叔率\GlossSep 季率}{maengnyul, jungnyul, sungnyul, gyeyul}{the eldest, the second, the third, the youngest rate}{The four rates called like brothers.}{\Go{u-gusuryak-015.25}{15.25}, \Go{u-gusuryak-015.34}{15.34}, \Go{u-gusuryak-016.35}{16.35} \dots}{}
\TermRow{78}{準\GlossSep 準表}{jun, junpyo}{standard; the gauge}{The second rate, by which the fourth is measured as a height is by a gauge pole.}{\Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-007.3}{7.3}, \Go{u-gusuryak-015.15}{15.15}, \Go{u-gusuryak-015.16}{15.16} \dots}{}
\TermRow{79}{表\GlossSep 景}{pyo, gyeong}{gauge pole; shadow}{}{\Go{u-gusuryak-015.16}{15.16}, \Go{u-gusuryak-015.34}{15.34}, \Go{u-gusuryak-016.54}{16.54}}{}
\TermRow{80}{交準\GlossSep 反準}{gyojun, banjun}{crossed standard; reversed standard}{}{\Go{u-gusuryak-015.34}{15.34}}{}
\TermRow{81}{合準\GlossSep 重準}{hapjun, jungjun}{joined standard; repeated standard}{Two conditions multiplied into one rate; one proportion after another.}{\Go{u-gusuryak-015.14}{15.14}, \Go{u-gusuryak-015.22}{15.22}, \Go{u-gusuryak-015.33}{15.33}, \Go{u-gusuryak-015.34}{15.34} \dots}{}
\TermRow{82}{紐數}{yusu}{knot}{A common divisor.}{\Go{u-gusuryak-012.27}{12.27}, \Go{u-gusuryak-015.18}{15.18}}{}
\TermRow{83}{異乗同除\GlossSep 同乗異除}{iseungdongje, dongseungije}{multiply by the unlike, divide by the like; multiply by the like, divide by the unlike}{The older names.}{\Go{u-gusuryak-015.13}{15.13}, \Go{u-gusuryak-015.27}{15.27}}{}
\TermRow{84}{改式\GlossSep 本式}{gaesik, bonsik}{changed layout; proper layout}{}{\Go{u-gusuryak-015.16}{15.16}, \Go{u-gusuryak-015.17}{15.17}, \Go{u-gusuryak-015.29}{15.29} \dots}{}
\TermRow{85}{原物\GlossSep 原價\GlossSep 今物\GlossSep 今價}{wonmul, wonga, geummul, geumga}{goods then; price then; goods now; price now}{}{\Go{u-gusuryak-015.28}{15.28}, \Go{u-gusuryak-016.37}{16.37}}{}
\TermRow{86}{大法\GlossSep 小法\GlossSep 大實\GlossSep 小實}{daebeop, sobeop, daesil, sosil}{the larger divisor, the smaller divisor; the larger dividend, the smaller dividend}{}{}{}
\TermRow{87}{衰\GlossSep 衰分}{soe, soebun}{grade; sharing by grades}{}{\Go{u-gusuryak-016.22}{16.22}, \Go{u-gusuryak-016.27}{16.27}}{}
\TermRow{88}{共母\GlossSep 緫衰\GlossSep 共子\GlossSep 緫實\GlossSep 各衰\GlossSep 各實}{gongmo, chongsoe, gongja, chongsil, gaksoe, gaksil}{the mothers together; the sum of the grades; the children together; the whole dividend; each grade; each dividend}{}{\Go{u-gusuryak-012.6}{12.6}, \Go{u-gusuryak-012.12}{12.12}, \Go{u-gusuryak-016.26}{16.26}, \Go{u-gusuryak-016.37}{16.37}, \Go{u-gusuryak-017.78}{17.78} \dots}{}
\TermRow{89}{較\GlossSep 較衰\GlossSep 借衰}{gyo, gyosoe, chasoe}{difference; grades by differences; borrowed grades}{}{\Go{u-gusuryak-012.5}{12.5}, \Go{u-gusuryak-016.22}{16.22}, \Go{u-gusuryak-016.32}{16.32} \dots}{}
\TermRow{90}{通數}{tongsu}{a number that suits all}{One that can be divided by all denominators.}{\Go{u-gusuryak-016.33}{16.33}, \Go{u-gusuryak-016.34}{16.34}, \Go{u-gusuryak-016.35}{16.35}, \Go{u-gusuryak-016.36}{16.36} \dots}{}
\TermRow{91}{甲\GlossSep 乙\GlossSep 丙\GlossSep 丁\GlossSep 戊}{gap, eul, byeong, jeong, mu}{A, B, C, D, E}{Persons in a problem; 己 F, 庚 G, 辛 H. The names of points in the drawings stay as characters.}{\Go{u-gusuryak-016.26}{16.26}, \Go{u-gusuryak-016.44}{16.44}, \Go{u-gusuryak-016.46}{16.46}}{}
\GlossHead{Fractions}
\TermRow{92}{之分}{jibun}{fractions}{}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-012.1}{12.1}}{}
\TermRow{93}{三之二\GlossSep 七之四}{samjii, chiljisa}{\(\frac{2}{3}\); \(\frac{4}{7}\)}{The denominator comes first: of three, two.}{\Go{u-gusuryak-012.12}{12.12}, \Go{u-gusuryak-012.14}{12.14} \dots}{}
\TermRow{94}{整}{jeong}{whole number}{}{\Go{u-gusuryak-012.8}{12.8}}{}
\TermRow{95}{命分\GlossSep 約分\GlossSep 課分\GlossSep 合分\GlossSep 析分\GlossSep 通分\GlossSep 加分\GlossSep 减分\GlossSep 乗分\GlossSep 除分}{myeongbun, yakbun, gwabun, hapbun, seokbun, tongbun, gabun, gambun, seungbun, jebun}{naming, reducing, comparing, joining, splitting, converting, adding, subtracting, multiplying, dividing fractions}{}{\Go{u-gusuryak-012.1}{12.1}, \Go{u-gusuryak-012.3}{12.3}, \Go{u-gusuryak-012.5}{12.5}, \Go{u-gusuryak-012.6}{12.6}, \Go{u-gusuryak-012.7}{12.7} \dots}{}
\TermRow{96}{互乗\GlossSep 互减}{hoseung, hogam}{cross-multiply; take away in turn}{}{\Go{u-gusuryak-012.4}{12.4}, \Go{u-gusuryak-012.5}{12.5}, \Go{u-gusuryak-012.6}{12.6} \dots}{}
\TermRow{97}{倒位}{dowi}{turned upside down}{}{\Go{u-gusuryak-012.20}{12.20}, \Go{u-gusuryak-012.25}{12.25}, \Go{u-gusuryak-012.26}{12.26}, \Go{u-gusuryak-012.27}{12.27}}{}
\GlossHead{Fields and roots}
\TermRow{98}{方田\GlossSep 直田\GlossSep 圓田\GlossSep 勾股田\GlossSep 圭}{bangjeon, jikjeon, wonjeon, gugojeon, gyu}{square field; rectangular field; round field; base-and-altitude field; jade tablet}{The last is a triangle with two equal sides.}{\Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-010.6}{10.6}, \Go{u-gusuryak-016.3}{16.3}, \Go{u-gusuryak-016.7}{16.7}, \Go{u-gusuryak-016.8}{16.8} \dots}{}
\TermRow{99}{方面\GlossSep 積\GlossSep 羃}{bangmyeon, jeok, myeok}{side of the square; area, volume; square, power}{}{\Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-016.3}{16.3}, \Go{u-gusuryak-016.18}{16.18} \dots}{}
\TermRow{100}{方四圓三}{bangsawonsam}{square four, round three}{The circle takes \(\frac{3}{4}\) of the square around it.}{\Go{u-gusuryak-016.7}{16.7}}{}
\TermRow{101}{借一筭\GlossSep 借筭}{chailsan, chasan}{borrow one rod; the borrowed rod}{1, set down as the first rate.}{\Go{u-gusuryak-014.5}{14.5}, \Go{u-gusuryak-014.9}{14.9}, \Go{u-gusuryak-016.20}{16.20}, \Go{u-gusuryak-016.32}{16.32} \dots}{}
\TermRow{102}{演筭\GlossSep 演虛}{yeonsan, yeonheo}{the number that is unrolled; unroll an assumed number}{An auxiliary number.}{\Go{u-gusuryak-016.4}{16.4}, \Go{u-gusuryak-016.20}{16.20}, \Go{u-gusuryak-016.32}{16.32}}{}
\TermRow{103}{初商\GlossSep 續商}{chosang, soksang}{the first digit of the quotient; the next digit}{Also of a root.}{\Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-010.8}{10.8}, \Go{u-gusuryak-010.9}{10.9}, \Go{u-gusuryak-010.10}{10.10} \dots}{}
\TermRow{104}{方法\GlossSep 㢘\GlossSep 㢘法\GlossSep 隅\GlossSep 隅法}{bangbeop, yeom, yeombeop, u, ubeop}{square divisor; edge; edge divisor; corner; corner divisor}{㢘 is \mbox{廉.}}{\Go{u-gusuryak-016.14}{16.14}, \Go{u-gusuryak-016.18}{16.18}, \Go{u-gusuryak-016.20}{16.20}, \Go{u-gusuryak-016.40}{16.40}, \Go{u-gusuryak-024.10}{24.10} \dots}{}
\TermRow{105}{從方\GlossSep 從廉\GlossSep 帶從\GlossSep 減從}{jongbang, jongnyeom, daejong, gamjong}{appended square; appended edge; with an appended term; with a term taken away}{}{\Go{u-gusuryak-016.6}{16.6}, \Go{u-gusuryak-016.15}{16.15}, \Go{u-gusuryak-016.17}{16.17} \dots}{}
\TermRow{106}{平方\GlossSep 立方}{pyeongbang, ipbang}{square; cube}{}{\Go{u-gusuryak-016.15}{16.15}, \Go{u-gusuryak-016.17}{16.17}, \Go{u-gusuryak-016.18}{16.18}, \Go{u-gusuryak-016.19}{16.19} \dots}{}
\TermRow{107}{平㢘\GlossSep 長㢘\GlossSep 上㢘\GlossSep 下㢘}{pyeongnyeom, jangnyeom, sangnyeom, haryeom}{flat edge; long edge; upper edge; lower edge}{}{\Go{u-gusuryak-016.18}{16.18}, \Go{u-gusuryak-016.20}{16.20}}{}
\TermRow{108}{天元一}{cheonwonil}{the celestial element}{The unknown in Zhu Shijie.}{\Go{u-gusuryak-016.20}{16.20}}{}
\TermRow{109}{長\GlossSep 平\GlossSep 和}{jang, pyeong, hwa}{length; breadth; sum}{}{\Go{u-gusuryak-016.17}{16.17}}{}
\GlossHead{Series, piles, and doubling}
\TermRow{110}{遍加\GlossSep 逓加\GlossSep 循次}{pyeonga, chega, suncha}{adding step by step; in order}{An arithmetic series.}{\Go{u-gusuryak-005.1}{5.1}, \Go{u-gusuryak-016.26}{16.26}, \Go{u-gusuryak-017.3}{17.3} \dots}{}
\TermRow{111}{超加\GlossSep 超位}{choga, chowi}{adding by leaps}{A step greater than 1. \mbox{超母,} the mother of the leaps, is the step.}{\Go{u-gusuryak-017.4}{17.4}, \Go{u-gusuryak-017.7}{17.7}, \Go{u-gusuryak-017.15}{17.15}, \Go{u-gusuryak-017.17}{17.17} \dots}{}
\TermRow{112}{堆垜\GlossSep 尖堆\GlossSep 平堆}{toeta, cheomtoe, pyeongtoe}{piles; pointed pile; flat-topped pile}{A series from 1 and a series from a greater number, drawn as a triangle and as a trapezoid.}{\Go{u-gusuryak-017.3}{17.3}, \Go{u-gusuryak-017.4}{17.4}, \Go{u-gusuryak-017.6}{17.6} \dots}{}
\TermRow{113}{圭\GlossSep 梯}{gyu, je}{jade tablet; ladder}{Triangle and trapezoid.}{\Go{u-gusuryak-017.4}{17.4}}{}
\TermRow{114}{圓箭\GlossSep 方箭\GlossSep 三稜箭}{wonjeon, bangjeon, samneungjeon}{round, square, three-edged bundles of arrows}{Bundles about one in the middle, with 6, 8, or 9 more in every ring.}{\Go{u-gusuryak-017.8}{17.8}, \Go{u-gusuryak-017.9}{17.9}, \Go{u-gusuryak-017.11}{17.11} \dots}{}
\TermRow{115}{三角垜\GlossSep 四角垜}{samgakta, sagakta}{three-cornered pile; four-cornered pile}{Fruit in layers.}{\Go{u-gusuryak-017.28}{17.28}, \Go{u-gusuryak-017.29}{17.29}, \Go{u-gusuryak-017.63}{17.63}, \Go{u-gusuryak-017.64}{17.64}}{}
\TermRow{116}{底子\GlossSep 底脚}{jeoja, jeogak}{the bottom row}{}{\Go{u-gusuryak-017.28}{17.28}, \Go{u-gusuryak-017.29}{17.29}, \Go{u-gusuryak-017.30}{17.30}, \Go{u-gusuryak-017.31}{17.31} \dots}{}
\TermRow{117}{倍加\GlossSep 倍母}{baega, baemo}{adding by multiples; the mother of the multiple}{A geometric series; its factor less 1.}{\Go{u-gusuryak-017.34}{17.34}, \Go{u-gusuryak-017.38}{17.38}, \Go{u-gusuryak-017.39}{17.39}, \Go{u-gusuryak-017.40}{17.40} \dots}{}
\GlossHead{Excess and shortfall; measures side by side}
\TermRow{118}{盈\GlossSep 虛\GlossSep 朒\GlossSep 不足\GlossSep 適足}{yeong, heo, yuk, buljok, jeokjok}{excess; empty; lag; shortfall; exactly enough}{}{\Go{u-gusuryak-009.4}{9.4}, \Go{u-gusuryak-009.6}{9.6}, \Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-017.74}{17.74}, \Go{u-gusuryak-017.79}{17.79} \dots}{}
\TermRow{119}{盈朒}{yeongnyuk}{excess and lag}{The name of the chapter.}{\Go{u-gusuryak-017.74}{17.74}, \Go{u-gusuryak-017.80}{17.80}, \Go{u-gusuryak-017.81}{17.81}, \Go{u-gusuryak-017.82}{17.82} \dots}{}
\TermRow{120}{借盈\GlossSep 虛數}{chayeong, heosu}{borrowed excess; an assumed number}{Problems with one unknown, solved by trying two numbers.}{\Go{u-gusuryak-016.32}{16.32}, \Go{u-gusuryak-016.34}{16.34}, \Go{u-gusuryak-017.74}{17.74}, \Go{u-gusuryak-017.82}{17.82} \dots}{}
\TermRow{121}{左母\GlossSep 右母}{jwamo, umo}{left mother; right mother}{The number that belongs to each side.}{\Go{u-gusuryak-017.79}{17.79}, \Go{u-gusuryak-017.81}{17.81}}{}
\TermRow{122}{方程}{bangjeong}{measures side by side}{Linear equations, set out in columns of rods.}{\Go{u-gusuryak-017.100}{17.100}, \Go{u-gusuryak-017.115}{17.115}, \Go{u-gusuryak-018.1}{18.1}, \Go{u-gusuryak-019.1}{19.1}}{}
\TermRow{123}{正\GlossSep 負}{jeong, bu}{positive; negative}{Red and black rods; in the print a stroke goes through a negative number.}{\Go{u-gusuryak-017.100}{17.100}}{}
\TermRow{124}{同名\GlossSep 異名}{dongmyeong, imyeong}{the same name; different names}{}{\Go{u-gusuryak-017.105}{17.105}, \Go{u-gusuryak-017.115}{17.115}}{}
\TermRow{125}{無人}{muin}{has nobody across from it}{}{\Go{u-gusuryak-017.112}{17.112}, \Go{u-gusuryak-017.114}{17.114}, \Go{u-gusuryak-017.115}{17.115}}{}
\TermRow{126}{遍乗\GlossSep 徧乗}{pyeonseung}{multiply all through}{}{\Go{u-gusuryak-012.6}{12.6}, \Go{u-gusuryak-017.3}{17.3}, \Go{u-gusuryak-017.105}{17.105}, \Go{u-gusuryak-017.108}{17.108} \dots}{}
\GlossHead{Measuring with square and gauge}
\TermRow{127}{矩度}{gudo}{the measuring square}{A square board with a sight, a plumb line, and two scales of 12 parts, the quadratum geometricum of the Jesuits.}{\Go{u-gusuryak-016.52}{16.52}, \Go{u-gusuryak-016.53}{16.53}, \Go{u-gusuryak-016.55}{16.55}, \Go{u-gusuryak-016.57}{16.57} \dots}{}
\TermRow{128}{矩極}{gugeuk}{the corner of the square}{From it the plumb line hangs.}{\Go{u-gusuryak-016.53}{16.53}}{}
\TermRow{129}{直影\GlossSep 倒影\GlossSep 直度\GlossSep 倒度}{jigyeong, doyeong, jikdo, dodo}{the upright shadow; the turned shadow; the upright scale; the turned scale}{The two scales, umbra recta and umbra versa.}{\Go{u-gusuryak-016.54}{16.54}, \Go{u-gusuryak-016.55}{16.55} \dots}{}
\TermRow{130}{權線\GlossSep 權}{gwonseon, gwon}{plumb line; weight}{}{\Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-004.6}{4.6}, \Go{u-gusuryak-016.57}{16.57}, \Go{u-gusuryak-016.58}{16.58} \dots}{}
\TermRow{131}{竅\GlossSep 通光\GlossSep 耳}{gyu, tonggwang, i}{hole; light hole; ear}{The sights.}{\Go{u-gusuryak-016.53}{16.53}, \Go{u-gusuryak-016.57}{16.57} \dots}{}
\TermRow{132}{重矩\GlossSep 重表}{junggu, jungpyo}{the double square; the double gauge}{Measuring from two places.}{\Go{u-gusuryak-016.47}{16.47}, \Go{u-gusuryak-016.48}{16.48}, \Go{u-gusuryak-016.51}{16.51}}{}
\TermRow{133}{前却}{jeongak}{step forward or back}{}{\Go{u-gusuryak-010.7}{10.7}, \Go{u-gusuryak-016.70}{16.70}}{}
\TermRow{134}{平鏡}{pyeonggyeong}{level mirror}{}{\Go{u-gusuryak-016.43}{16.43}, \Go{u-gusuryak-016.44}{16.44}}{}
\TermRow{135}{相參直}{sangsamjik}{in one line}{}{\Go{u-gusuryak-016.46}{16.46}, \Go{u-gusuryak-016.48}{16.48}, \Go{u-gusuryak-016.53}{16.53}, \Go{u-gusuryak-016.67}{16.67} \dots}{}
\GlossHead{Other ways to reckon}
\TermRow{136}{文筭\GlossSep 寫筭}{munsan, sasan}{written reckoning; reckoning by writing}{}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-022.1}{22.1}, \Go{u-gusuryak-022.16}{22.16} \dots}{}
\TermRow{137}{鋪地錦}{pojigeum}{brocade spread on the ground}{The lattice for multiplying.}{\Go{u-gusuryak-022.1}{22.1}}{}
\TermRow{138}{格眼\GlossSep 罫}{gyeogan, gwae}{cell; box of the grid}{}{\Go{u-gusuryak-022.15}{22.15}, \Go{u-gusuryak-022.16}{22.16}, \Go{u-gusuryak-022.18}{22.18} \dots}{}
\TermRow{139}{勾}{gu}{strike out}{In written subtraction. Elsewhere the base of a triangle.}{\Go{u-gusuryak-022.5}{22.5}}{}
\TermRow{140}{珠筭}{jusan}{reckoning with beads}{The abacus.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-023.3}{23.3}}{}
\TermRow{141}{籌筭\GlossSep 籌}{jusan, ju}{reckoning with strips; strip}{Napier's bones, which Giacomo Rho had described in Chinese in 1628.}{\Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-002.1}{2.1}, \Go{u-gusuryak-022.16}{22.16}, \Go{u-gusuryak-024.1}{24.1} \dots}{}
\TermRow{142}{匣}{gap}{case}{}{\Go{u-gusuryak-024.3}{24.3}}{}
\GlossHead{Charts}
\TermRow{143}{陽啚\GlossSep 陰啚}{yangdo, eumdo}{yang chart; yin chart}{Two squares with the same numbers.}{\Go{u-gusuryak-025.8}{25.8}, \Go{u-gusuryak-025.9}{25.9}, \Go{u-gusuryak-025.11}{25.11}, \Go{u-gusuryak-025.17}{25.17} \dots}{}
\TermRow{144}{宮}{gung}{palace}{One group of a chart; so the nine cells of the Luo Writing are called.}{\Go{u-gusuryak-025.17}{25.17}, \Go{u-gusuryak-025.65}{25.65}}{}
\TermRow{145}{子}{ja}{number}{In the charts: one of the numbers that are placed. 二十一子作二十五\mbox{子用:} 21 numbers serve as 25, since some belong to two groups.}{\Go{u-gusuryak-025.30}{25.30}}{}
\TermRow{146}{用五\GlossSep 用六\GlossSep 用七\GlossSep 用八\GlossSep 用九}{yongo, yongnyuk, yongchil, yongpal, yonggu}{in fives; in sixes; in sevens; in eights; in nines}{How many numbers make a group.}{\Go{u-gusuryak-010.17}{10.17}, \Go{u-gusuryak-010.20}{10.20}, \Go{u-gusuryak-011.7}{11.7}, \Go{u-gusuryak-011.11}{11.11}, \Go{u-gusuryak-025.57}{25.57} \dots}{}
\TermRow{147}{衍數\GlossSep 易數\GlossSep 範數}{yeonsu, yeoksu, beomsu}{the number of the expansion (49); the number of the Changes (64); the number of the Great Plan (9)}{}{\Go{u-gusuryak-009.13}{9.13}, \Go{u-gusuryak-025.13}{25.13}, \Go{u-gusuryak-025.14}{25.14} \dots}{}
\TermRow{148}{重儀\GlossSep 重象\GlossSep 重卦}{jungui, jungsang, junggwae}{the doubled modes (16); the doubled images; the doubled figures (64)}{}{\Go{u-gusuryak-010.8}{10.8}, \Go{u-gusuryak-025.55}{25.55}, \Go{u-gusuryak-025.58}{25.58} \dots}{}
\TermRow{149}{章策\GlossSep 氣策\GlossSep 候策}{jangchaek, gichaek, huchaek}{the stalks of the cycle (19 years); of the solar terms (24); of the five-day periods (72)}{}{\Go{u-gusuryak-025.56}{25.56}, \Go{u-gusuryak-025.57}{25.57}, \Go{u-gusuryak-025.62}{25.62}}{}
\TermRow{150}{脊}{cheok}{ridge}{The diagonal.}{\Go{u-gusuryak-025.23}{25.23}, \Go{u-gusuryak-025.46}{25.46}}{}
\TermRow{151}{隊}{dae}{squad}{}{\Go{u-gusuryak-025.61}{25.61}}{}
\TermRow{152}{武侯陣啚}{muhujindo}{the Martial Marquis’s chart of the battle array}{Zhuge Liang (181–234) and his eightfold array.}{\Go{u-gusuryak-025.61}{25.61}}{}
\GlossHead{Chapters of the Nine Chapters}
\TermRow{153}{方田\GlossSep 粟米\GlossSep 粟布\GlossSep 衰分}{bangjeon, songmi, sokpo, soebun}{Rectangular Fields; Millet and Rice; Millet and Cloth; Sharing by Grades}{}{\Go{u-gusuryak-016.3}{16.3}, \Go{u-gusuryak-016.22}{16.22}, \Go{u-gusuryak-018.1}{18.1}, \Go{u-gusuryak-019.1}{19.1} \dots}{}
\TermRow{154}{少廣\GlossSep 商功\GlossSep 均輸}{sogwang, sanggong, gyunsu}{Small Width; Assessing Labor; Fair Transport}{}{\Go{u-gusuryak-016.11}{16.11}, \Go{u-gusuryak-018.1}{18.1}, \Go{u-gusuryak-019.1}{19.1} \dots}{}
\TermRow{155}{盈朒\GlossSep 方程\GlossSep 勾股\GlossSep 句股}{yeongnyuk, bangjeong, gugo}{Excess and Lag; Measures Side by Side; Base and Altitude}{}{\Go{u-gusuryak-016.1}{16.1}, \Go{u-gusuryak-017.74}{17.74}, \Go{u-gusuryak-017.100}{17.100}, \Go{u-gusuryak-018.1}{18.1} \dots}{}
\GlossHead{Measures}
\TermRow{156}{忽\GlossSep 絲\GlossSep 毫\GlossSep 釐\GlossSep 分\GlossSep 寸\GlossSep 尺\GlossSep 丈\GlossSep 引}{hol, sa, ho, ri, pun, chon, cheok, jang, in}{hol, sa, ho, li, pun, chon, cheok, jang, in}{Lengths, each ten times the one before; the small ones are also parts of a nyang and tenths in general. 釐 (also \mbox{厘)} and 里 sound alike in Korean; here the hundredth is written li and the mile ri.}{\Go{u-gusuryak-004.3}{4.3}}{}
\TermRow{157}{步\GlossSep 尋\GlossSep 常\GlossSep 端\GlossSep 匹\GlossSep 里}{bo, sim, sang, dan, pil, ri}{bo, sim, sang, dan, pil, ri}{5 cheok make a bo, 300 or 360 bo a ri.}{\Go{u-gusuryak-004.3}{4.3}}{}
\TermRow{158}{畒}{myo}{myo}{240 square bo.}{\Go{u-gusuryak-014.12}{14.12}, \Go{u-gusuryak-015.33}{15.33}}{}
\TermRow{159}{結\GlossSep 負\GlossSep 束\GlossSep 把}{gyeol, bu, sok, pa}{gyeol, bu, sok, pa}{Korean measures of land by its harvest.}{\Go{u-gusuryak-004.3}{4.3}}{}
\TermRow{160}{圭\GlossSep 撮\GlossSep 抄\GlossSep 勺\GlossSep 合\GlossSep 升\GlossSep 斗\GlossSep 石\GlossSep 斛\GlossSep 龠}{gyu, chwal, cho, jak, hap, seung, du, seok, gok, yak}{gyu, chwal, cho, jak, hap, seung, du, seok, gok, yak}{Volumes. In Korea 15 du made a seok.}{\Go{u-gusuryak-004.4}{4.4}}{}
\TermRow{161}{黍\GlossSep 絫\GlossSep 銖\GlossSep 錙\GlossSep 分\GlossSep 两\GlossSep 兩\GlossSep 斤\GlossSep 鈞}{seo, ru, su, chi, pun, nyang, geun, gyun}{seo, ru, su, chi, pun, nyang, geun, gyun}{Weights: 24 su make a nyang, 16 nyang a geun, 30 geun a gyun.}{\Go{u-gusuryak-004.5}{4.5}}{}
\TermRow{162}{錢\GlossSep 文\GlossSep 貫\GlossSep 錠}{jeon, mun, gwan, jeong}{jeon, mun, gwan, jeong}{錢 is a tenth of a nyang; as money, \mbox{錢,} it is just money. A gwan has 1,000 mun, a coin each.}{\Go{u-gusuryak-004.5}{4.5}}{}
\clearpage\Drop{measures}{0}{Measures and Numbers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Measures and Numbers}
\noindent The sizes that Choi Seok-jeong gives. Where two sizes stand, the books differ, or China and Korea. The numbers lead to the passages.\par
\vskip 8pt
\noindent\begin{minipage}[t]{.47\linewidth}\small\raggedright
{\color{Ink}Length}\hfill \Go{u-gusuryak-004.3}{4.3}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
忽 \emph{hol}&the thread that a silkworm spins\\
絲 \emph{sa}&10 \emph{hol}\\
毫 \emph{ho}&10 \emph{sa}\\
釐 \emph{li}&10 \emph{ho}\\
分 \emph{pun}&10 \emph{li}\\
寸 \emph{chon}&10 \emph{pun}\\
尺 \emph{cheok}&10 \emph{chon}\\
丈 \emph{jang}&10 \emph{cheok}\\
引 \emph{in}&10 \emph{jang}\\
步 \emph{bo}&5 or 6 \emph{cheok}\\
尋 \emph{sim}&8 \emph{cheok}\\
常 \emph{sang}&2 \emph{sim}\\
端 \emph{dan}&a length of cloth, 5 or 4 \emph{jang}\\
匹 \emph{pil}&a bolt of cloth, 32 or 24 \emph{cheok}, in Korea 40 or 35\\
里 \emph{ri}&360 or 300 \emph{bo}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Fields}\hfill \Go{u-gusuryak-004.3}{4.3}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
畝 \emph{myo}&240 square \emph{bo}, in China\\
把 \emph{pa}&1 \emph{cheok} of the Korean field foot, square\\
束 \emph{sok}&10 \emph{pa}\\
負 \emph{bu}&100 \emph{pa}\\
結 \emph{gyeol}&10,000 \emph{pa}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Money}\hfill \Go{u-gusuryak-004.5}{4.5}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
文 \emph{mun}&one coin\\
貫 \emph{gwan}&1,000 \emph{mun}\\
錠 \emph{jeong}&5 \emph{gwan}\\
錢 \emph{jeon}&in Korea 10 \emph{mun}\\
兩 \emph{nyang}&in Korea 100 large or 400 small coins\\
\end{tabular}\par\vskip 9pt
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\small\raggedright
{\color{Ink}Grain}\hfill \Go{u-gusuryak-004.4}{4.4}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
圭 \emph{gyu}&6 grains of millet\\
撮 \emph{chwal}&10 \emph{gyu}\\
抄 \emph{cho}&10 \emph{chwal}\\
勺 \emph{jak}&10 \emph{cho}\\
龠 \emph{yak}&1,200 grains, what the pipe of the yellow bell holds\\
合 \emph{hap}&10 \emph{jak}, or 2 \emph{yak}\\
升 \emph{seung}&10 \emph{hap}\\
斗 \emph{du}&10 \emph{seung}\\
斛 \emph{gok}&10 \emph{du}, also called 石 \emph{seok}\\
石 \emph{seok}&in Korea 15 \emph{du}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Weight}\hfill \Go{u-gusuryak-004.5}{4.5}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
黍 \emph{seo}&a grain of millet\\
絫 \emph{ru}&10 \emph{seo}\\
銖 \emph{su}&10 \emph{ru}\\
分 \emph{pun}&6 \emph{su}\\
錙 \emph{chi}&8 \emph{su}\\
兩 \emph{nyang}&24 \emph{su}; later divided into 10 \emph{jeon} 錢, 100 \emph{pun} 分, and 1,000 \emph{li} 釐\\
斤 \emph{geun}&16 \emph{nyang}\\
稱 \emph{ching}&15 \emph{geun}, in Korea 100\\
鈞 \emph{gyun}&30 \emph{geun}\\
石 \emph{seok}&4 \emph{gyun}\\
引 \emph{in}&200 \emph{geun}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Small numbers}\hfill \Go{u-gusuryak-004.7}{4.7}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
分 釐 毫 絲 忽 \emph{pun, li, ho, sa, hol}&1/10, 1/100, and so on, down to 1/100,000\\
微 纖 沙 塵 埃 渺 漠 \emph{mi, seom, sa, jin, ae, myo, mak}&go on in the same way\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Great numbers}\hfill \Go{u-gusuryak-005.2}{5.2}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}@{}}
億 兆 京 \emph{eok, jo, gyeong}&\(10^{8}\), \(10^{16}\), \(10^{24}\) in the middle count, which he uses; \(10^{5}\), \(10^{6}\), \(10^{7}\) in the lower; \(10^{8}\), \(10^{16}\), \(10^{32}\) in the upper\\
垓 秭 穰 溝 澗 正 載 \emph{hae, ja, yang, gu, gan, jeong, jae}&\(10^{32}\), \(10^{40}\), and so on, up to \(10^{80}\)\\
\end{tabular}\par\vskip 9pt
\end{minipage}\par

\clearpage\Drop{voice}{0}{How the English Was Made}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{How the English Was Made}
\noindent We know of no older English translation of the whole book. For some of the magic squares and circles of the last part there is a public project on GitHub, \href{https://github.com/gg582/gusuryak-translation}{gusuryak-translation} by gg582 (2026), with explanations, transcriptions, and reconstructions of the charts in English and Korean. It has an English translation, made by way of Korean, of the words that stand here in \Go{u-gusuryak-025.46}{25.46}, on the chart in the shape of a tortoise shell. We learned of it when our English was finished; its texts on the last charts were then read beside ours and beside the print, and nothing had to be changed.\par
\noindent Liu Guan-Ming and Ying Jia-Ming translate the opening paragraphs of the book (here \Go{u-gusuryak-003.1}{3.1} to \Go{u-gusuryak-003.3}{3.3}) and parts of what Choi says beside three of his squares of nine (\Go{u-gusuryak-025.66}{25.66} to \Go{u-gusuryak-025.70}{25.70}), in a paper on how he may have made them: \emph{Choi Seok-Jeong's Mathematical Innovations and the Early Developments of Orthogonal Latin Squares} (2026). We read it, too, when our English was finished, and the two agree. Where we have the Way, the River Chart, the Great Ultimate, body and use, they have the Dao, the River Diagram, the Supreme Ultimate, essence and function. They find, as we do, that two numbers of the yin square of nine in \Go{u-gusuryak-025.17}{25.17} have changed places. In the yin chart of pairs in \Go{u-gusuryak-025.66}{25.66} they exchange five pairs of cells. The sums that Choi gives for this chart, 90 and 30, are right in the print as it stands; after the exchange the first digits by themselves and the second digits by themselves have equal sums in every line as well, 45 and 15. That may be what he meant. Kim Sung Sook and Khang Mee Kyung (2010) report from the Korean translation a shorter repair, with three exchanges; it mends every line but two columns. Our chart follows the print.\par
\noindent Jeong Hae-nam and Heo Min put the whole book into Korean (\emph{Gusuryak}, two volumes, Seoul: Kyowoo, 2006). We had no copy of their translation. The sentences that Jeong quotes from it in his papers of 2009 and 2010 say the same as ours.\par
\Subhead{What the old books say about some of the words}
\noindent Choi Seok-jeong speaks in the words of the books that everybody around him knew by heart, above all those of the \emph{Changes} and of Shao Yong and Zhu Xi. The translator had these sentences in Chinese beside the text. Here they are with our English.\par
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}數}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 數者，一、十、百、千、萬也，所以算數事物，順性命之理也。\ Numbers are one, ten, a hundred, a thousand, and ten thousand. With them we count things and affairs, and so we follow the pattern of what things are and what is given to them. {\footnotesize(\emph{History of Han}, on pitch pipes and the calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}太極；兩儀；四象}\enspace \Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-013.1}{13.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 易有太極，是生兩儀，兩儀生四象，四象生八卦\ In the changing there is the Great Ultimate. It gives birth to the two modes, the two modes give birth to the four images, and the four images give birth to the eight figures. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}太極；太一}\enspace \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-016.37}{16.37}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 太極，道之極也。…太一，數之始也。\ The Great Ultimate is the utmost of the Way. … The Great One is the beginning of number. {\footnotesize(Shao Yong (1011--1077), \emph{Looking at Things}, outer chapters)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}太極}\enspace \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-016.37}{16.37}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 合而言之，萬物統體一太極也；分而言之，一物各具一太極也。\ Speaking of them together, the ten thousand things as one body are one Great Ultimate; speaking of them one by one, every single thing has its own Great Ultimate. {\footnotesize(Zhu Xi (1130--1200), on the \emph{Diagram of the Great Ultimate})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}天地之數}\enspace \Go{u-gusuryak-025.3}{25.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天一地二，天三地四，天五地六，天七地八，天九地十。\ Heaven one, earth two; heaven three, earth four; heaven five, earth six; heaven seven, earth eight; heaven nine, earth ten. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}河圖；洛書}\enspace \Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-006.3}{6.3}, \Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-022.26}{22.26}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 河出圖，洛出書，聖人則之。\ The River brought up the Chart, the Luo brought up the Writing, and the sages went by them. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}體；用}\enspace \Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-004.4}{4.4}, \Go{u-gusuryak-004.5}{4.5}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 河圖以五生數統五成數，而同處其方，蓋揭其全以示人，而道其常，數之體也。洛書以五奇數統四偶數，而各居其所，蓋主於陽以統陰，而肇其變，數之用也。\ In the River Chart the five generating numbers lead the five completing numbers, and each stands on one side with its partner. It holds up the whole for people to see and tells what always is: this is the body of number. In the Luo Writing the five odd numbers lead the four even ones, and each has a place of its own. Here yang is the host and leads yin, and change begins: this is the use of number. {\footnotesize(Zhu Xi, \emph{Introduction to the Study of the Changes})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}大衍之數}\enspace \Go{u-gusuryak-003.2}{3.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 大衍之數五十，其用四十有九。\ The number of the great expansion is fifty; forty-nine of them are used. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}參天兩地}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 參天兩地而倚數\ Three for heaven and two for earth: on this the numbers lean. {\footnotesize(The \emph{Changes}, ``Explaining the Figures'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}蓍策；過揲；掛扐}\enspace \Go{u-gusuryak-022.29}{22.29}, \Go{u-gusuryak-022.32}{22.32}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 分而為二以象兩，掛一以象三，揲之以四以象四時，歸奇於扐以象閏\ Divide them into two bundles, for the two; hang up one, for the three; count them off by fours, for the four seasons; put what is left over between the fingers, for the leap month. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I, on the yarrow stalks)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}道；器}\enspace \Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-003.1}{3.1}, \Go{u-gusuryak-003.3}{3.3}, \Go{u-gusuryak-004.2}{4.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 形而上者謂之道，形而下者謂之器。\ What is above form is called the Way; what has form is called a tool. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神而明之}\enspace \Go{u-gusuryak-008.1}{8.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 神而明之，存乎其人\ To make it come alive and shine is up to the person. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}探賾索隱}\enspace \Go{u-gusuryak-004.2}{4.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 探賾索隱，鉤深致遠\ To search what is tangled and look for what is hidden, to hook up what is deep and reach what is far. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}象；數}\enspace \Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-003.1}{3.1}, \Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-003.3}{3.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 物生而後有象，象而後有滋，滋而後有數。\ Things are born, and then there are images; after the images they grow; and once they grow there are numbers. {\footnotesize(\emph{Zuo Commentary}, Duke Xi, year 15)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}太陽；太陰；少陽；少陰}\enspace \Go{u-gusuryak-013.1}{13.1}, \Go{u-gusuryak-014.1}{14.1}, \Go{u-gusuryak-014.2}{14.2}, \Go{u-gusuryak-014.3}{14.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 太陽為日，太陰為月，少陽為星，少陰為辰，日月星辰交而天之體盡之矣\ Greater yang is the sun, greater yin the moon, lesser yang the stars, lesser yin the starless sky. Sun, moon, stars, and starless sky meet, and that is the whole body of heaven. {\footnotesize(Shao Yong, \emph{Looking at Things}, inner chapters)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}日；月；星；辰}\enspace \Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-010.4}{10.4}, \Go{u-gusuryak-010.19}{10.19}, \Go{u-gusuryak-011.1}{11.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天之體數四而用者三，不用者一也\ Heaven's body has the number four. Three are used, and one is not. {\footnotesize(Shao Yong, \emph{Looking at Things}, outer chapters)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}辰}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 辰，天壤也。\ The starless sky is the soil of heaven. {\footnotesize(Zhu Xi, \emph{Classified Conversations}, 2)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 空無星處謂之辰\ The empty places without a star are what one calls the starless sky. {\footnotesize(Zhu Xi, \emph{Classified Conversations}, 23)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}消；息}\enspace \Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-010.1}{10.1}, \Go{u-gusuryak-010.11}{10.11}, \Go{u-gusuryak-014.17}{14.17}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天地盈虛，與時消息\ Heaven and earth are full and empty, and with the times they wane and grow. {\footnotesize(The \emph{Changes}, ``Abundance'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}損；益}\enspace \Go{u-gusuryak-009.1}{9.1}, \Go{u-gusuryak-011.3}{11.3}, \Go{u-gusuryak-011.4}{11.4}, \Go{u-gusuryak-011.5}{11.5}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 損上益下，民說無疆\ Take away above and add below, and the people's joy has no end. {\footnotesize(The \emph{Changes}, ``Gain'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 損下益上，其道上行\ Take away below and add above, and the way leads upward. {\footnotesize(The \emph{Changes}, ``Loss'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}裒多益寡}\enspace \Go{u-gusuryak-012.1}{12.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 君子以裒多益寡，稱物平施。\ So one who is noble takes from where there is much and adds where there is little, weighs things, and gives out evenly. {\footnotesize(The \emph{Changes}, ``Modesty'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}律娶妻而呂生子}\enspace \Go{u-gusuryak-009.17}{9.17}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 律取妻，而呂生子\ A yang pipe takes a wife, and a yin pipe gives birth to a child. {\footnotesize(\emph{History of Han}, on pitch pipes and the calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}準；䂓；矩；繩；衡}\enspace \Go{u-gusuryak-004.2}{4.2}, \Go{u-gusuryak-004.5}{4.5}, \Go{u-gusuryak-004.6}{4.6}, \Go{u-gusuryak-006.2}{6.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 權與物鈞而生衡，衡運生規，規圜生矩，矩方生繩，繩直生準，準正則平衡而鈞權矣。\ When weight and thing are in balance, the scales are born; the scales swing, and the compass is born; the compass draws round, and the square is born; the square makes corners, and the line is born; the line is straight, and the level is born; and once the level is true, the scales hang even and the weight is in balance. {\footnotesize(\emph{History of Han}, on pitch pipes and the calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}先其筭命}\enspace \Go{u-gusuryak-004.2}{4.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 先其算命。\ First the count and the names. {\footnotesize(\emph{History of Han}, on pitch pipes and the calendar, from a lost book)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}語大；語小}\enspace \Go{u-gusuryak-004.7}{4.7}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 君子語大，天下莫能載焉；語小，天下莫能破焉。\ Let one who is noble speak of what is great: nothing under heaven can hold it. Let them speak of what is small: nothing under heaven can split it. {\footnotesize(\emph{The Mean in Use})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}正名}\enspace \Go{u-gusuryak-005.4}{5.4}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 必也正名乎\ It would have to be: putting the names right. {\footnotesize(\emph{Analects} 13)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}法}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 斷木為棋，梡革為鞠，亦皆有法焉。\ Even for cutting wood into playing pieces and shaping leather into a ball there are methods. {\footnotesize(Yang Xiong (53 BC--AD 18), \emph{Model Sayings})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}差若毫釐}\enspace \Go{u-gusuryak-005.4}{5.4}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 君子慎始，差若毫釐，繆以千里\ One who is noble takes care at the start: off by a hair there, and you miss by a thousand miles. {\footnotesize(\emph{Record of Rites}, ``Explaining the Classics'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}數；義}\enspace \Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-003.1}{3.1}, \Go{u-gusuryak-003.2}{3.2}, \Go{u-gusuryak-003.3}{3.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 禮之所尊，尊其義也。失其義，陳其數，祝史之事也。故其數可陳也，其義難知也。\ What is honored in the rites is their meaning. To lose the meaning and set out the numbers is work for the reciters and scribes. So their numbers can be set out, but their meaning is hard to know. {\footnotesize(\emph{Record of Rites}, ``One Animal for the Offering outside the City'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}宇宙在乎手}\enspace \Go{u-gusuryak-006.3}{6.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 宇宙在乎手，萬化生乎身。\ All space and time lie in the hand, and the ten thousand changes are born from the body. {\footnotesize(\emph{Classic of the Hidden Accord})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}宇；宙}\enspace \Go{u-gusuryak-006.3}{6.3}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 往古來今謂之宙，四方上下謂之宇\ From long ago until what is still to come is called \mbox{宙,} all time; the four sides, above, and below are called \mbox{宇,} all space. {\footnotesize(\emph{Huainanzi} (139 BC), ``All Customs Are Equal'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}物之不齊}\enspace \Go{u-gusuryak-012.1}{12.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 夫物之不齊，物之情也\ That things are not equal is how things are. {\footnotesize(\emph{Mencius} 3A)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}範驅；詭遇}\enspace \Go{u-gusuryak-010.21}{10.21}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 吾為之範我馳驅，終日不獲一；為之詭遇，一朝而獲十。\ I drove for him as the rules have it, and the whole day he did not hit one bird. I drove for him by tricks, and in one morning he hit ten. {\footnotesize(\emph{Mencius} 3B)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}千蹊萬徑}\enspace \Go{u-gusuryak-010.21}{10.21}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 千蹊萬徑，皆可以適國\ A thousand tracks and ten thousand paths, and all of them can take you to the capital. {\footnotesize(Zhu Xi, \emph{Questions on the Great Learning})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}摩；流}\enspace \Go{u-gusuryak-001.1}{1.1}, \Go{u-gusuryak-011.12}{11.12}, \Go{u-gusuryak-022.20}{22.20}, \Go{u-gusuryak-025.33}{25.33}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 木與木相摩則然，金與火相守則流。\ Rub wood on wood, and it burns; keep metal with fire, and it runs. {\footnotesize(\emph{Zhuangzi}, ``Things Outside'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}生數；成數}\enspace \Go{u-gusuryak-003.1}{3.1}, \Go{u-gusuryak-004.6}{4.6}, \Go{u-gusuryak-005.3}{5.3}, \Go{u-gusuryak-008.1}{8.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天一生水，地六成之\ Heaven's one gives birth to water, and earth's six completes it. {\footnotesize(Zhu Xi, \emph{Introduction to the Study of the Changes})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}六藝}\enspace \Go{u-gusuryak-021.1}{21.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 三曰六藝：禮、樂、射、御、書、數。\ The third is the six arts: rites, music, archery, driving, writing, and numbers. {\footnotesize(\emph{Rites of Zhou}, the Minister of the Multitude)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}賓興}\enspace \Go{u-gusuryak-021.1}{21.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 以鄉三物教萬民而賓興之\ By the three things of the districts he teaches the people, and those who do well he receives as guests and sends up. {\footnotesize(\emph{Rites of Zhou}, the Minister of the Multitude)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}藝}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 吾不試，故藝。\ I was never given a post, and so I learned the arts. {\footnotesize(Confucius, \emph{Analects} 9)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}身通六藝者七十有二人}\enspace \Go{u-gusuryak-021.1}{21.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 孔子以詩書禮樂教，弟子蓋三千焉，身通六藝者七十有二人。\ Confucius taught the \emph{Songs}, the \emph{Documents}, rites, and music. He had some three thousand students, and seventy-two of them had made the six arts their own. {\footnotesize(Sima Qian, \emph{Records of the Historian} (about 90 BC), ``The House of Confucius'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}朞三百}\enspace \Go{u-gusuryak-021.1}{21.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 朞三百有六旬有六日，以閏月定四時，成歲。\ A round year has three hundred and sixty-six days. Fix the four seasons with leap months, and the year is complete. {\footnotesize(\emph{Documents}, ``Canon of Yao'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}大撓；容成；隷首；伶倫}\enspace \Go{u-gusuryak-021.1}{21.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 大橈作甲子，黔如作虜首，容成作曆\ Da Nao made the cycle of sixty, Qianru made the \emph{lushou}, Rong Cheng made the calendar. {\footnotesize(\emph{Annals of Lü Buwei} (239 BC), ``Do Not Do It All Yourself''; what a \emph{lushou} was, nobody knows)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}玄}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 玄有二道，一以三起，一以三生\ The Dark has two ways: one rises by threes, and one gives birth by threes. {\footnotesize(Yang Xiong, \emph{The Great Dark}, ``Chart of the Dark'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}乾道變化}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 乾道變化，各正性命\ The way of Qian changes and transforms, and each thing comes right in what it is and what is given to it. {\footnotesize(The \emph{Changes}, ``Qian'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}坤德之安貞}\enspace \Go{u-gusuryak-010.11}{10.11}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 安貞之吉，應地無疆。\ The good that comes of resting in what holds answers to the earth, which has no bounds. {\footnotesize(The \emph{Changes}, ``Kun'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}虧盈益謙}\enspace \Go{u-gusuryak-017.98}{17.98}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天道虧盈而益謙\ Heaven's way takes from the full and adds to the modest. {\footnotesize(The \emph{Changes}, ``Modesty'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}貞復則元}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 元者，生物之始\ \emph{Yuan} is the first moment in the birth of things. {\footnotesize(Zhu Xi, \emph{Original Meaning of the Changes})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}格物；致知}\enspace \Go{u-gusuryak-016.37}{16.37}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 致知在格物。\ To know more, go to the things themselves. {\footnotesize(\emph{The Great Learning})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}游藝}\enspace \Go{u-gusuryak-022.20}{22.20}, \Go{u-gusuryak-024.10}{24.10}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 志於道，據於德，依於仁，游於藝。\ Set your heart on the Way, hold fast to what you have gained of it, lean on what is humane, and roam in the arts. {\footnotesize(Confucius, \emph{Analects} 7)}\par}
\Subhead{What the translator was asked}
\noindent The whole book was translated by an AI model, OpenAI's GPT-6.2 Sol, at its highest effort. It was given the Chinese in whole paragraphs, the quotations above, the glossary of this edition, and rules. It was first told this:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent Translate these passages from an old Chinese book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.\par
\noindent Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.\par
\endgroup\smallskip
\noindent And about exactness:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent The readers rely on every sentence of yours as if it were the author's. Every sentence is translated in full: nothing left out, nothing shortened, nothing added, no explanation, no bracket of yours; what needs explaining goes into the notes. Quantifiers, conditions, negations and comparisons keep their exact force \mbox{(皆} all, 各 each, 凡 in every case, 莫不 none that does not, 不可 cannot, 不滿 less than). A mistake of the original is translated as it stands and entered in the notes as slip. Where he says nothing but a rule for calculating, it is a plain rule in English too: ``Method: ...'' with short imperatives.\par
\endgroup\smallskip
\noindent The whole instruction is in the \href{https://github.com/KokunoYumeto/gusuryak}{project's repository}.\par
\clearpage\Drop{edition}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, Sources, and Credits}
\noindent This reader contains the whole of the \emph{Gusuryak} (九數略) in Chinese and English, with all its boards, tables, and charts. A chapter is a chapter of the book; the four parts keep the author's letters. A problem or a paragraph is one passage, and its working, its remarks, and its table of the four rates belong to it. Its number gives the chapter and the place, so that 14.4 is passage 4 of Chapter 14.

\Subhead{The book and its author}
Choi Seok-jeong (崔錫鼎) was born in 1646 and died in 1715. He sat with the highest officials of Joseon for many years and was chief minister several times between 1701 and 1710. He wrote the \emph{Gusuryak} about 1700, in Chinese, as learned books were written in Korea. With his friend Lee Se-gu (1646--1700) he had the \emph{Comprehensive Methods of Calculation} of Cheng Dawei copied out to study it, and twenty-four of his letters to him, on reckoning, the sky, and the calendar, are kept (Lee Sang-Gu and Lee Jae Hwa, 2015). It is in two volumes with two parts each: Part A with the numbers, the rods, the tables, the methods, and fractions, Part B with twelve of his sixteen methods, Part C with the last four, the names of the \emph{Nine Chapters}, and a history of reckoning that ends with the Koreans of his own time, and Part D, an appendix, with written reckoning, the abacus, Napier's strips, and the magic squares and circles.\par
\noindent Two things in it are now widely known. The square of nine with two digits in every cell in \Go{u-gusuryak-025.65}{25.65} is a pair of orthogonal Latin squares, more than sixty years older than Euler's; Ko-Wei Lih pointed this out in 2010. And the chart of thirty numbers in the shape of a tortoise shell in \Go{u-gusuryak-025.45}{25.45}, in which every hexagon has the sum 93, is still studied today. The chart of the table of nines in counting rods in \Go{u-gusuryak-009.13}{9.13} Choi took from Cai Chen (1167--1230), from his \emph{Inner Chapters} on the \emph{Great Plan}; Cho Hee-young showed this in 2017, after others had thought of Cai's father, Cai Yuanding.

\Subhead{The Chinese text}
The text is that of the woodblock print in the National Library of Korea, read from the library's scan (九數略, two volumes, control number CNTS-00089712122). Every page was read twice, by two readers who did not see each other's work, and every place where they differ was looked up in the scan. The boards and charts were read apart from the text, from enlarged pictures, and calculated.\par
\noindent What is small in the print is small here. The punctuation is ours. The print cuts 入, to go in, and 八, eight, alike; the sentence decides. A circle that divides two parts of a passage is printed ○, the zero 〇. Small numbers that the print sets as units above tens are set so here. In \Go{u-gusuryak-010.18}{10.18}, \Go{u-gusuryak-010.21}{10.21}, and \Go{u-gusuryak-011.7}{11.7} the print has small signs in two halves of a column with large ones between them; they stand here in the order in which they are to be read. The boards, tables, charts, and drawings were made anew after the print. Of these 287, 255 stand twice: on the left, or above, as in the old book, with its rods and characters, and on the right, or below, with the numerals of today; there a wrong number of the print is put right, and a line below says so. The other 32 stand once, as in the old book: the River Chart in \Go{u-gusuryak-025.1}{25.1} and the other patterns of dots and circles, the figures of right triangles and surveying, the abacus, and two diagrams of multiplication on a lattice.

\Subhead{Places where the print itself does not fit}
Every problem, every board, and every chart was calculated. In the places of this table a number or a word is at odds with the calculation or the sense. The Chinese text and the drawings on the left keep what the print has.\par\smallskip
\begingroup\small\setlength{\parskip}{0pt}\noindent\SlipLine{\itshape Passage}{\itshape In the print}{\itshape Needed}{\itshape Why}\vskip1pt\Rule\vskip2pt
\SlipLine{\Go{u-gusuryak-004.2}{4.2}}{䂓方, squares with a compass}{矩方, with a square}{䂓 stands twice; the usual words have 矩 for squares.}
\SlipLine{\Go{u-gusuryak-009.9}{9.9}}{二十八, 28}{二十四, 24}{$8\times3=24$}
\SlipLine{\Go{u-gusuryak-009.15}{9.15}}{18}{28}{$4\times7=28$; a rod is missing.}
\SlipLine{\Go{u-gusuryak-010.3}{10.3}}{二題, 2 problems}{三題, 3}{Three problems follow.}
\SlipLine{\Go{u-gusuryak-010.4}{10.4}}{下二筭, 2 rods}{三, 3}{300 is set beside the 60.}
\SlipLine{\Go{u-gusuryak-010.10}{10.10}}{4,589}{5,589}{The text has 5,589; a rod is missing.}
\SlipLine{\Go{u-gusuryak-010.18}{10.18}}{74,520}{74,589}{With the 69 left over in the division.}
\SlipLine{\Go{u-gusuryak-010.19}{10.19}}{260}{360}{The question and the text have 360.}
\SlipLine{}{三十, 30}{三百, 300}{The first digit of 360 is taken.}
\SlipLine{\Go{u-gusuryak-011.2}{11.2}}{千六两, 1,006}{十六两, 16}{A geun has 16 nyang.}
\SlipLine{}{二百斤, 200}{三百斤, 300}{$4{,}800/16=300$}
\SlipLine{\Go{u-gusuryak-011.6}{11.6}}{二十一, 21}{三十一, 31}{$100-69=31$}
\SlipLine{\Go{u-gusuryak-011.10}{11.10}}{初咨呼}{初，却呼}{After ``as at first'' the next call begins; 却 is ``then''.}
\SlipLine{\Go{u-gusuryak-012.12}{12.12}}{四分一之二, 2}{之三, 3}{The working has the numerator 3.}
\SlipLine{}{六除三之二, 2/3 by 6}{6 by 2/3}{The working and its result, 9, belong to 6 divided by 2/3.}
\SlipLine{\Go{u-gusuryak-012.25}{12.25}}{the quotient is the fraction}{its denominator}{$54/6=9$, and 6 is 1/9 of 54.}
\SlipLine{\Go{u-gusuryak-012.26}{12.26}}{2/3 by 3/5}{3/5 by 2/3}{This gives the 9/10 of the text.}
\SlipLine{\Go{u-gusuryak-015.15}{15.15}}{以以}{以}{The sign stands twice.}
\SlipLine{\Go{u-gusuryak-015.20}{15.20}}{七十六寸, height now}{44}{76 chon is the height that is lost: $120-76=44$.}
\SlipLine{\Go{u-gusuryak-015.29}{15.29}}{13 jang 5 cheok}{4 jang 5 cheok}{The question asks what is added to the 9 jang.}
\SlipLine{\Go{u-gusuryak-016.7}{16.7}}{四而}{四而一}{Three times the square, divided by 4: the 一 of the phrase is missing.}
\SlipLine{\Go{u-gusuryak-016.15}{16.15}}{□直田}{如直田, as for a rectangular field}{Only specks are left of the first sign.}
\SlipLine{\Go{u-gusuryak-016.20}{16.20}}{步, bo}{尺, cheok}{The problem counts in cheok.}
\SlipLine{\Go{u-gusuryak-016.30}{16.30}}{六十四两, 64 nyang}{寸, cubic chon}{$4\times4\times4=64$}
\SlipLine{\Go{u-gusuryak-016.31}{16.31}}{一十八, 18, with 4 each and 3 each}{28, with 4 each and 8 each}{The first mixture costs 5 8/9 jeon a geun, the second 7.}
\SlipLine{\Go{u-gusuryak-016.42}{16.42}}{勾大於勾為股}{not found}{The words of the remark are out of order.}
\SlipLine{\Go{u-gusuryak-016.48}{16.48}}{子, where the eye is}{辛}{子 marks the height of 庚 again, and 辛子 is the difference of 3 cheok.}
\SlipLine{\Go{u-gusuryak-016.50}{16.50}}{乙丙, third rate}{乙戊}{The whole distance from the eye to the object.}
\SlipLine{\Go{u-gusuryak-016.58}{16.58}}{苐一率, first, twice}{苐二率, second}{The second and the third are multiplied.}
\SlipLine{\Go{u-gusuryak-016.72}{16.72}}{丙影}{两影, the 2 shadows}{Their difference is taken.}
\SlipLine{\Go{u-gusuryak-016.80}{16.80}}{12 as first rate, 48 as second}{48 first, 12 second}{The shadow is upright now: $12\times12/48=3$ cheok.}
\SlipLine{\Go{u-gusuryak-017.14}{17.14}}{3,604, the total}{1,802}{Half of the product.}
\SlipLine{\Go{u-gusuryak-017.26}{17.26}}{前幾立}{前幾位, the first terms}{The left half of 位 is not there.}
\SlipLine{}{加入三歸}{三歸, divide by 3}{Three terms are three times the middle one; so \Go{u-gusuryak-017.27}{17.27} has it.}
\SlipLine{\Go{u-gusuryak-017.36}{17.36}}{284}{384}{Twice 192.}
\SlipLine{\Go{u-gusuryak-017.39}{17.39}}{2}{3}{The row is 3, 12, 48.}
\SlipLine{\Go{u-gusuryak-017.43}{17.43}}{28}{128}{Twice 64; the 1 is left out.}
\SlipLine{\Go{u-gusuryak-017.54}{17.54}}{如本本位}{如本位}{本 stands at the foot of one column and again at the head of the next.}
\SlipLine{\Go{u-gusuryak-017.55}{17.55}}{六忽, 6 hol}{五忽, 5}{1 has been taken away.}
\SlipLine{}{兆 for $10^{16}$, then for $10^{12}$}{one of the two}{The first number is right with the one, the second with the other.}
\SlipLine{\Go{u-gusuryak-017.63}{17.63}}{滯從}{帶從, with appended terms}{The name of the method.}
\SlipLine{\Go{u-gusuryak-017.70}{17.70}}{672,200}{672,300}{$(16{,}800+10)\times40-100$}
\SlipLine{}{810 in the last pen}{a multiple of 20}{40 pens have 16,400 head, 41 have 17,220.}
\SlipLine{\Go{u-gusuryak-017.71}{17.71}}{□日數}{末日數, the last day}{The foot of the column is damaged.}
\SlipLine{\Go{u-gusuryak-017.96}{17.96}}{三之二, 2/3}{3 times}{$90=3\times30$ and $78=3\times26$}
\SlipLine{\Go{u-gusuryak-017.105}{17.105}}{三色, 3 colors}{硃, vermilion}{Yellow and green are still there in the next step.}
\SlipLine{}{右行, right column}{中行, middle}{54 and 5,760 are 9 times 6 and 640 of the middle column.}
\SlipLine{\Go{u-gusuryak-017.107}{17.107}}{右行, right column, 3 times}{左行, left}{So the numbers stand in the diagrams.}
\SlipLine{\Go{u-gusuryak-017.111}{17.111}}{雞七, 7 chickens}{九, 9}{Twice 4 and a half; the method has 9.}
\SlipLine{\Go{u-gusuryak-017.114}{17.114}}{青五, blue 5}{一, 1}{$43{,}500/5=8{,}700$ is for 1 cheok.}
\SlipLine{}{紅五, red 5}{四, 4}{44,400 is for 4 cheok.}
\SlipLine{}{紅綿, floss}{紅錦, brocade}{The question has brocade.}
\SlipLine{\Go{u-gusuryak-018.1}{18.1}}{粟木, wood}{粟米, rice}{The name of the chapter.}
\SlipLine{}{正員}{正負, positive and negative}{The usual words for this chapter.}
\SlipLine{\Go{u-gusuryak-020.1}{20.1}}{凖乗, multiplying}{凖除, dividing}{The name of the method in Part B.}
\SlipLine{\Go{u-gusuryak-022.3}{22.3}}{〇 before 一}{〇 before 只一}{The circle that divides the steps stands one step too early.}
\SlipLine{\Go{u-gusuryak-022.7}{22.7}}{2 seok}{3 seok}{The question has 3 seok, and the digits then make 6; a stroke is missing.}
\SlipLine{\Go{u-gusuryak-022.15}{22.15}}{six digits}{as in the second drawing}{The remainders were calculated step by step; wrong are the rows 3, 6, 10, 11, 13, and 14 from above.}
\SlipLine{\Go{u-gusuryak-022.33}{22.33}}{右上, above on the right}{左上, on the left}{The 7 is the first digit of the pair and stands on the left of the 3.}
\SlipLine{\Go{u-gusuryak-024.3}{24.3}}{6 and 8}{16 and 81}{$4\times4$ and $9\times9$ on the strip for squares.}
\SlipLine{\Go{u-gusuryak-024.7}{24.7}}{筭于, reckoned}{等于, equal to}{So the words before it for the first digit.}
\SlipLine{\Go{u-gusuryak-024.9}{24.9}}{偶然, by chance}{隅法, corner divisor}{Square divisor, edge divisor, and corner divisor are named together.}
\SlipLine{\Go{u-gusuryak-025.9}{25.9}}{7}{11}{The numbers 1 to 16, each once.}
\SlipLine{\Go{u-gusuryak-025.12}{25.12}}{31}{33}{The sums; 31 stands already in the second row.}
\SlipLine{\Go{u-gusuryak-025.13}{25.13}}{38}{28}{The sums; 38 stands already in the third row.}
\SlipLine{\Go{u-gusuryak-025.14}{25.14}}{36}{26}{The sums; 36 stands already in the fourth row.}
\SlipLine{\Go{u-gusuryak-025.17}{25.17}}{37, 5, and an empty cell}{5, 37, and 1}{The sums; the two numbers have changed places.}
\SlipLine{}{□行}{not found}{One sign is worn at the foot of the column.}
\SlipLine{\Go{u-gusuryak-025.18}{25.18}}{30}{31}{The sums; 30 stands beside it.}
\SlipLine{}{毋數}{母數, mother numbers}{Beside 子數, the child numbers.}
\SlipLine{\Go{u-gusuryak-025.24}{25.24}}{0 7}{0 5}{The sums.}
\SlipLine{\Go{u-gusuryak-025.26}{25.26}}{0 6}{0 10}{The sums; the lower sign is worn.}
\SlipLine{\Go{u-gusuryak-025.28}{25.28}}{21 twice, no 31}{not found}{One row has 495, three columns have 485, 525, and 495; no single change repairs it.}
\SlipLine{\Go{u-gusuryak-025.47}{25.47}}{23}{51}{The sums; 23 stands already in the group around 5.}
\SlipLine{\Go{u-gusuryak-025.49}{25.49}}{31 and 28}{36 and 38}{The sums; four of the nine squares still have 163, 160, 165, and 168 and not 164.}
\SlipLine{\Go{u-gusuryak-025.51}{25.51}}{44}{40}{The sums; 44 stands already in the ring around 3.}
\SlipLine{\Go{u-gusuryak-025.59}{25.59}}{1,148}{1,176}{$8\times147=1{,}176$}
\SlipLine{\Go{u-gusuryak-025.60}{25.60}}{35}{33}{The sums; 35 stands already in the ring above.}
\SlipLine{\Go{u-gusuryak-025.67}{25.67}}{徑緯}{經緯, warp and weft}{The words of weaving.}
\vskip 2pt\Rule\par\endgroup

\Subhead{Worn signs}
\noindent In some places a stroke is worn away in the print, so that a 三 looks like a 二, or a 二 like an 一. The signs of this table were read with the help of the calculation, of the length and the distance of the strokes that are left, and of the room on the page. The Chinese text has them as they are read here.\par\smallskip
\begingroup\small\setlength{\parskip}{0pt}\noindent\SlipLine{\itshape Passage}{\itshape As it looks}{\itshape Read here}{\itshape What is left, and the reason}\vskip1pt\Rule\vskip2pt
\SlipLine{\Go{u-gusuryak-010.18}{10.18}}{變本身為}{變本身為一}{A blank of one sign; 3 times 6 is 18: 1 here and 8 below.}
\SlipLine{\Go{u-gusuryak-011.1}{11.1}}{元數减一}{元數减二}{A trace of the lower stroke is left; 12 has gone down to 10.}
\SlipLine{\Go{u-gusuryak-012.12}{12.12}}{次子一}{次子二}{One stroke and the end of a second; 120 times 2, divided by 3, is 80.}
\SlipLine{}{一十四六一十八}{一十四之一十八}{The foot of 之 is worn; 18/14 is 1 2/7.}
\SlipLine{\Go{u-gusuryak-012.16}{12.16}}{八之　十一}{八之一十一}{A blank of one sign; 20 1/2 less 4 8/9 is 15 11/18.}
\SlipLine{\Go{u-gusuryak-012.19}{12.19}}{其五之二}{其五之三}{The lowest stroke is lost; 3/5 of 30 is 18.}
\SlipLine{\Go{u-gusuryak-012.27}{12.27}}{此四之二}{此四之三}{The middle stroke is lost; the question has 3/4.}
\SlipLine{}{得整二數}{得整三數}{The lowest stroke is lost; 24 divided by 7 is 3, with 3 left.}
\SlipLine{\Go{u-gusuryak-015.33}{15.33}}{日之二}{日之三}{The lowest stroke is lost, both strokes left are of one length; 12 times 9, divided by 30, is 3 3/5.}
\SlipLine{\Go{u-gusuryak-016.20}{16.20}}{續商一步}{續商二步}{One stroke, low in its place; the side is 32, and 30 came first.}
\SlipLine{\Go{u-gusuryak-016.27}{16.27}}{十可知}{十一可知}{A blank of one sign; the grade of B is 11.}
\SlipLine{\Go{u-gusuryak-016.36}{16.36}}{問八園}{問入園}{The print cuts 入 and 八 alike; one goes into the garden.}
\SlipLine{\Go{u-gusuryak-016.53}{16.53}}{斜界}{斜界一}{Traces of a level stroke; one slanting line is drawn.}
\SlipLine{\Go{u-gusuryak-016.55}{16.55}}{亦以二通}{亦以三通}{The two strokes stand as far apart as in a 三, the middle one is lost; 3 times 144 is 432.}
\SlipLine{\Go{u-gusuryak-017.11}{17.11}}{七十一枚}{七十二枚}{One stroke, low in its place; eight rings of 9, 18, … 72 and one in the middle make 325.}
\SlipLine{\Go{u-gusuryak-017.33}{17.33}}{百二十个}{百三十个}{The two strokes stand far apart, the middle one is lost; 153 times 10.}
\SlipLine{\Go{u-gusuryak-017.34}{17.34}}{也二為首}{也三為首}{The two strokes stand farther apart than in the next 二; the row is 3, 6, 12, 24, 48.}
\SlipLine{\Go{u-gusuryak-017.36}{17.36}}{與中一}{與中二}{A trace of the upper stroke is left; four numbers have two in the middle.}
\SlipLine{\Go{u-gusuryak-017.72}{17.72}}{四□以}{四二以}{Two worn strokes; the number begins 4, 2.}
\SlipLine{\Go{u-gusuryak-017.74}{17.74}}{不察}{乗察}{The upper half of 乗 is worn; the rule after it multiplies crosswise.}
\SlipLine{\Go{u-gusuryak-017.84}{17.84}}{十百二十}{七百二十}{The hook of 七 is worn; half of 1,440.}
\SlipLine{}{二百合}{三百合}{The upper stroke is lost, with an empty space above; 240, 180, and 300 make 720.}
\SlipLine{\Go{u-gusuryak-017.91}{17.91}}{不足二升六合}{不足三升六合}{The upper stroke is lost; 6 seung less 2 seung 4 hap.}
\SlipLine{}{斗一升四合}{斗二升四合}{A trace of the upper stroke is left; twice 6 seung 2 hap.}
\SlipLine{\Go{u-gusuryak-017.96}{17.96}}{甲一}{甲二}{One stroke, low in its place; 20 and 60 make 80.}
\SlipLine{\Go{u-gusuryak-017.108}{17.108}}{以一除}{以二除}{One stroke, low in its place; 12 mun for 2 pears.}
\SlipLine{\Go{u-gusuryak-017.109}{17.109}}{牛二}{牛三}{The upper stroke is lost, a trace of it is left; the question has 3 oxen.}
\SlipLine{\Go{u-gusuryak-022.7}{22.7}}{進二於}{進三於}{The lowest stroke is lost, both strokes left are of one length; 30 seung are 3 du.}
\SlipLine{}{下進一}{下進二}{One short stroke; 6 and 2 make 8.}
\SlipLine{\Go{u-gusuryak-022.9}{22.9}}{減二餘七}{減三餘七}{The lowest stroke is lost, both strokes left are of one length; 10 less 3.}
\SlipLine{\Go{u-gusuryak-022.15}{22.15}}{七斗一升}{七斗二升}{One stroke, low in its place; 508.8 less 491.52 is 17.28.}
\SlipLine{}{又商一視苐四}{又商二視苐四}{One stroke, high in its place; the next words have 20.}
\SlipLine{}{斗二升八合四}{斗三升八合四}{The lowest stroke is lost, both strokes left are of one length; 20 times 8.192 seung is 163.84 seung.}
\SlipLine{\Go{u-gusuryak-022.24}{22.24}}{以三一相乗}{以三三相乗}{One short stroke, the middle one of 三; the sum is 3 times 3.}
\SlipLine{\Go{u-gusuryak-025.10}{25.10}}{二十四}{三十四}{A trace of the middle stroke is left; the four numbers make 34.}
\SlipLine{\Go{u-gusuryak-025.41}{25.41}}{二十六子}{三十六子}{The two strokes stand far apart, the middle one is lost; nine groups of four.}
\vskip 2pt\Rule\par\endgroup

\Subhead{The English text}
The English is an AI translation of every passage, made in December 2026. It says in the words of today what the Chinese says, and keeps its images. Words in square brackets that begin with “this edition” are ours: they say what is meant where the English follows a slip of the print, and what the print has where it does not. The \Go{voice}{pages on the translation} show what the translator was asked and what the old books say about some of the words. Units have their Korean names; their sizes are in the \Go{measures}{table of measures}. Korean persons have their names in the Korean form.

\Subhead{Books and papers on this work}
\begingroup\small\setlength\parskip{2pt}
\noindent Jeong Hae-nam and Heo Min (translators), \emph{Gusuryak}, two volumes, Seoul: Kyowoo, 2006 (in Korean).\par
\noindent gg582, \emph{gusuryak-translation}, a project on GitHub, 2026: the magic squares and circles explained and reconstructed, in English and Korean, \href{https://github.com/gg582/gusuryak-translation}{github.com/gg582/gusuryak-translation}.\par
\noindent Liu Guan-Ming and Ying Jia-Ming, Choi Seok-Jeong's Mathematical Innovations and the Early Developments of Orthogonal Latin Squares, \emph{Journal for History of Mathematics} 39 (2026), no.~3, 37--54, \href{https://doi.org/10.14477/jhm.2026.39.3.037}{doi:10.14477/jhm.2026.39.3.037}.\par
\noindent Jeong Hae-nam, two papers on Shao Yong's four images in the \emph{Gusuryak}, \emph{Journal for History of Mathematics} 22 (2009), no.~4, 67--82, and 23 (2010), no.~4, 1--15 (in Korean).\par
\noindent Kawahara Hideki, The \emph{Gusuryak}: mathematics and the four images, \emph{Korean Culture} 3 (1996), 77--93 (in Japanese), \href{https://doi.org/10.15083/0002003056}{doi:10.15083/0002003056}.\par
\noindent Kim Sung Sook and Khang Mee Kyung, Orthogonal Latin squares of Choi Seok-jeong, \emph{Journal for History of Mathematics} 23 (2010), no.~3, 21--31 (in Korean).\par
\noindent Oh Young-sook, on how Choi Seok-jeong read mathematics, \emph{Hanguk Silhak Yeongu} 24 (2012), 329--366 (in Korean).\par
\noindent Lee Sang-Gu and Lee Jae Hwa, Mathematical work of Choi Seok-jeong and Lee Se-gu, \emph{Journal for History of Mathematics} 28 (2015), no.~2, 73--83 (in Korean), \href{https://doi.org/10.14477/jhm.2015.28.2.073}{doi:10.14477/jhm.2015.28.2.073}.\par
\noindent Ko-Wei Lih, A Remarkable Euler Square before Euler, \emph{Mathematics Magazine} 83 (2010), 163--167, \href{https://doi.org/10.4169/002557010X494805}{doi:10.4169/002557010X494805}.\par
\noindent Cho Hee-young, on the \emph{Gusuryak} and the study of image and number in the Song, \emph{Korean Studies Quarterly} 40 (2017), 105--132 (in Korean), \href{https://doi.org/10.25024/ksq.40.1.201703.105}{doi:10.25024/ksq.40.1.201703.105}.\par
\noindent Choi Eunah, on Western mathematics in Korean books of the eighteenth century, \emph{Journal of the Korean School Mathematics Society} 23 (2020), 25--44 (in Korean), \href{https://doi.org/10.30807/ksms.2020.23.1.002}{doi:10.30807/ksms.2020.23.1.002}.\par
\noindent Recent results on Choi's orthogonal Latin squares, \href{https://arxiv.org/abs/1812.02202}{arXiv:1812.02202}.\par
\noindent Choi Seok-jeong, in the \href{https://mathshistory.st-andrews.ac.uk/Biographies/Choi_Seok-jeong/}{MacTutor History of Mathematics Archive}.\par\endgroup

\Subhead{Translation, Punctuation, and Editing}
\begingroup\small
\noindent Anthropic Claude Opus~5.6 (effort low) and Claude Sonnet~5.6 (effort low) read the pages of the print. Claude Opus~5.6 (effort medium) looked up the places where they differ and set the punctuation; a program found the characters the same before and after. Claude Opus~5.6 (effort max) read the boards and charts again, calculated them, divided the text, chose the technical words, wrote the glossary, drew the figures, and made this reader. OpenAI GPT-6.2 Sol (reasoning effort max) translated the whole from the Chinese. Claude Opus~5.6 (effort medium) read the English beside the Chinese from beginning to end; to test this reading, 48 mistakes had been put into its copy, and it found 46. Claude Opus~5.6 (effort max) read the whole beside the Chinese as well and decided on every change. All of this was done in December 2026.\par\smallskip
\noindent The work is in the public domain. The project dedicates its rights in the punctuation, translation, editing, and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The outlines of the Chinese characters come from the fonts Noto Serif CJK (SIL Open Font License 1.1) and Jigmo (CC0). The data files, the instruction for the translation, and the records of the reading are in the \href{https://github.com/KokunoYumeto/gusuryak}{project's repository}. Corrections and better words are welcome there, as an issue.\par\endgroup

\end{document}